\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\ifdefined\pdfglyphtounicode
  \def\MapDelimiters#1{%
    \pdfglyphtounicode{parenleft#1}{0028}%
    \pdfglyphtounicode{parenright#1}{0029}%
    \pdfglyphtounicode{bracketleft#1}{005B}%
    \pdfglyphtounicode{bracketright#1}{005D}%
    \pdfglyphtounicode{braceleft#1}{007B}%
    \pdfglyphtounicode{braceright#1}{007D}%
    \pdfglyphtounicode{angbracketleft#1}{27E8}%
    \pdfglyphtounicode{angbracketright#1}{27E9}%
    \pdfglyphtounicode{ceilingleft#1}{2308}%
    \pdfglyphtounicode{ceilingright#1}{2309}%
    \pdfglyphtounicode{floorleft#1}{230A}%
    \pdfglyphtounicode{floorright#1}{230B}%
    \pdfglyphtounicode{radical#1}{221A}%
  }
  \MapDelimiters{big}\MapDelimiters{Big}
  \MapDelimiters{bigg}\MapDelimiters{Bigg}
  \def\MapOperators#1{%
    \pdfglyphtounicode{integral#1}{222B}%
    \pdfglyphtounicode{summation#1}{2211}%
    \pdfglyphtounicode{product#1}{220F}%
    \pdfglyphtounicode{union#1}{22C3}%
    \pdfglyphtounicode{intersection#1}{22C2}%
  }
  \MapOperators{text}\MapOperators{display}
  \pdfglyphtounicode{hatwide}{005E}
  \pdfglyphtounicode{hatwider}{005E}
  \pdfglyphtounicode{hatwidest}{005E}
  \pdfglyphtounicode{tildewide}{007E}
  \pdfglyphtounicode{tildewider}{007E}
  \pdfglyphtounicode{tildewidest}{007E}
\fi

\usepackage[a4paper,left=28mm,right=28mm,top=25mm,bottom=25mm]{geometry}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{tikz}
\usepackage[bookmarksnumbered=true,unicode=true,hidelinks]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Robust wave observability for time-dependent potentials and the geometry of invisible solutions},pdfauthor={Haibo Lu},pdfsubject={Hyperbolic equations and control}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\setlist[enumerate,1]{label=\textup{(\arabic*)},ref=\arabic*,leftmargin=*}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}

\newcommand{\Z}{\mathbb Z}
\newcommand{\eps}{\varepsilon}

\newcommand{\cW}{\mathcal W}
\newcommand{\cG}{\mathcal G}
\newcommand{\cO}{\mathcal O}
\newcommand{\cF}{\mathcal F}
\newcommand{\cK}{\mathcal K}
\newcommand{\cE}{\mathcal E}

\newcommand{\op}{\mathrm{op}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Hess}{\operatorname{Hess}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\vol}{\operatorname{vol}}

\newcommand{\II}{\mathrm{II}}
\newcommand{\pnu}{\partial_\nu}
\newcommand{\pin}{\partial_{\mathrm{in}}}
\newcommand{\pr}{\operatorname{pr}}
\newcommand{\id}{\mathrm{Id}}

\newcommand{\step}[1]{\par\noindent\textbf{#1}\enspace}
\newcommand{\secname}[1]{Section~\ref{#1}}
\newcommand{\thm}[1]{Theorem~\ref{#1}}
\newcommand{\lem}[1]{Lemma~\ref{#1}}
\newcommand{\prop}[1]{Proposition~\ref{#1}}
\newcommand{\cor}[1]{Corollary~\ref{#1}}
\newcommand{\defn}[1]{Definition~\ref{#1}}
\begin{document}
\title[Robust wave observability]{Robust wave observability for time-dependent potentials and the geometry of invisible solutions}
\author{Haibo Lu}
\address{Shanghai Institute of Technology}
\date{30 December 2026}
\begin{abstract}
We study displacement observation for waves on compact Riemannian manifolds of dimension at least two with empty or weakly convex Dirichlet boundary. We characterize when one open subregion with closure in the observation region gives uniform estimates on every bounded family of measurable time-dependent potentials. The criterion consists of four strict linear inequalities on a smooth function. If it fails, each compact subregion misses a nonzero smooth real wave with potential within $e^{-cN}$ of $N^2$ in a prescribed $C^k$ norm for all large $N$. We determine exact times outside interior Euclidean convex bodies. Connected windows on the unit disk that meet the circle and contain a central disk of radius $a$ in their convex hull have worst time $\pi/a+O(1)$ as $a\downarrow0$. For Euclidean windows satisfying the criterion and missing a ball, the logarithm of the worst cost grows as $M^{2/3}$ for potential bound $M$, even under either sign restriction.
\end{abstract}
\maketitle
\section{Introduction}\label{sec:intro}
An observation region may meet every geometric ray and still miss a nonzero
wave for all time. The distinction between ray propagation and uniqueness
in the observability problem goes back to Bardos, Lebeau and Rauch
\cite{BLR}. See also the historical account in \cite[Section~1.1]{FLL}.
For smooth time-dependent potentials the distinction is
essential, as shown by Liao, L\"u, Zhang and Zheng \cite{LLZZ} and
Filippas, Laurent and L\'eautaud \cite{FLL}. We ask which open regions
admit an observation estimate that survives both a small loss of the
region and arbitrary bounded changes of the potential. We give a necessary
and sufficient condition on a single function of space and time. The
condition consists of strict linear inequalities and allows critical
points of the function.

Let $(D,g)$ be a smooth compact connected Riemannian manifold of dimension
$d\ge2$. If there is a boundary, assume that it is smooth and weakly
convex, that is, $\II(v,v)=\langle\nabla_v\nu,v\rangle\ge0$ for
$v\in T\partial D$, where $\nu$ is the outward normal. Write
$J=[-b,b]$, $b>0$, and $T=2b$. We consider
\begin{equation}\label{eq:wave}
 u_{tt}-\Delta_g u+V(t,x)u=0,\qquad u|_{J\times\partial D}=0.
\end{equation}
For displacement observation the state is
$u[t]=(u(t),u_t(t))\in X=L^2(D)\times H^{-1}(D)$,
where $H^{-1}$ is the dual of $H^1_0$, with the inhomogeneous norm.
Boundary conditions are understood through the Dirichlet Laplacian. We take the field and the multiplier
to be real. In systems $V$ acts by matrix multiplication, with no
symmetry assumption, and we observe every component.

Let $W$ be relatively open in $D$ and $K=D\setminus W$.
Observation \emph{with a margin} means that we can use one relatively
open $W_0$ with $\overline{W_0}\subset W$. All closures here are in
$D$, and $\subset$ allows equality. We integrate only over the
interior with volume measure. In particular an observation collar
may include the wall. For a unit spatial vector
$v$ put $k_v=(1,v)$, a light direction. Hessians use the product connection.
Consider the following inequalities for a smooth real function $f$ defined
on a neighborhood of $J\times D$.
\begin{equation}\label{eq:static}
\begin{aligned}
 \Hess f[k_v,k_v]&>0 &&\text{on } J\times K,\quad |v|_g=1,\\
 \pnu f&<0 &&\text{on }J\times(K\cap\partial D),\\
 f(0,\cdot)&>0 &&\text{on }K,\\
 f(\pm b,\cdot)&<0 &&\text{on }K.
\end{aligned}
\end{equation}
The signs on the two time faces separate them from the middle.
The first inequality is strict convexity along unit speed geodesics
traversed in physical time, tested only at the indicated points.
For instance a broken unit geodesic hidden throughout $J$ with
finitely many specular reflections rules out \eqref{eq:static}.
At a reflection with incident velocity $v_-$ the derivative of $f$
along the path jumps by $-2\langle v_-,\nu\rangle\pnu f\ge0$.
Thus $f$ would be convex along the whole path, contrary to the
three time-slice signs.

\begin{theorem}\label{thm:stationary}
The following conditions are equivalent.
\begin{enumerate}
\item There is an $f$ satisfying \eqref{eq:static}.
\item There is a $W_0$ with a margin such that for every $M<\infty$,
$M\ge0$, some $C_M<\infty$ satisfies
\begin{equation}\label{eq:obs}
 \|u[-b]\|_X\le C_M\|u\|_{L^2(J\times W_0)}
\end{equation}
for all real measurable $V$ with $\|V\|_\infty\le M$ and all solutions
of \eqref{eq:wave}.
\item There is a $W_0$ with a margin such that for every smooth real
scalar $V$, the only smooth real solution of \eqref{eq:wave} vanishing
on $J\times W_0$ is zero.
\end{enumerate}
In the affirmative case one can take $C_M=C\exp(CM^{2/3})$, also
for systems of any finite size with the same Laplacian in every
component, full observation and the matrix operator norm bound $M$.
The constant $C$ is independent of the size of the system.

If the conditions fail, fix any compact $Z\subset W$ and integer $k\ge0$.
There exist $c>0$, $N_0<\infty$ and $\sigma>0$ such that for every real
$N\ge N_0$ there are a smooth real scalar potential and a nonzero smooth
real solution on $J_\sigma=[-b-\sigma,b+\sigma]$ with
\begin{equation}\label{eq:upperfailure}
 V=N^2+R,\qquad
 \|R\|_{C^k(J_\sigma\times D)}\le e^{-cN},\qquad
 u=0\quad\text{near }J_\sigma\times Z .
\end{equation}
\end{theorem}

The order of the quantifiers in \eqref{eq:obs} is important. The
subregion is chosen before the potential bound. The estimate is
equivalent to uniform exact null control by an internal $L^2$ source
in $H^1_0\times L^2$ for the adjoint potential, with the coefficient
known to the controller. In \eqref{eq:upperfailure} the family and $c$
may depend on $Z$ and $k$. There is a complementary stability estimate.
If the free wave is observable on a fixed spatial region at time $T$,
then so is the wave with any potential
\begin{equation}\label{eq:lowerintro}
 V=C(t)+R(t,x),\qquad
 \|C\|_\infty\le N^2,\qquad \|R\|_\infty\le e^{-C_*N},
 \qquad N\ge1,
\end{equation}
with cost at most $e^{C_*N}$ for a sufficiently large $C_*$.
This holds at the same time even for noncommuting matrices.
Under the boundary hypothesis of \thm{thm:stationary}, suppose
\eqref{eq:static} fails and a fixed $W_0$ with a margin observes
the free wave. Then the logarithm of the reciprocal $L^\infty$
distance from $N^2$ to loss of observation on $W_0$ has order $N$.

There is an exact time threshold for \eqref{eq:static}. Write
$\beta(K)$ for the supremum of the positive $b$ for which it fails,
with $\sup\varnothing=0$. We prove that the times in
\thm{thm:stationary} are exactly $T>2\beta(K)$, allowing
$\beta(K)=\infty$. We describe the threshold by closed sets
satisfying a local maximum principle and by positive measures.
It is finite exactly when $K$ admits a smooth function with positive
definite spatial Hessian on $K$ and negative outward derivative on
$K\cap\partial D$. For moving observation we test the differential
inequalities on the space-time complement. We can include a measurement
of the normal derivative by relaxing the sign condition there.
\thm{thm:moving} gives the precise boundary hypotheses, norms and
time margins for this extension.

One can sometimes remove the margin, with a change at equality.
Here is a computation in which the two characteristic lengths can differ.

\begin{theorem}\label{thm:convex}
Let $\Omega\subset\R^d$, $d\ge2$, be any smooth bounded domain, and
$K\Subset\Omega$ a compact convex body with nonempty interior.
Write $L=\diam K$ and $R=\min_{p\in\R^d}\max_{x\in K}|x-p|$.
For displacement observation on the full $\Omega\setminus K$ the
free estimate holds precisely for $T>L$. Uniform observation on
each finite ball of real potentials holds precisely for
\[
                          T>L,\qquad T\ge 2R.
\]
With a margin in $\overline\Omega\setminus K$ the latter condition
becomes $T>2R$. Here closures are taken in $D=\overline\Omega$,
so the subwindow may include the physical wall.
For $T<2R$ the waves in \eqref{eq:upperfailure} can
be supported in a fixed compact subset of the interior of $K$.
\end{theorem}

Thus a range of times can separate robust observability from free
observability even for observation of a full exterior collar. A
balanced collection of radii of the smallest enclosing ball accounts
for this range. In particular the obstruction need not contain a
single ray through the whole time interval.

There is a different geometric effect for connected relatively open
windows $W$ on the closed unit disk. Observation with a margin is
possible in finite time precisely when $W$ meets the circle and zero
is interior to its convex hull. If the hull contains the open disk
of radius $a$ about zero and $W$ meets the circle, the worst
threshold over these windows is $\pi/a+O(1)$ as $a\downarrow0$.
The same asymptotic holds for the worst infimum time without a
margin. Free observation holds on each of the original windows for
$T>2\pi+4$. The costs may depend on the window.

For the cost on a Euclidean domain, suppose the observation misses
an interior ball. Fix $\sigma\in\{-1,1\}$ and $0<\theta<1$. The worst
norm constant in \eqref{eq:obs} over $\theta M\le\sigma V\le M$ is
at least $\exp(c M^{2/3})$ for all large $M$. In \thm{thm:cost}
we obtain this lower bound with real scalar potentials that are
entire and periodic in time. On windows with the upper estimate
of \thm{thm:stationary} this determines the logarithmic order.

\subsection{Relation to earlier work}
The geometric control condition concerns the incidence of generalized
rays with the observation region. For boundary control the classical
result of \cite{BLR} uses non-diffractive incidence. For a time-dependent
interior observation, Le Rousseau, Lebeau, Terpolilli and Tr\'elat
\cite[Proposition~1.2 and Theorems~1.8, 1.8$'$]{LRLTT} give free-wave
observability under their geometric condition and the exclusion of
infinite-order contact. For bounded \emph{spatial} potentials,
Laurent and L\'eautaud \cite[Theorem~1.5]{LLuniform} give explicit
uniform bounds under geometric control, in particular for energy
data and observation in $L^2_t H^1_x$ on a closed manifold.
Our test allows measurable dependence on time and has no restriction
on the order of contact with a weakly convex wall.
Even when all free rays are observed,
one needs to exclude solutions supported away from observation.

Liao, L\"u, Zhang and Zheng \cite[Theorem~2.1]{LLZZ} exhibit, in each
dimension $d\ge2$, a star-shaped analytic domain and separated observation
balls satisfying geometric control for the free wave. On that geometry they construct
real periodic invisible waves and real potentials of every prescribed
joint Gevrey order greater than one. On the unit disk they prove
uniform observation on each bounded potential ball for times above
a geometric threshold \cite[Theorem~2.4, (2.4)--(2.6)]{LLZZ}.
Their region contains $B_{2\rho}(0)$, $0<\rho<1/4$, and the part
of an open tube about a $C^3$ embedded arc inside the open unit disk.
The arc joins the two circles of $\rho\le |x|\le1$ and meets them
only at its ends. The sufficient time can depend on $\rho$, the arc
and the tube width.
They ask about classification, observation time and cost.
Filippas, Laurent and L\'eautaud
\cite[Theorems~1.3 and 1.5, Corollary~1.6]{FLL} construct invisible
waves for finitely many disks with disjoint closures inside smooth
planar domains. They obtain geometries with geometric control under
their non-trapping boundary assumption. Their wave construction allows
complex waves and potentials, with time Gevrey estimates and prescribed
support. In \thm{thm:stationary} the physical boundary, when present,
is weakly convex. Within this class we treat any given time and
arbitrary open windows with the indicated margin. The conclusion
concerns smooth real waves on a finite interval. It does not assert
Gevrey regularity or periodicity.

For local continuation across a regular hypersurface, strong
pseudoconvexity suffices \cite[Theorem~2.2]{LL}. For a
noncharacteristic hypersurface, Alinhac's local nonuniqueness
construction \cite[Th\'eor\`eme~2]{Alinhac} allows complex coefficients
under the opposite strict curvature condition along a null tangent.
We refer to the specialization in \cite[Theorem~2.23, (45)]{LL}. A local
failure across one hypersurface leaves the problem of realizing
an entire support with the required geometry, time extent and
Dirichlet condition.

Duyckaerts, Zhang and Zuazua already obtain the power $2/3$
for bounded zeroth-order potentials in their interior estimate
\cite[Theorem~2.2(ii), (2.15) with $p=\infty$]{DZZ}.
Here the first-order terms vanish. Their hypotheses include a
weight satisfying their convexity condition without critical points,
a collar of the positive flux boundary and $T>T_0$ as in
\cite[(H2)--(H3), (2.12)]{DZZ}.
Their lower bound in even dimensions uses systems with at least
two components. We discuss this comparison
and the scalar elliptic construction of Frank and Ivanisvili \cite{FI}
in \secname{sec:cost}. The large positive
constants in \eqref{eq:upperfailure} also lead to a different question
from uniform control as a fixed positive spatial potential is multiplied
by an unbounded parameter. Yax \cite[Theorem~1.5]{Yax} treats the latter
problem on closed manifolds, with weighted velocity observation and
a criterion involving trajectories in the potential. In
\eqref{eq:upperfailure} a very small space-time variation can give
exact invisibility on a subwindow where the constant potential is observable.

\subsection{Idea of the proof}
If \eqref{eq:static} has no solution, we obtain a closed set
$F\subset J\times K$ meeting the middle slice. Let an ambient real
$C^2$ function $S$ have a relative local maximum on $F$ at $z=(t,x)$
with $|t|<b$ and $dS(z)\ne0$. On the constrained wall
$\cE=J\times(K\cap\partial D)$ we admit only tests with
$\pnu S(z)<0$. For each such test some unit $v\in T_xD$ satisfies
$dS(z)(k_v)=0$ and $\Hess S(z)[k_v,k_v]\le0$.
In the moving problem the normal sign is required only on the
hidden wall outside the normal observation region.

Neither time face is tested. For example, let $\gamma:J\to K$
be a unit speed geodesic avoiding the wall and take $F$ to be
its space-time graph. At an interior-time maximum of
$t\mapsto S(t,\gamma(t))$, differentiation gives both conditions
with $v=\dot\gamma(t)$. At the top endpoint $S=t$ has a strict
maximum on $F$ and $dS(k_v)=1$ for every $v$.

For sufficiency we propagate a quantitative bound by a local
Carleman estimate. The closure of the unreached points at interior
times satisfies the same maximum test. The strict inequalities
therefore prevent this set from meeting the middle slice.
One inverse time derivative permits the use of displacement alone
for rough potentials.

For the converse, the closed set $F$ obtained when the inequalities
fail may have empty interior. In the moving problem we construct
a smooth real wave supported in a prescribed space-time
neighborhood of $F$. For the near-constant potentials
in \eqref{eq:upperfailure} we prescribe a neighborhood of its spatial
projection. We select short geodesic segments near the closed set by
the rule in \eqref{eq:game}. Space-time points at or beyond the
terminal times are retained automatically. At each other retained
point one direction must give two retained successors, obtained by
stepping forward and backward and projecting back to the domain if
necessary. After thickening a finite selection
of segments, a nearby branch strictly dominates each nonnegative
endpoint candidate in \eqref{eq:tubes}. The comparison on pairs of
space-time points gives strict curvature on the exposed sides of
a small enlargement. In a stationary region a second comparison gives
nested spatial fronts. This permits use of a spatially localized
solution of the massive wave equation in the interior of the support.

Along the sides we superpose real oscillations with very small defects.
Dividing the defect by the field would introduce singularities at its
zeros. We use four differential expressions, a quantitative choice of
coefficients in the superposition, and two successive corrections to
obtain a smooth scalar potential across all zeros. We estimate the
defects of the reflected waves near the wall. At interior points
arbitrarily close to it we prove full row rank for the matrix of
their values and derivatives through order two, with one pure
spatial second derivative omitted.

\step{Organization.}
\secname{sec:alt} gives the geometric alternatives, including the
space-time statement with normal observation. \secname{sec:prop}
proves sufficiency and the control assertion. Sections~\ref{sec:game}
and~\ref{sec:fronts} construct the fronts. Appendices~\ref{app:sums}
and~\ref{app:profiles} give the second derivative argument on closed
sets and the two comparison functions needed for that construction. Sections~\ref{sec:corr}--\ref{sec:assembly}
turn the fronts into solutions and finish the converses.
\secname{sec:transfer} proves \eqref{eq:lowerintro}.
\secname{sec:convex} proves \thm{thm:convex}. In \secname{sec:disk}
we use connectedness to constrain the angles occupied by a closed
set satisfying the maximum test. In \secname{sec:cost} and Appendix~\ref{app:layer} we construct waves with small observations
by transferring amplitude between angular and temporal modes.
\secname{sec:scope} discusses the limits of the classification.

\step{Conventions and notation.}
We use the sign $\Delta_g=\operatorname{div}_g\nabla_g$ and write
$A=-\Delta_g$ with Dirichlet realization, $P=\Delta_g-\partial_t^2$,
and $G=g^{-1}-\partial_t\otimes\partial_t$ on covectors. Thus
$Pu=Vu$. Raising a covector by $G$ is denoted by $\sharp$.
Absolute values of tensors and norms of derivatives use the positive
product metric $dt^2+g$. We write $H^1_0=H^1$ on closed manifolds and
$E=H^1_0(D)\times L^2(D)$. All spatial norms of vectors use the Euclidean
norm on the components. Smoothness up to a face is understood in local
extensions. Constants may depend on the fixed geometry, windows and
time interval. We denote by $C,c$ positive constants whose values may
change from one estimate to the next.

\section{A geometric alternative on the hidden set}\label{sec:alt}
We give two alternatives to solvability of \eqref{eq:static}.
The first uses a local maximum test. The support of a nonzero
energy wave invisible on a stationary window must pass this test,
as we show in \secname{sec:convex}. The converse construction allows room to enlarge
a set passing the test. The second alternative is a linear dual
problem. Both allow the unobserved set to vary with time.

Let $\cK\subset J\times D$ be compact, with
$\cE\subset\cK\cap(J\times\partial D)$ compact. Write
$\cK_0=\cK\cap\{t=0\}$ and $\cK_e=\cK\cap\{|t|=b\}$.
For the stationary problem take $\cK=J\times K$ and
$\cE=J\times(K\cap\partial D)$. We will use the following two
conditions on general pairs.

\begin{definition}\label{def:cert}
A \emph{certificate} for $(\cK,\cE)$ is a smooth real function $f$
on a neighborhood of $J\times D$ satisfying
\begin{equation}\label{eq:cert}
 \begin{gathered}
 \Hess f[k_v,k_v]>0\quad\text{over }\cK,\quad |v|_g=1,
 \qquad \pnu f<0\quad\text{on }\cE,\\
 f>0\quad\text{on }\cK_0,\qquad f<0\quad\text{on }\cK_e .
 \end{gathered}
\end{equation}
A \emph{witness} is a closed $F\subset\cK$ meeting $\cK_0$ with the
following property. Let an ambient real $C^2$ function $S$ have a local
maximum on $F$ at $z=(t,x)$, $|t|<b$, with $dS(z)\ne0$.
If $z\in\cE$, require also $\pnu S(z)<0$. Then
\begin{equation}\label{eq:test}
 \text{some }v\in T_xD,\quad |v|_g=1,\qquad
 dS(k_v)=0,\qquad \Hess S[k_v,k_v]\le0 .
\end{equation}
\end{definition}

The normal sign is a restriction on the tests at points of $\cE$.
At other boundary points all noncritical tests are allowed.
In particular a test with no tangent light direction violates
\eqref{eq:test}. There is no test at the time faces.

\begin{proposition}\label{prop:altern}
Exactly one of a certificate and a witness exists. Existence of a
witness is also equivalent to existence of probability measures $m,e$ on
$\cK_0,\cK_e$ and finite nonnegative measures $q,\ell$ on the spatial
unit tangent bundle over $\cK$ and on $\cE$, respectively, such that
for every smooth real $h$
\begin{equation}\label{eq:meas}
 \int h\,de-\int h\,dm
 =\int\Hess h[k_v,k_v]\,dq-\int\pnu h\,d\ell .
\end{equation}
The measure $\ell$ may vanish. The time marginals satisfy
\begin{equation}\label{eq:marginal}
 e(\{t=b\})=e(\{t=-b\})=\tfrac12,\qquad
 (\pr_t)_*q=\tfrac12(b-|t|)\,dt .
\end{equation}
\end{proposition}

\begin{proof}
We prove mutual exclusion, construct a certificate in the absence of a
witness, and then separate the linear inequalities.

\step{Step 1. A critical maximum.}
If both objects exist, $f$ has a positive maximum on $F$ at an
interior time. A nonzero differential contradicts \eqref{eq:test}.
At a critical maximum $z_0$ we have $z_0\notin\cE$. In a chart centered
there, subtract $\delta|z|^2$ with $\delta>0$ small and generic.
The maximum is now strict. The Hessian $H$ at zero is invertible and
has a positive eigenvalue, since strict positivity on light directions
persists. Let $a$ be a unit eigenvector for such an eigenvalue.
After adding $\tau a\cdot z$, the only nearby ambient critical point is
$-\tau H^{-1}a+o(\tau)$, by the inverse function theorem. Its value is
\[
 f(z_0)-\tfrac12\tau^2 a\cdot H^{-1}a+o(\tau^2)<f(z_0)
\]
for small nonzero $\tau$. Relative maxima on $F$ in a small closed
ball converge to $z_0$ and have value at least $f(z_0)$. They are
noncritical, and the ball can be chosen disjoint from $\cE$.
This again contradicts \eqref{eq:test}.

\step{Step 2. Patching local functions.}
Consider all smooth ambient functions $u\ge0$, zero near the time
faces, satisfying the Hessian and normal signs of \eqref{eq:cert} on
their respective index sets wherever $u>0$. They form a cone closed
under addition. Indeed at an ambient zero of $u$ its differential
vanishes and its Hessian is positive semidefinite. Let $F$ be their
common zero set in $\cK$.

We claim that $F$ satisfies the maximum test. Otherwise subtract the
contact value from a violating test $S$, and replace it in coordinates
by its quadratic Taylor polynomial minus a small positive multiple of
$|z-z_0|^2$. Denote the result by $\psi$. Then $\psi<0$ on $F$
near $z_0$ except at $z_0$, and its Hessian is still positive on all
tangent light directions. For some $L>0$, the function
$H=e^{L\psi}-1$ has positive Hessian on \emph{all} light directions
in a small patch. In fact at $z_0$ the desired inequality is
\[
 \Hess\psi[k_v,k_v]+L\,d\psi(k_v)^2>0.
\]
It follows by compactness of the unit sphere, and persists locally.
We have $\pnu H<0$ wherever required in the patch, by closedness
of $\cE$ and the sign of the test if $z_0\in\cE$.

Take a nonnegative smooth cutoff $\chi$, equal to one in a ball about
$z_0$, zero outside a slightly larger ball in the patch. Both balls
avoid the time faces. On the closed intervening annulus the set
$\cK\cap\{H\ge-\alpha\}$ is disjoint from $F$ for some $\alpha>0$.
By compactness a finite sum $u_*$ from the cone is positive on that
set. Use $u_*=0$ for the empty set. Let $p$ be smooth and convex,
zero on $(-\infty,0]$ with $p'>0$ on $(0,\infty)$, for instance
the double primitive from zero of $\mathbf1_{s>0}e^{-1/s}$. Then
\[
                         C u_*+\chi p(H+\alpha)
\]
belongs to the cone for large $C$. On the indicated compact annular
set all required strict inequalities for $u_*$ have a uniform margin.
Elsewhere the added function is either flat or the convex increasing
composition in the inner ball. It is positive at $z_0$, a contradiction.

If no witness exists, $F\cap\cK_0=\varnothing$. Another finite sum
$u$ is positive on $\cK_0$. Let $\psi_0$ be a smooth extension of
the signed distance, negative inside near the wall, and set it to
zero in the absence of a wall. With $B$ large,
$H_0=Bt^2-\psi_0$ satisfies both differential inequalities everywhere
they are required. The function
\[
                u+\eps(H_0-\max_{J\times D}H_0-1)
\]
satisfies \eqref{eq:cert} for all sufficiently small $\eps>0$.

\step{Step 3. Positive measures.}
The image of the linear map
\[
 h\longmapsto\big(\Hess h[k_v,k_v],-\pnu h,h|_{\cK_0},-h|_{\cK_e}\big)
\]
in the product of the four spaces of continuous functions on the
respective compact sets misses the open positive cone precisely when
there is no certificate. In this case Hahn--Banach separation gives a
nonzero functional annihilating the image and nonnegative on the
closed nonnegative cone. By the Riesz representation theorem it has the
four measure components of \eqref{eq:meas}. The test $1$ gives equal
middle and end masses. If these vanish, testing with $H_0$ gives
$q=\ell=0$, impossible. Normalize the common mass to one. Conversely
\eqref{eq:cert} is inconsistent with \eqref{eq:meas}. Testing with
$t$ gives the first assertion of \eqref{eq:marginal}. For a function
of $t$ alone the left side of \eqref{eq:meas} is
$\frac12\int_{-b}^b(b-|t|)h''(t)\,dt$. Since $h''$ can be any smooth
function, this proves the second.
\end{proof}

\subsection{The time threshold and its finiteness}
For a stationary hidden set, passage to closed-set limits in
\eqref{eq:test} decides the time endpoint. Averaging a certificate
in \eqref{eq:cert} gives a spatial test for finiteness of the threshold.

\begin{corollary}\label{cor:beta}
For compact $K\subset D$, \eqref{eq:static} is solvable exactly for
$b>\beta(K)$. The number $\beta(K)$ is finite if and only if there is a
smooth spatial function $h$ with $\Hess_g h>0$ on $K$ and
$\pnu h<0$ on $K\cap\partial D$.
\end{corollary}

\begin{proof}
A witness restricts to a witness at any smaller positive half-time.
If $b_j\to b>0$, witnesses on the corresponding slabs have a subsequence
converging in Hausdorff distance in a common compact slab. The limit
lies in $J\times K$ and meets the middle. To check \eqref{eq:test},
a violating test can be made strict by subtracting a small squared
distance. Its maxima on the approximating sets in a fixed closed
patch approach the contact. They are at interior times and satisfy the
required normal sign at wall contacts. Nonvanishing of the differential
and strict positivity on all null tangents persist by compactness, a
contradiction. This proves the time assertion by \prop{prop:altern}.

Given a certificate, set
$h(x)=\int_{-b}^b (b-|t|) f(t,x)\,dt$. Averaging the two directions
$v,-v$ and integrating by parts gives, for $x\in K$ and $|v|=1$,
\[
 \Hess_g h[v,v]>-\int_{-b}^b(b-|t|)f_{tt}(t,x)\,dt
               =2f(0,x)-f(b,x)-f(-b,x)>0 .
\]
The outward derivative has the required sign. Conversely, add a
constant so $h>0$ on $K$. For all small fixed $\alpha>0$ and then
large $b$, $h(x)-\alpha t^2$ satisfies \eqref{eq:static}.
\end{proof}

In Euclidean space a certificate can be taken polynomial with rational
coefficients. A compactly supported smooth extension, followed by
Gaussian convolution, Taylor approximation and coefficient approximation,
gives $C^2$ convergence on the slab. All inequalities have strict
margins. For stationary data we may also average in $t$ and $-t$.

\subsection{Moving observations and a measured boundary}
The distinction between $\cK$ and $\cE$ allows an observation of the
normal derivative at the wall. In this problem we impose a time margin
as well. Let $\cW\subset(-b,b)\times D$ and
$\cG\subset(-b,b)\times\partial D$ be relatively open. Either can be
empty. Take
\begin{equation}\label{eq:movingK}
 \cK=(J\times D)\setminus\cW,\qquad
 \cE=\big(\cK\cap(J\times\partial D)\big)\setminus\cG .
\end{equation}
Assume that at each $(t,p)\in\cG$ the second fundamental form at $p$
is positive definite, or, for a Euclidean convex body $D$, that the
supporting plane at $p$ meets $D$ only at $p$. Subwindows with a margin
are open $\cW_0,\cG_0$ with compact closures in $\cW,\cG$, respectively.
The hidden part of the time faces in \eqref{eq:movingK} is the entire
pair of faces.

\begin{theorem}\label{thm:moving}
For \eqref{eq:movingK}, a certificate exists if and only if some fixed
subwindows with a margin give, for each $M\ge0$, a finite $C_M$ such
that all real potentials with $\|V\|_\infty\le M$ satisfy
\begin{equation}\label{eq:energyobs}
 \|u[-b]\|_E\le C_M\big(
    \|u\|_{H^1(\cW_0)}+\|\pnu u\|_{L^2(\cG_0)}\big)
\end{equation}
for all energy solutions. The volume norm $H^1(\cW_0)$ on the right
includes all space and time derivatives of order at most one.
When $\cG=\varnothing$, existence of a certificate is also equivalent
to the following condition. There is a fixed $\cW_0$ with a margin
such that for each $M\ge0$ some $C_M<\infty$ gives
\[
             \|u[-b]\|_X\le C_M\|u\|_{L^2(\cW_0)}
\]
for every real potential with $\|V\|_\infty\le M$ and every weak
solution with data in $X$.
In the affirmative case $C_M=C\exp(CM^{2/3})$ suffices, uniformly
for full finite systems as in \thm{thm:stationary}.

If no certificate exists, fix compact sets $Z\subset\cW$ and
$Z_\partial\subset\cG$. For some $\sigma>0$ there
are a smooth real scalar potential and a nonzero smooth real
Dirichlet solution on $J_\sigma\times D$. The solution vanishes
in a relative neighborhood of $Z\cup Z_\partial$.
\end{theorem}

The additional wall hypothesis is needed here for the construction
from a witness. In fact
\begin{equation}\label{eq:avoids}
                        F\cap\cG=\varnothing .
\end{equation}
At a point of positive definite $\II$, the signed distance $\psi_0$
used in \prop{prop:altern} has a relative maximum zero and a positive
Hessian on every tangent light direction. There is no sign restriction
at that point. In the Euclidean case, if $(t_0,p)\in F\cap\cG$,
maximize on $F$ the function
\[
 (x-p)\cdot\nu(p)+\eps\big(|x-p|^2-\tfrac12(t-t_0)^2\big).
\]
Its maximum is nonnegative. The supporting plane condition implies
$x\to p$ at maximizing points as $\eps\downarrow0$, and then
$|t-t_0|\le\sqrt2|x-p|\to0$. Such points avoid $\cE$ for small $\eps$.
The gradient is nonzero and the Hessian on every $k_v$ equals $\eps$,
which contradicts \eqref{eq:test}.

For the converse in \thm{thm:moving} we will need a solution
supported in an arbitrary neighborhood of $F$. In
\thm{thm:stationary} it suffices to localize in a neighborhood
of the spatial projection of $F$.

\section{Propagation from the observations}\label{sec:prop}
We show that a certificate gives the estimates in
Theorems~\ref{thm:stationary} and~\ref{thm:moving}. The proof is local
until the entire middle slice is covered. In particular we shall not
need a free observation theorem for the proposed windows.

\subsection{Evolution, traces and duality}
We record the estimates that will close the local argument. The norms on
$H^{\pm1}$ are given by $(1+A)^{\pm1/2}$, with the Dirichlet convention
for the positive index. The spectral theorem gives the free evolution
on $E$ and on $X$, with respective forcing spaces $L^1_t L^2_x$ and
$L^1_t H^{-1}_x$. On a mode of frequency $\omega$ its displacement is
$a\cos(\omega t)+b'\sin(\omega t)/\omega$ from data $(a,b')$ at zero,
with the quotient equal to $t$ at $\omega=0$. The resulting bounded group
on finite intervals, together with the integral of the group applied to
$(0,F-Vu)$, defines the solution for forcing $F$. The successive terms
of the Volterra iteration on either space are bounded by a fixed multiple
of $(CMT)^j/j!$ times the free inhomogeneous bound. Only multiplication
on $L^2$ is needed. States are continuous and evolution is invertible
in both time directions.

For $\mu=(1+M)^{1/2}$ set $B=(A+\mu^2)^{1/2}$. In the homogeneous
equation regard $(\mu^2-V)u$ as a source for $\partial_t^2+B^2$.
In the norms
\[
 (\|Bu\|^2+\|u_t\|^2)^{1/2},\qquad
 (\|u\|^2+\|B^{-1}u_t\|^2)^{1/2}
\]
the free shifted group is isometric and the perturbation has norm
at most $2\mu$. Each norm and its usual counterpart differ by at
most a factor $\mu$. Consequently, for $Y=E$ or $X$,
\begin{equation}\label{eq:growth}
 \sup_{t\in J}\|u[t]\|_Y
 \le C e^{C\mu}\big(\|u[t_0]\|_Y+\|F\|_{L^1_t L^2_x}\big),
 \qquad t_0\in J .
\end{equation}
The same argument applies to finite systems with $A$ acting
componentwise and $\|V(t,x)\|_{\op}\le M$ almost everywhere.

For $u''+Au=F$ in the energy space one also has
\begin{equation}\label{eq:trace}
 \|\pnu u\|_{L^2(J\times\partial D)}
 \le C\big(\|u[-b]\|_E+\|F\|_{L^1_tL^2_x}\big).
\end{equation}
Indeed extend $\nu$ to a smooth spatial vector field $Z$ and pair the
equation with $Zu$, taking real parts. The time term gives the endpoint
pairing $(u_t,Zu)$ and the integral of $(\operatorname{div} Z)|u_t|^2/2$.
From $-\Delta_g u$ we get $-\int_{\partial D}|\pnu u|^2$, a bulk term
bounded by $C\int_D|\nabla u|^2$, and $\int_D Z(|\nabla u|^2)/2$.
The last integral returns half the boundary term with opposite sign.
Integration in time and the free energy estimate prove
\eqref{eq:trace} for smooth finite spectral sums. Approximation of
data and source defines the trace in $L^2$ and gives the Green identity
by passage to the limit. In \eqref{eq:wave} take $F=-Vu$.

For later use, on any fixed time interval $I\subset J$ of positive
length, a homogeneous solution of \eqref{eq:wave} satisfies
\begin{equation}\label{eq:full}
 \sup_{t\in J}\|u[t]\|_X\le C_I e^{C_I\mu}\|u\|_{L^2(I\times D)} .
\end{equation}
For the free wave the Gram matrix on $I$ of
$\cos(\omega t)$ and $\sqrt{1+\omega^2}\sin(\omega t)/\omega$ is
uniformly positive. It tends to $|I|\id/2$ at infinity and is positive
definite and continuous down to zero. Apply this to the free wave
starting at the left end of $I$ with the same data as $u$. The
Duhamel displacement from $-Vu$ on $I$ has $L^2$ norm at most
$C_I M\|u\|_{L^2(I\times D)}$. Now use \eqref{eq:growth}.
For energy data the corresponding estimate from $H^1(I\times D)$
follows by averaging \eqref{eq:growth} over $t_0\in I$.

To see the control interpretation, let $y$ solve the equation with
potential $V^*$ and source $\mathbf1_{\cO}h$ in the energy space, for
an interior observation $\cO$. The isometric pairing of $E$ with $X$,
\[
                  [y,u]=(y_t,u)_{L^2}-\langle y,u_t\rangle ,
\]
satisfies $[y,u](b)-[y,u](-b)=(h,u)_{L^2(\cO)}$.
This follows by projecting the free equations with their full sources
and passing to the limit. For $y[b]=0$ one must represent the functional
$u|_{\cO}\mapsto-[y,u](-b)$. Bounded representation for every initial
energy state with norm cost $C_M$ is equivalent by Hilbert space duality
to the displacement estimate with that constant. The terminal condition
then follows by invertibility of the adjoint evolution. Subtracting a
homogeneous solution with prescribed terminal data gives arbitrary
two-endpoint control, with the evolution factor from \eqref{eq:growth}.

\subsection{Local estimates at a supporting surface}
The following form of the Carleman argument includes characteristic
normals. The curvature hypothesis in that case is strict in the
characteristic direction itself.

\begin{lemma}\label{lem:carleman}
Let $z_0$ be at an interior time, possibly at the wall. Suppose that
$S$ is real and $C^2$ near $z_0$, $S(z_0)=0$, $dS(z_0)\ne0$ and
\begin{equation}\label{eq:strict}
 \Hess S[k_v,k_v]>0\quad\text{whenever }|v|=1,\ dS(k_v)=0
 \quad\text{at }z_0 .
\end{equation}
There are a smooth $\psi$ with $\psi(z_0)=0$,
$d\psi(z_0)=dS(z_0)$, $\psi\le S-c|z-z_0|^2$ in local coordinates,
and a constant $L>0$ such that $\phi=e^{L\psi}$ satisfies
\begin{equation}\label{eq:carleman}
 s^{3/2}\|e^{s\phi}w\|_2+s^{1/2}\|e^{s\phi}dw\|_2
 \le C\|e^{s\phi}Pw\|_2+
 C s^{1/2}\|e^{s\phi}\pnu w\|_{L^2(\mathrm{wall})}
\end{equation}
for all large $s$ and smooth Dirichlet $w$ supported in a sufficiently
small patch. If $\pnu S(z_0)<0$ at a wall contact the boundary term
may be omitted.
\end{lemma}

\begin{proof}
We first choose the quadratic form that controls the first derivatives,
then estimate the conjugated operator. All integrals use the product
volume unless a boundary is indicated.

\step{Step 1. Quadratic forms.}
For $\psi$ take the quadratic Taylor polynomial of $S$ minus a small
multiple of $|z-z_0|^2$, retaining \eqref{eq:strict}. Write
$H(\xi)=\Hess\psi[\xi^\sharp,\xi^\sharp]$,
$G(\xi)=G(\xi,\xi)$ and $a=G(d\psi)$. On
$\{\xi:G(d\psi,\xi)=0\}$ at $z_0$ there is $\alpha\in\R$ for
which $H+\alpha G$ is positive definite. If $G$ is semidefinite on
this subspace, use positivity of $H$ on its kernel and choose the sign
and size of $\alpha$ accordingly. Otherwise the minimum of $H+\alpha G$
on its unit sphere tends to $-\infty$ at both ends of the $\alpha$-axis.
At a maximizing $\alpha$ the minimizers cannot all have $G$ of the same
strict sign, by compactness and a small change of $\alpha$. They form
the unit sphere of the lowest eigenspace. It contains a $G$-null vector,
on which the minimum is positive by \eqref{eq:strict}.

By compactness, adding $L|G(d\psi,\xi)|^2$ for large $L$ gives positivity
on the full space. We may take $L$ large enough that on a small patch
\begin{equation}\label{eq:qform}
 \begin{aligned}
 H(\xi)+\alpha G(\xi)+L|G(d\psi,\xi)|^2&\ge c|\xi|^2,\\
 H(d\psi)-\alpha a+L a^2&\ge c.
 \end{aligned}
\end{equation}
For the second inequality, if $a=0$ at $z_0$, then $(d\psi)^\sharp$
is a nonzero null tangent there and $H(d\psi)>0$. These inequalities
apply separately to real and imaginary parts.

\step{Step 2. Conjugation.}
Write $\varphi=s\phi$, $p=sL e^{L\psi}$, $v=e^\varphi w$. The
conjugated operator is $\mathcal S+\mathcal T$ with
\[
 \mathcal S=P+p^2a,\qquad
 \mathcal T v=-2G(d\varphi,dv)-(P\varphi)v .
\]
For real fields, integration by parts gives
\begin{equation}\label{eq:commute}
\begin{aligned}
 2(\mathcal S v,\mathcal T v)
 &=4\int \Hess\varphi[(dv)^\sharp,(dv)^\sharp]
    +4\int \Hess\varphi[(d\varphi)^\sharp,(d\varphi)^\sharp]v^2\\
 &\quad-\int (P^2\varphi)v^2-2\int_{\mathrm{wall}}\pnu\varphi\,|\pnu v|^2.
\end{aligned}
\end{equation}
Indeed the part differentiating $dv$ in the first pairing gives
$2\int G(d\varphi,d(G(dv)))$. Its bulk divergence term cancels that
from pairing $Pv$ with $-(P\varphi)v$. Its wall term combines with
$-4\int_{\mathrm{wall}}\pnu v\,G(d\varphi,dv)$ since $dv$ is normal
there. The multiplication term differentiates $G(d\varphi)$ along
$2(d\varphi)^\sharp$. This proves \eqref{eq:commute} without commuting
covariant derivatives of vector fields.

Now $\Hess\varphi=p(\Hess\psi+L\,d\psi\otimes d\psi)$ and
\[
 \int pG(dv)=-(\mathcal S v,pv)
           +\int\big(p^3a+\tfrac12 Pp\big)v^2 .
\]
Use the first inequality of \eqref{eq:qform} in \eqref{eq:commute}
and this identity for $-\alpha\int pG(dv)$. The resulting cubic
coefficient divided by $4p^3$ is $H(d\psi)+L a^2-\alpha a$.
The mixed pairing costs at most $\|\mathcal S v\|^2/2+C_L s^2\|v\|^2$,
and the other lower order terms cost $C_Ls\|v\|^2$. In the expansion
of $\|(\mathcal S+\mathcal T)v\|^2$ the remaining positive terms
control $s\|dv\|^2+s^3\|v\|^2$ for large $s$. Since $\pnu v=e^\varphi
\pnu w$ on the wall, the last term of \eqref{eq:commute} has the
claimed sign or the stated cost. Returning to $w$ proves
\eqref{eq:carleman}.
\end{proof}

\subsection{From measured patches to a full time slice}
Fix the actual windows for the moment. We treat two norms on relative
open subsets of the slab, $\mathcal B(U)=L^2(U)$ in the displacement
case and $\mathcal B(U)=H^1(U)$ in the energy case. Let $o$ denote
the observation norm on the right of \eqref{eq:obs} or
\eqref{eq:energyobs} without its constant, with the analogous notation
for moving displacement observation. Put $A_0=\|u\|_{\mathcal B(J\times D)}$.

\begin{definition}\label{def:reached}
An interior-time point is \emph{reached} if some relative neighborhood
$U$ of it satisfies
\begin{equation}\label{eq:reached}
 \|u\|_{\mathcal B(U)}
 \le C e^{C s}o+C e^{-cs} A_0,\qquad s\ge C(1+M^{2/3}),
\end{equation}
for all potentials of norm at most $M$, all $M\ge0$, all system sizes
and all corresponding solutions in the stated space.
\end{definition}

This is an open condition. Compact subsets of the reached region admit
one estimate by taking a finite cover. Every point of the volume
observation window is reached, including its relatively interior wall
points.

\begin{lemma}\label{lem:reach}
Assume the hypotheses of \lem{lem:carleman} and that $\{S>0\}$
near $z_0$ is reached. At a wall point suppose $\pnu S<0$, except
that this sign is unnecessary at a point of the open normal observation
window in the energy problem. Then $z_0$ is reached.
\end{lemma}

\begin{proof}
We localize the errors first. We then give the additional argument
needed to estimate weak displacements.

\step{Step 1. Localization and energy solutions.}
In a ball of radius $3r$ in the patch choose a smooth cutoff
$0\le\chi\le1$ supported in the ball of radius $2r$, equal to one
on the ball of radius $r$. Choose $\delta>0$ so small that the part
of the closed annulus $r/2\le |z-z_0|\le3r$ with $\psi\ge-\delta$
lies in $\{S>0\}$. Let $K_1$ be a compact neighborhood of this part
in the reached region, and write $a_1=\|u\|_{\mathcal B(K_1)}$
using the integrals over $K_1$. Empty parts give zero errors. On a
smaller target $U$ take $\chi=1$ and
$\phi\ge h_1=e^{-L\delta/2}>h_0=e^{-L\delta}$. Let $h_2$ bound
$\phi$ on the large ball.

In the energy case apply \eqref{eq:carleman} to $\chi u$.
The term $M\|e^{s\phi}\chi u\|_2$ is absorbed at the scale of
\eqref{eq:reached}. The commutator $[P,\chi]u$ costs
$C(e^{s h_2}a_1+e^{s h_0}A_0)$ in the weighted norm. If a boundary
term is needed, the patch is chosen within the normal observation
along the wall and that term costs at most $C s^{1/2}e^{s h_2}o$.
The estimate extends by finite spectral approximation of data and
source $-Vu$, smoothing in time and using \eqref{eq:trace}. After
division by the weight on $U$ we have
\begin{equation}\label{eq:iterate}
 \|u\|_{\mathcal B(U)}
             \le C e^{Cs}(a_1+o)+C e^{-cs}A_0 .
\end{equation}

\step{Step 2. One inverse time derivative.}
In the displacement problem there is no measured normal term.
Choose $\zeta\in C^\infty_c((-b,b))$ with $0\le\zeta\le1$, equal to one near the time
projection of the large ball. Extend $U_0=\zeta u$ by zero. For
$\lambda=C_0s$ with $C_0$ large and fixed define on the time line
\[
 R_\lambda f(t)=\int_0^\infty\lambda e^{-\lambda h}f(t-h)\,dh,
 \qquad v=R_\lambda U_0 .
\]
The weak Dirichlet equations give
\begin{equation}\label{eq:reg}
 v_t=\lambda(U_0-v),\qquad
 Pv=R_\lambda(VU_0)+R_\lambda(\zeta''u-2\partial_t(\zeta'u)).
\end{equation}
Here $\partial_t R_\lambda=\lambda(1-R_\lambda)$, so
$\|Pv\|_2\le C(M+1+\lambda)A_0$. We have
$\|v\|_2\le A_0$, $\|v_t\|_2\le2\lambda A_0$ and
\[
                \|\nabla_x v\|_2^2\le\|v_t\|_2^2+\|Pv\|_2\|v\|_2 .
\]
Indeed the last inequality holds on the first $j$ Dirichlet modes
by integration on the time line, since the scalar projections are
in $H^2(\R)$. Taking the limit gives $v\in L^2_t H^1_0$.
Finite projections smoothed in time converge in space-time $H^1$
with $P$-images converging in $L^2$. Multiplication by $\chi$
preserves both convergences. Thus \eqref{eq:carleman} applies to $\chi v$.

\step{Step 3. Weighted errors.}
The last term of \eqref{eq:reg} on the patch is bounded in $L^2$
by $C(1+\lambda)e^{-c\lambda} A_0$ by separation in time. Near
$\supp d\chi\cap\{\psi\ge-\delta\}$ short backward time shifts stay
in $K_1$. Splitting the kernel at such a fixed short length gives
\[
 \|v\|_2+\|v_t\|_2+\|Pv\|_2
       \le C(1+\lambda+M)(a_1+e^{-c\lambda}A_0)
\]
on a neighborhood of this compact part. On a slightly smaller
neighborhood the same bound holds for $\nabla_x v$. In fact for a
fixed cutoff $\eta$ there, integration against $\eta^2\bar v$ and
Cauchy's inequality give
\[
 \|\eta\nabla_x v\|_2^2\le
 C\left(\|\eta v_t\|_2^2+\|v\|_{L^2(\supp\eta)}^2+
                 \|\eta Pv\|_2\|\eta v\|_2\right).
\]
The Dirichlet boundary term vanishes. Together with the global bounds,
and $h_2-c C_0\le h_0$ for large $C_0$, this gives
\begin{equation}\label{eq:commerrors}
 \|e^{s\phi}[P,\chi]v\|_2+
 \|e^{s\phi}\chi_t v\|_2
 \le C(1+\lambda+M)^2(e^{s h_2}a_1+e^{s h_0}A_0).
\end{equation}

For the potential term, split at a short length so that shifts of
$\supp\chi$ stay in the large ball. On these shifts the weight ratio
is at most $e^{Csh}$, so the weighted kernel has bounded $L^1$ norm
if $C_0>2C$. On the other shifts the exponential tail again suffices
after increasing $C_0$. At input points with $\chi\ne1$ in the large
ball either $\phi\le h_0$ or the point belongs to $K_1$. Consequently
\begin{equation}\label{eq:poterrors}
 \|e^{s\phi}\chi R_\lambda(V U_0)\|_2
 \le CM(\|e^{s\phi}\chi u\|_2+e^{s h_2}a_1+e^{s h_0}A_0).
\end{equation}
On the support of $\chi$,
$\chi u=\chi v+\lambda^{-1}\partial_t(\chi v)-\lambda^{-1}\chi_t v$.
By \eqref{eq:commerrors} the last term is an error of the indicated
type. In \eqref{eq:poterrors} the other two terms cost $CM$ and
$CM/\lambda$ times their respective weighted norms. Both are absorbed
by \eqref{eq:carleman} for $s\ge C(1+M^{2/3})$. On $U$ use the inverse
relation again. All polynomial losses are absorbed using $h_1>h_0$,
which gives \eqref{eq:iterate} for displacement.

\step{Step 4. Propagation.}
Apply \eqref{eq:reached} on $K_1$ with parameter $Bs$.
For $B$ fixed sufficiently large the decreasing exponential in that
estimate absorbs the factor $Ce^{Cs}$ in \eqref{eq:iterate}. This proves
\eqref{eq:reached} on $U$ in both cases.
\end{proof}

\begin{proof}[Proof of sufficiency in Theorems~\ref{thm:stationary}
and~\ref{thm:moving}]
A certificate remains valid for some subwindows with a margin. Indeed
take increasing exhaustions by relatively compact open subwindows
(spatial ones in \thm{thm:stationary}). The new compact sets decrease
to the sets of the original test. All inequalities persist on some
member by compactness and strictness.

For those windows close the unreached set from interior times in the
closed slab. It is contained in the new hidden set. At a test maximum as in \defn{def:cert}, subtract the contact value
from $S$. Every nearby point with $S>0$ is reached.
If \eqref{eq:test} fails, \lem{lem:reach} reaches the point, which is
impossible since the reached set is open. This closed set therefore
cannot meet the middle, by \prop{prop:altern}. A compactness argument
gives a full time interval $I$ of positive length about zero with a
common estimate \eqref{eq:reached}. By \eqref{eq:full} or its energy
version, the entire left-hand state and $A_0$ are bounded by
$C e^{C\sqrt{1+M}}\|u\|_{\mathcal B(I\times D)}$.
Taking $s=B(1+M^{2/3})$ with $B$ sufficiently large allows absorption
of the $A_0$ term. This proves both norm estimates, and in particular
the implication from (1) to (2) of \thm{thm:stationary}.
Its implication from (2) to (3) follows by using $M=\|V\|_\infty$.
\end{proof}

\section{From a witness to short geodesic segments}\label{sec:game}
A witness need have no interior and no differentiable boundary.
We first replace the test on this closed set by a two-sided condition
on short segments in any prescribed neighborhood. We then use a
comparison function to give the enlarged set strictly curved sides.
The two-sided step is related to the direction and sign games for
curvature flows in \cite{KS}. Here one sign changes the space and time
coordinates together, time can reverse repeatedly, and the number of
steps is unbounded.

\subsection{Projection near the physical boundary}
Use a smooth extension of $g$ to a collar and let $R(x,y)$ be the
distance for pairs in a uniform normal neighborhood of the diagonal
in the extension. For nearby $x,y\in D$ the short minimizing geodesic
stays in $D$. Indeed the signed distance $\psi_0$ of
\prop{prop:altern} has Hessian nonnegative at the wall, with zero
normal row. On an exterior subsegment with endpoints on the wall its
restriction $q$ to a unit speed geodesic would satisfy
$q>0$, $q''\ge-Cq$. Multiplication by $q$ and integration give
$\int |q'|^2\le C\int q^2$, impossible on a sufficiently short segment
by the interval Poincar\'e inequality.

Let $\Pi$ be the identity in $D$ and the nearest normal projection in
the outer collar. For nearby $p$ and $y\in D$,
\begin{equation}\label{eq:proj}
                             R(\Pi p,y)\le R(p,y).
\end{equation}
Indeed the outward derivative of $R^2(\cdot,y)$ at a boundary point
is nonnegative by first variation and the preceding geodesic property.
Its Hessian in the first variable is positive definite near the diagonal
since it equals $2g$ there. Integrate along the outward normal.
We shall also use convexity of $R(\cdot,y)$ along short geodesics
in this neighborhood. Its radial Hessian row is zero and its transverse
block is $R^{-1}g+O(1)$ by the Taylor expansion of $R^2$ in a parallel
frame. Convexity through the center follows from the absolute value
on radial segments.

The sign in \eqref{eq:proj} can reverse arbitrarily close to a
nonconvex wall. In the Euclidean annulus $1\le |x|\le3$, take
$p=(1-h,0)$ and $y=(\cos\alpha,\sin\alpha)$. For small $\alpha>0$
and $0<h<2(1-\cos\alpha)$, $\Pi p=(1,0)$ and
\[
 R(\Pi p,y)^2-R(p,y)^2=h\big(2(1-\cos\alpha)-h\big)>0.
\]
For fixed such $\alpha$ the distance increase is of order $h$.
The second fundamental form on the inner circle is $-1$ on unit
tangents.

\subsection{Comparison on a product}
For space-time variables $z=(t,x)$ and $z'=(s,y)$, denote the two
differentials by $d_1,d_2$. We call a covector $(p_0,p_x)$ spacelike
if $|p_x|_g>|p_0|$. A smooth function of distance $\ell(x,y)$ below
is nonnegative, equals $R$ on an intermediate annulus, has radial
derivative in $[0,1]$, and is constant outside a small normal
neighborhood. Near the diagonal it is a convex nondecreasing smoothing
of $R$. Each construction can use its own smoothing.

The comparison must transfer a single tangent direction at the first
point to a suitable tangent direction at the second point. Its
second derivative involves the \emph{relative} velocities at the two
points. We state both versions here and give their joint calculation
in Appendix~\ref{app:profiles}.

\begin{lemma}\label{lem:profiles}
For arbitrarily small $\eta>0$ there are smooth functions
$\Phi(z,z')=\ell(x,y)-\rho(t,s)$ of each of the following types.
The input time $t$ ranges over $\R$ and the output time $s$ over the
indicated closed interval. In both cases $\rho_{tt}<0$. If $\Phi\le0$,
the distance is in the unsaturated region with $R<\eta$, and the
indicated strict bounds on $t$ hold.
\begin{enumerate}
\item Given $b>0$ there is $b_1>b$ such that for $|s|\le b_1$,
$\Phi\le0$ implies $|t|<b$ and $|t-s|<\eta$. Also
$\Phi((0,x),(0,x))<0$.
\item Given $b_+>b>0$, one can take $-c_0\le s\le b+c_0$ for some
$c_0>0$, with $|t|<b_+$ whenever $\Phi\le0$. Here $\rho_s>0$ on
the full range and $\Phi((0,x),(-c_0,x))<0$.
\end{enumerate}
At every zero $d_1\Phi\ne0$. For every unit $v$ at $x$ with
$d_1\Phi(k_v)=0$, the covector $d_2\Phi$ is spacelike and there
are a unit $w$ at $y$ and $\lambda\in[-3,3]$ with
\begin{equation}\label{eq:pair}
 d_2\Phi(k_w)=0,\qquad
 \Hess\Phi[(\lambda k_v,k_w),(\lambda k_v,k_w)]<0 .
\end{equation}
All strict bounds at the specified contacts have uniform margins on
compact ranges. The localization, nonvanishing and tangent conclusions
hold also for sufficiently small $C^2$ perturbations on those ranges.
Both points may be in the collar extension.
\end{lemma}

Allowing $\lambda$ to differ from one is useful when the metric has
negative sectional curvature. The speed is used only for the second
variation, so it can be negative or zero. Part (1) will first be used
to obtain the segments and then to construct the sides for a moving
window. Part (2) allows the time coordinates to be far apart. Its
monotonicity will give spatial graphs for the stationary problem.

\subsection{A direction with two admissible successors}
Let $F$ be a witness with $(0,x_0)\in F$. At every wall contact it
satisfies at least the tests with $\pnu S<0$. Fix a closed
$\eta$-neighborhood $H$ of $F$ in $\R\times D$, using product distance.
Given a half-time $a\ge b$ and a small step $h>0$, put
\[
 B_a=\{(s,y): |s|\ge a\},\qquad
 Z_\pm(s,y;w)=(s\pm h,\Pi\exp_y(\pm hw)),\qquad |w|_g=1 .
\]
Define the decreasing sets
\begin{equation}\label{eq:game}
 A_0=B_a\cup H,\quad
 A_{j+1}=B_a\cup
 \{(s,y)\in H:\ \exists\, w,\ |w|=1,\quad Z_+,Z_-\in A_j\},
 \qquad A_\infty=\bigcap_{j\ge0} A_j .
\end{equation}
All sets are closed, by continuity and compactness of the unit spheres
in local frames. For a point of $A_\infty$ with $|s|<a$, compactness
of the decreasing sets of admissible directions gives a single $w$
with both successors in $A_\infty$.
No propagation law for the linear wave at reflection is being assumed.

\begin{proposition}\label{prop:game}
For each $\eta>0$ there exists $a_1>b$ such that, for any fixed
$a\in[b,a_1]$ and all sufficiently small $h>0$, $(0,x_0)\in A_\infty$.
\end{proposition}

\begin{proof}
We argue by contradiction at the first iteration at which the
excluded set touches a comparison level. On $F$, an admissible
test needs one tangent as in \eqref{eq:test}. On the limiting
excluded set we will obtain the Hessian inequality for every
tangent when the differential is spacelike and the wall sign holds
at boundary contacts. We combine the tests at a product minimum.

\step{Step 1. First contact.}
For the neighborhood radius $\eta$ in \eqref{eq:game}, use
\lem{lem:profiles}(1) with localization tolerance less than $\eta/4$.
Set $a_1=b_1$ and add $\theta(\psi_0(x)+\psi_0(y))$ to $\Phi$
for fixed sufficiently small $\theta>0$. Continue to denote the
result by $\Phi$. By the wall derivative of distance and radial
monotonicity, $-\Phi$ has strictly negative outward derivative in
each variable at wall contacts of the zero level. The perturbed
function is positive on $F$ paired with points at distance at least
$\eta$ from $F$ in the output slab, and negative at the pair of
equal specified middle points.

Suppose the middle point is lost along a sequence $h\downarrow0$.
The sets $L_j^h=\overline{(\R\times D)\setminus A_j}$ are compact
in $[-a,a]\times D$ and increasing. Off $L_0^h$, every point of
$L_j^h$, $j\ge1$, has for \emph{every} direction at least one successor
in $L_{j-1}^h$. This follows on the open complement from
\eqref{eq:game} and on its closure by approximating directions and
passing to a fixed sign along a subsequence. The set $L_0^h$ is
independent of $h$ and is separated from $F$ as above.
Choose the first $j=j(h)$ for which $L_j^h$ is nonempty and
$\min_{F\times L_j^h}\Phi\le0$. Such a $j$ exists because the
middle point is eventually excluded for this $h$. The minimum is at least $-Ch$.
Indeed a minimizing second point lies off $L_0^h$ and has a successor
at distance $O(h)$ in the preceding set. Passing to a Hausdorff limit
$L$ of $L_{j(h)}^h$, we obtain
\begin{equation}\label{eq:firstcontact}
                          \min_{F\times L}\Phi=0 .
\end{equation}
Near a minimizing pair the input time is interior and the output
point avoids the initial excluded set.

\step{Step 2. The maximum property of $L$.}
Near that output point, let $S$ have a local maximum on $L$ with
spacelike differential and with $\pnu S<0$ at a wall contact. Then
\begin{equation}\label{eq:alltan}
 \Hess S[k_w,k_w]\le0
        \quad\text{for every unit } w\text{ with }dS(k_w)=0 .
\end{equation}
First make the maximum strict by subtracting a small squared distance.
Maximizers on $L_{j(h)}^h$ in a compact patch converge to the contact.
For each specified tangent, choose unit directions at these points
converging to $w$ and \emph{exactly} tangent to the test there.
This is possible by the spacelike inequality and the implicit function
theorem on the sphere. One of the two successors stays in
$L_{j(h)}^h$. Projection, if needed, increases $S$ by the strict wall
sign. Hence the unprojected endpoint value cannot exceed the maximum.
The first derivative in the geodesic Taylor expansion is zero, so
either sign gives the required second derivative bound. Let the
strictifying perturbation tend to zero. The proof also applies at
$|s|=a$ since $S$ is ambient.

\step{Step 3. The joint second derivative.}
We use the elliptic theorem on sums of Crandall, Ishii and Lions
\cite[Theorem~3.2, (3.8)]{CIL} in the following form. For two locally
compact subsets of Euclidean spaces and a $C^2$ function $\Phi$ with
a relative minimum on their product, put $H_\Phi=D^2\Phi$ at the
minimum. For each $\tau>0$ there are symmetric matrices $X,Y$ with
\begin{equation}\label{eq:cil}
 \begin{gathered}
 (d_1\Phi,X),\ (d_2\Phi,Y)\quad\text{closed upper second jets
 of zero on the respective sets},\\
           \operatorname{diag}(X,Y)\le H_\Phi+\tau H_\Phi^2 .
 \end{gathered}
\end{equation}
This is the cited theorem applied to two identically zero functions.
Appendix~\ref{app:sums} derives this special case.
An upper jet $(p,Q)$ means that for displacements $h'$ in the set,
$0\le p\cdot h'+Q[h',h']/2+o(|h'|^2)$. Closed jets are limits at
nearby points. Thus the \emph{negative} jet is used in a maximum
test, first subtracting a small positive squared distance from the
negative quadratic and then passing to limits.

Apply \eqref{eq:cil} at \eqref{eq:firstcontact} in separate normal
coordinates, so $H_\Phi$ is the product covariant Hessian there.
The Christoffel corrections at nearby points tend to zero, and the
strict wall signs persist whenever required. Since $d_1\Phi\ne0$,
\eqref{eq:test} and compactness of directions give some tangent
$k_v$ with $X[k_v,k_v]\ge0$. By \lem{lem:profiles}, $d_2\Phi$ is
spacelike. Hence \eqref{eq:alltan} gives $Y[k_w,k_w]\ge0$ for
every tangent at the second point, since each can be approximated
at the nearby jets. Choose $\lambda,w$ from \eqref{eq:pair}. On
$(\lambda k_v,k_w)$ the left side of the matrix inequality is
nonnegative and the right side strictly negative for small enough
$\tau$. The uniform strict margin and the bound on $\lambda$ allow
for dependence of the jets on $\tau$. This contradiction proves
the proposition.
\end{proof}

\section{Strictly curved sides and nested spatial fronts}\label{sec:fronts}
We now use both successors of each segment to prevent an exposed end.
This produces an open set on which to build the solution. In the
stationary problem we need a stronger property throughout a band of
levels, since the solution in the interior of the set will be cut off
in space alone.

\begin{definition}\label{def:sides}
Let $D_i$ be finitely many smooth real functions on a time slab times
$D$, let $d_*=\max_i D_i$, and put $U=\{d_*>0\}$. A branch is active
where $D_i=d_*$. We require at each active zero $D_i=d_*=0$ that
\begin{equation}\label{eq:sides}
 \begin{gathered}
 |d_xD_i|>|\partial_tD_i|,\qquad
 \exists\,v,\quad |v|=1,\quad dD_i(k_v)=0,\quad
                        \Hess D_i[k_v,k_v]>0,\\
 \pin D_i>0,\qquad v_{\rm in}\ne0\quad\text{at the wall}.
 \end{gathered}
\end{equation}
Here $\pin=-\pnu$ and $v_{\rm in}=\langle v,-\nu\rangle$.
We call the sets cut out by such functions admissible. The
differential inequalities refer to each active branch separately.
\end{definition}

The following proposition gives the two support geometries. All
neighborhoods are relative to the physical space.

\begin{proposition}\label{prop:front}
Suppose that $F$ is a witness containing $(0,x_0)$.
\begin{enumerate}
\item In any open neighborhood of $F$ in $\R\times D$ there is,
on a slightly enlarged closed time slab, an admissible $U$ with
$(0,x_0)\in U$ and $\{d_*\ge0\}$ contained in the neighborhood.
\item If $F\subset J\times K$ for a compact spatial $K$, then in
any open $O\supset K$ there exist $a>0$ and a finite maximum
$m=\max_i m_i$ of smooth spatial functions such that
\begin{equation}\label{eq:spatialfront}
       m(x_0)>a,\qquad \{m\ge-b-a\}\subset O.
\end{equation}
At every $-b-a\le m=m_i\le a$,
\begin{equation}\label{eq:spatialcond}
 \begin{gathered}
 |dm_i|>1,\qquad \exists\,v,\quad |v|=1,\quad dm_i(v)=-1,\quad
                         \Hess_g m_i[v,v]>0,\\
 \pin m_i>0,\qquad v_{\rm in}\ne0\quad\text{at the wall}.
 \end{gathered}
\end{equation}
In particular $d_*=|t|+m(x)$, with branches $\pm t+m_i(x)$,
gives an admissible $U$ on any slightly enlarged slab
$|t|\le b+\sigma$, $0<\sigma<a$.
\end{enumerate}
\end{proposition}

\subsection{Envelopes of short segments}
The two constructions share the same finite covering argument.
Apply \prop{prop:game} in a small neighborhood of $F$. Write
$a_g$ for the terminal half-time in \eqref{eq:game}. We then
choose a fresh comparison from \lem{lem:profiles}. Its input time
$t$ at $\Phi\le0$ and its output time $s$ have the following ranges.
\[
\begin{array}{c|c|c|c}
 \text{part of \prop{prop:front}} & a_g & \text{input }t & \text{output }s\\ \hline
 (1) & b & |t|<b & |s|\le b_1,\quad b_1>b\\
 (2) & b_+>b & |t|<b_+ & -c_0\le s\le b+c_0
\end{array}
\]
In (1) the comparison enlarges the output slab while keeping $t$
close to $s$. In (2) we first choose $b_+$ as allowed by
\prop{prop:game}, then use $\rho_s>0$ to invert levels in $s$.
Both comparisons localize in space. We choose $h$ last.

For a retained state $(t_i,x_i)\in A_\infty$, $|t_i|<a_g$,
choose a direction $v_i$ with both successors retained. Define
\begin{equation}\label{eq:tubes}
 \begin{aligned}
  X_i(t)&=\exp_{x_i}((t-t_i)v_i),\\
  D_i(s,y)&=\max_{|t-t_i|\le h}
  \{\rho(t,s)-\ell(X_i(t),y)-\theta\psi_0(y)
                                +\zeta(h^2-2(t-t_i)^2)\}.
 \end{aligned}
\end{equation}
Here $t_i$ is fixed, $t$ varies along the segment and $s$ is the
time at which we evaluate the branch. We use the geodesic in the
extension without projection. Choose
$\theta>0$ small, then $\zeta>0$ small enough for the perturbation
conclusions of \lem{lem:profiles}. The wall term is absent on a closed
manifold. There exists $\gamma>0$ such that every nonnegative candidate
inside the braces has $|t|<a_g-3\gamma$ and is in the short distance
region. These choices are uniform for small $h$.

Select a finite net in $A_\infty\cap\{|t_i|\le a_g-\gamma\}$, including
the specified middle point, with mesh $\delta_h<\zeta h^2/10$.
If an endpoint $t=t_i\pm h$ contributes a nonnegative value, the
projected successor belongs to the compact set covered by the net.
Choose a state $(t_j,x_j)$ within $\delta_h$ of it and use the
\emph{same} $t$ in $D_j$. By \eqref{eq:proj},
\[
 \ell(X_j(t),y)\le\ell(\Pi X_i(t),y)+2\delta_h
                 \le\ell(X_i(t),y)+2\delta_h .
\]
The last term of \eqref{eq:tubes} increases from $-\zeta h^2$ to
at least $\zeta h^2/2$. Thus the endpoint cannot give a maximum
at an active zero of $D_*=\max_i D_i$. The quadratic gain
would not in general absorb a projection loss of order $h$,
as in the annulus following \eqref{eq:proj}.

At any such zero, the maximizing parameter of the active branch is
interior. The entire short segment is in the region of convexity of
$\ell(\cdot,y)$ along geodesics, by the localization at the maximum
and smallness of $h$. Strict concavity in $t$ gives uniqueness and
smooth dependence of the maximizer. The first derivative in $t$
is zero, precisely the first tangency in \lem{lem:profiles} for the
perturbed comparison. Thus $dD_i$ is spacelike and annihilates $k_w$
from \eqref{eq:pair}. To estimate its Hessian, move the second point
along the geodesic with velocity $k_w$ and the input parameter with
speed $\lambda$. The trial value in braces agrees with $D_i$ at
the contact and is bounded above by it nearby. Its second derivative
is positive by \eqref{eq:pair}. Thus $\Hess D_i[k_w,k_w]>0$.
At an output wall point,
\[
 \pin D_i=\partial_{\nu_y}\ell(X_i(t),y)+\theta\ge\theta-Ch>0 .
\]
Here $\partial_{\nu_y}\ell(x_i,y)\ge0$ and $\ell$ has fixed smooth
bounds. Every inequality in \eqref{eq:sides} except possibly
transversality has been obtained.

\subsection{Smoothing the branches and inverting the levels}
The local smoothness at active zeros is sufficient to obtain a finite
family of globally smooth defining functions. We first work without
the condition $v_{\rm in}\ne0$, leaving clearance for a perturbation.

\begin{proof}[Proof of \prop{prop:front} up to transversality]
\textbf{(1)}
Take a closed output slab slightly smaller than $[-b_1,b_1]$ and still
strictly larger than $J$. For the net in \eqref{eq:tubes} the open set
\[
             \{D_*>0\}=\bigcup_i\{D_i>0\}
\]
contains $(0,x_0)$ by taking $t=0$ at the middle state.
To keep $\{D_*\ge0\}$ in the prescribed neighborhood, choose
successively a small neighborhood radius in \eqref{eq:game}, a
small localization tolerance in \lem{lem:profiles} and a small
step. Indeed a contributing
state is near $F$, its moving point differs by $O(h)$, and both time
and spatial distances to the output are small.

For each $i$, the set $\{D_i=D_*=0\}$ is compact. Cut $D_i$ off to a
negative constant outside its smooth neighborhood, by interpolation
equal to $D_i$ near this compact set. Empty active sets need only the
negative constant. No new nonnegative point is introduced. By finiteness
the positive union agrees with the old one near $\{D_*=0\}$. The
remaining uncovered part of the old positive set has closure compact
in that open set. Cover it by finitely many positive regions of smooth
bumps minus positive constants, with even their nonnegative regions
contained in the old open set. The new union now agrees with the old
one and all its active zeros have the required jets.

\step{(2)}
With the increasing comparison, every function in \eqref{eq:tubes}
and their maximum are strictly increasing in $s$ with difference
quotients bounded above and below by positive constants. This follows
by comparing the same trial parameters, using the bounds on $\rho_s$
on the compact range. Also $D_*(-c_0,x_0)>0$, and $D_*<0$ outside
$O$ for all $s$ by spatial localization. Define the clipped height by
\[
 m_*(y)=-\inf\{s\in[-c_0,b+c_0]:D_*(s,y)\ge0\},
\]
setting $m_*(y)=-b-c_0$ if the set is empty. The uniform lower
bound on the difference quotients gives continuity also at the
clipping levels. We have $m_*(x_0)=c_0$ and $m_*=-b-c_0$ off $O$.

On $-b-3c_0/4\le m_*\le3c_0/4$ the zeros are interior. Each active
function gives a smooth local root $D_i(-m_i(y),y)=0$ since
$\partial_s D_i>0$. Locally $m_*=\max_i m_i$, as inactive functions
have a strict gap and the family is finite. Near the contact
\[
                   D_i(s,y)=(s+m_i(y))L_i(s,y),\qquad L_i>0 .
\]
On tangent vectors at the zero the Hessian is $L_i$ times that of
$s+m_i$. We obtain \eqref{eq:spatialcond} except for transversality.

Use a finite cover of the closed band by smaller root charts. On each
larger chart $m_i\le m_*$. Interpolate to a common constant
$C_-<-b-c_0-1$ by $(1-\alpha^2)m_i+\alpha^2 C_-$ with smooth
$0\le\alpha\le1$ vanishing on the smaller patch and one near the
chart edge. At equality with $m_*$ in the band we have $\alpha=0$
and $d\alpha=0$, so the first two jets are unchanged. Add a plateau
equal to $c_0/2$ on $\{m_*\ge3c_0/4\}$ and equal to $C_-$ outside
$\{m_*>c_0/2\}$, with values between the two constants. In its
transition the other branches already attain $m_*$. Denote the
resulting finite maximum by $m$ and put $a=c_0/4$. The plateau
gives $m(x_0)\ge c_0/2>a$, and off $O$ we have
$m\le m_*=-b-c_0<-b-a$. This proves \eqref{eq:spatialfront}.
On $-b-a\le m\le a$ and even on a slightly wider band, the root
branches attain $m_*$ and the plateau is inactive. Thus $m=m_*$
there and the active branches satisfy \eqref{eq:spatialcond}
except for transversality.
\end{proof}

\subsection{Obtaining transverse incidence}
The later reflection argument needs a tangent light direction that
is transverse to the physical wall. At a glancing contact we change
the defining functions, using the available clearance.

\begin{proof}[Completion of the proof of \prop{prop:front}]
We treat \eqref{eq:sides} first. Call a unit tangent direction good
if it gives the strict Hessian inequality. Since the differential
is spacelike, a good direction can be continued locally under small
$C^2$ perturbations, by the implicit function theorem on the sphere.
Transversality is open if it holds.

At a wall contact with no transverse good direction choose a glancing
one $K'=\partial_t+v$. For $d=2$ extend $v$ as a local unit tangent
field on the boundary curve. For $d>2$ the space-time differential
of the branch restricted to the wall must be zero. Indeed the good
directions contain a relatively open part of the $(d-2)$-sphere cut
out by $d_xD_i(v)=-D_{i,t}$ in the unit sphere. That part spans
its affine hyperplane. If all these vectors lie in the tangent
hyperplane of the wall, the two hyperplanes coincide. This gives
$D_{i,t}=0$ and $d_xD_i$ normal. In this case extend $v$ by any
smooth local unit tangent field on the wall, independent of time.
In either case, differentiating on the wall gives
\begin{equation}\label{eq:tilt}
 K'(K'D_i)=\Hess D_i[K',K']+dD_i(\nabla_{K'}K')>0.
\end{equation}
The tangential acceleration vanishes in dimension two, and in higher
dimensions its pairing with the differential is zero. The normal
acceleration is weakly inward by $\II\ge0$.

Use a patch where \eqref{eq:tilt} persists, with a smaller closed
subpatch. In dimension two retain a good direction so close to the
chosen one that, if glancing, it must equal $K'$. For any current
branch $D'$ sufficiently $C^2$-close to $D_i$ replace it by both
functions
\begin{equation}\label{eq:tiltcopy}
                  D'\ \pm\ \eps\chi\,\widetilde{K'D'} .
\end{equation}
Here $\chi=1$ near the closed subpatch, is supported in the chosen
patch, and the tilde denotes smooth extension of the restriction to
the wall along normals. On the closed subpatch each maximizing copy
has $K'$ derivative of absolute value at least $c\eps$. The maximizing
sign agrees with that of $K'D'$ when it is nonzero, and either sign
works at zero by \eqref{eq:tilt}. This excludes the glancing-only
possibility in both dimensions.

For each original branch cover its compact active wall locus by the
interiors of finitely many such closed subpatches and closed patches
where transversality already holds. Process the required perturbations
in turn, at each step for all descendants of the relevant branch.
Take the new perturbation small enough to preserve all properties
already obtained on earlier closed patches. This is possible by
compactness, since limits of maximizing copies under vanishing
perturbations are maximizers before the change. The same argument
keeps all active zeros inside the chosen neighborhoods and preserves
the other strict conditions, the specified positive point and the
required separation. For \eqref{eq:spatialcond} apply the argument to
$s+m_i$ with spatial patches and cutoffs. In \eqref{eq:tiltcopy} use
the extension of $1+v m_i$, which is independent of $s$. Thus the
graph form persists throughout the band. Decrease $a$ to retain
clearance and use time reversal for the other sign of $t$.
\end{proof}

The inequalities in \eqref{eq:sides} persist with uniform strict
bounds and suitable local choices of direction at active points with
$0<d_*$ sufficiently small. For the spatial graphs they hold whenever
the active spatial height is in the reserved band. Near the wall one
can choose the direction with normal component bounded away from
zero. By reversing the entire tangent if necessary we shall use
$(\epsilon,v)$, $\epsilon=\pm1$, with $v$ pointing inward there.

\section{Real scalar correction at characteristic zeros}\label{sec:corr}
We turn to the analytic part of the converse. For the two open
regions constructed in \prop{prop:front} we seek exact smooth
solutions with prescribed support.
Lemmas~\ref{lem:small} and~\ref{lem:choose} below give the defect
and jet estimates needed to correct an approximate solution.

\begin{proposition}\label{prop:realize}
On a compact time slab suppose a finite family has
\eqref{eq:sides}, with the same conditions on a slightly larger
slab. Assume $U$ meets the middle slice.
\begin{enumerate}
\item There are a smooth real scalar $V$ and a smooth real
Dirichlet solution $u$ of $Pu=Vu$ with $\supp u=\overline U$
on the slab.
\item For $d_*=|t|+m$ with \eqref{eq:spatialfront} and
\eqref{eq:spatialcond}, on $|t|\le b+\sigma$, $0<\sigma<a/4$,
one may prescribe any integer $k\ge0$ and require
$V=N^2+R$, $\|R\|_{C^k}\le e^{-c_k N}$ for every sufficiently
large real $N$, with $c_k>0$ independent of $N$. The perturbation
$R$ is flat at the exposed sides and at the physical wall.
\end{enumerate}
Support here is relative to the slab. We construct the fields on a
slightly larger interval before restriction.
\end{proposition}

We prove this proposition in Sections~\ref{sec:corr}--\ref{sec:assembly}.
The trial field will be a locally finite sum inside $U$, with a common
positive comparison function there. Its defect relative to that
function must be small even where the field vanishes. We first
describe an algebraic correction and a way of choosing real coefficients
for which it works.

\subsection{Four expressions in a two-jet}
For a smooth real field $g_0$ write
\begin{equation}\label{eq:generators}
 G_1=g_0,\quad G_2=Q=G(dg_0,dg_0),\quad
 G_3=S=G(dg_0,dQ),\quad G_4=Z=G(dQ,dQ).
\end{equation}
Under constant scaling of $g_0$ their degrees are $1,2,3,4$.
The equality $g_0=Q=0$ describes a possible characteristic zero.
An exponential change of the field handles a defect in the ideal
generated by $g_0,Q$, as in the real-zero correction in
\cite[(4.20)--(4.25)]{LLZZ}. We first arrange membership in such
an ideal even at points where both functions vanish.

Let $V_0$ be smooth and real, $F=(P-V_0)g_0$, and $h>0$ a smooth
function on the open region in use. Suppose
$\sum_{j=1}^4|G_j|/h^j>0$. Set
\begin{equation}\label{eq:repair}
 \Gamma_j=\frac{h^{-j}(G_j/h^j)}{\sum_{l=1}^4(G_l/h^l)^2},
 \quad A_1=-F \Gamma_3/2,\quad B_1=-F \Gamma_4/2,\qquad
 w=g_0+A_1g_0 Q+B_1Q^2 .
\end{equation}
Since $\sum \Gamma_jG_j=1$, we have
$F+2A_1 S+2B_1 Z=F(\Gamma_1g_0+\Gamma_2 Q)$.
Expanding all products therefore gives
$(P-V_0)w=C_1g_0+C_2Q$, with
\begin{equation}\label{eq:ideal}
 \begin{aligned}
 C_1={}&F \Gamma_1+A_1 P Q+Q P A_1+2G(dA_1,dQ),\\
 C_2={}&F \Gamma_2+A_1 F+2G(dA_1,dg_0)+2B_1P Q\\
       &\hspace{12mm}+Q(P B_1-V_0B_1)+4G(dB_1,dQ).
 \end{aligned}
\end{equation}
To express this identity in terms of the new field, write
\[
 U_1=A_1dQ+Q\,dA_1,\quad U_2=A_1dg_0+2B_1dQ+Q\,dB_1,\quad
 L_1=g_0 U_1+Q U_2 .
\]
Then $dw=dg_0+L_1$ and, with $Q_w=G(dw,dw)$,
\begin{equation}\label{eq:T}
 \binom{w}{Q_w}=\mathcal T\binom{g_0}{Q},\qquad
 \mathcal T=
 \begin{pmatrix}
 1+A_1Q&B_1Q\\
 G(2dg_0+L_1,U_1)&1+G(2dg_0+L_1,U_2)
 \end{pmatrix}.
\end{equation}
When $\mathcal T$ is invertible put
$(\alpha,2\beta)=-(C_1,C_2)\mathcal T^{-1}$. Now
$(P-V_0)w+\alpha w+2\beta Q_w=0$. With $\varphi=\beta w$ we get
\begin{equation}\label{eq:gauge}
 u=e^\varphi w,\qquad
 V=V_0-\alpha+2G(dw,d\beta)+P\varphi+G(d\varphi,d\varphi),
 \qquad Pu=Vu .
\end{equation}
Indeed $2G(d\varphi,dw)=2\beta Q_w+2wG(dw,d\beta)$, which cancels
the term independent of $w$. No quotient by $g_0$ or $Q$ occurs.

We give the bounds for this construction in a form that permits a
weight vanishing to infinite order at the sides. All derivatives
below are taken before division by the indicated weight.

\begin{lemma}\label{lem:small}
At points of an open set let $\Lambda\ge2$ be a size parameter which
need not be smooth. Suppose that, for $0\le l\le k+10$,
\begin{equation}\label{eq:polybounds}
 \frac{|\nabla^l g_0|+|\nabla^l h|}{h}+|\nabla^l V_0|
 \le C_l\Lambda^{B_l},\qquad
 \sum_{j=1}^4 |G_j|/h^j\ge\Lambda^{-B}.
\end{equation}
Given $k\ge0$ and $J_0>0$, there is $J_1$ depending only on these
exponents, $k,J_0$ and the dimension, such that if
$|\nabla^l F|\le C_l h\Lambda^{-J_1}$ for $0\le l\le k+10$,
then for $\Lambda$ sufficiently large \eqref{eq:T} is invertible and
\begin{equation}\label{eq:smallout}
 \frac{|\nabla^l(u-g_0)|}{h}+|\nabla^l(V-V_0)|
                     \le\Lambda^{-J_0}\qquad(0\le l\le k).
\end{equation}
The field change can also be required to preserve half the lower
bound in \eqref{eq:polybounds} for the four expressions of $u$.
\end{lemma}

\begin{proof}
Assign weight $h$ to $g_0,F$ and their derivatives, weight one to
$V_0$ and its derivatives. The derivatives of $G_j$ cost $h^j$
times powers of $\Lambda$. Each derivative of $h^{-1}$ costs
$h^{-1}$ times a power by the reciprocal rule. The denominator in
\eqref{eq:repair} is at least $\Lambda^{-2B}/4$, so the derivatives
of $\Gamma_j$ have weight $h^{-j}$ with polynomial losses. In
\eqref{eq:ideal} the weights of $C_1,C_2$ are $1,h^{-1}$, and in
$\mathcal T-\id$ the entry $(i,j)$ has weight $h^{i-j}$.
Each term of these differences and coefficients contains a derivative
of $F$ of some order, including possibly zero. Thus all are bounded
after division by their weights by $C\Lambda^{B'-J_1}$ for a fixed
$B'$ independent of $J_1$. The estimates apply through $k+2$
derivatives of the coefficients and matrix, since the four expressions
use two derivatives and \eqref{eq:ideal} uses two more.

In particular conjugating $\mathcal T$ by
$\operatorname{diag}(h^{-1},h^{-2})$ gives a matrix close to the
identity. Its determinant is bounded below by $1/2$ and has weight
one. The adjugate and reciprocal rules give the same weighted estimates
for $\mathcal T^{-1}-\id$, with possibly larger polynomial losses.
Hence $\alpha,\beta$ have respective weights $1,h^{-1}$ with the same
small factor up to powers. In \eqref{eq:gauge} the exponent $\beta w$
and its needed derivatives are small. All terms of the two differences
in \eqref{eq:smallout} again contain at least one small factor, using
$e^\varphi-1=\varphi\int_0^1e^{s\varphi}\,ds$.
There are only finitely many products and derivative orders.
Increasing $J_1$ gives \eqref{eq:smallout} with any prescribed power,
also through two field derivatives if $k<2$. A sufficiently large
power through those two derivatives gives the last assertion by
\eqref{eq:generators}. No derivative of $\Lambda$ was used.
\end{proof}

\subsection{A choice of coefficients on all scales}
To apply \lem{lem:small} we will have many approximate solutions
called columns, since their jets will be used as columns of matrices.
For an exact solution the equation gives one relation among the
rows of the two-jet. We show that freedom in all the other rows
suffices when the defects of the chosen columns are small.

Let $n=d+1$ and use local orthonormal frames for the product metric,
with the time vector first. Write $G=\operatorname{diag}(-1,1,\ldots,1)$
in such frames. A normalized jet at a point is
\begin{equation}\label{eq:njet}
       (v,p,B)=(g_0,dg_0,\nabla^2g_0)/h .
\end{equation}
The last row group consists of the entries of a symmetric $n\times n$
matrix. In particular $p$ is a covector, and the Euclidean orthogonal
projection onto $p^\perp$ will be denoted by $\pi_p$.

\begin{lemma}\label{lem:choose}
Let a subset of the physical interior of a compact space-time slab
be covered by countably many sets $S_j$ with parameters
$\Lambda_j\ge 2$ such that $\sum_j\Lambda_j^{-2}=o(1)$ as an external
parameter tends to infinity. Consider a fixed real smooth function
plus a locally finite sum of smooth real columns with coefficients
in $[-1,1]$. Suppose the following bounds hold uniformly on each
$S_j$, with powers independent of $j$ and of the external parameter.
\begin{enumerate}
\item All normalized jets \eqref{eq:njet} and their first derivatives
are bounded by $C\Lambda_j^C$ for every choice of the coefficients.
The bounds hold on a neighborhood of radius at least
$C^{-1}\Lambda_j^{-C}$ in local charts.
\item At each point, for some choice of one omitted diagonal Hessian
entry, a group of at most $C\Lambda_j^C$ columns maps onto the remaining
normalized rows, with a linear right inverse of norm at most
$C\Lambda_j^C$. The entries of these columns are polynomially bounded.
On these columns the normalized defects $(P-V_0)g_{\rm col}/h$
are bounded by $C_J\Lambda_j^{-J}$ for $J$ sufficiently large compared
to the preceding powers.
\end{enumerate}
Then for all sufficiently large external parameters one can choose the
coefficients so that on every $S_j$
\begin{equation}\label{eq:choice}
                  \sum_{l=1}^4 |G_l|/h^l\ge\Lambda_j^{-C'}
\end{equation}
for one fixed $C'$. Only a finite defect power is required, and the
power $C'$ can be chosen independently of the multiplicative constants
in the hypotheses.
\end{lemma}

\begin{proof}
Take independent uniform coefficients in $[-1,1]$. We establish two
small-probability bounds, each with one more power of the tolerance
than the space-time dimension. Work on $S_j$ and write $\Lambda=\Lambda_j$.

\step{Step 1. Pointwise density.}
The number of retained rows is fixed. By the minors formula for the
determinant of a Gram matrix, at each point some square submatrix
of the retained rows has determinant at least $c\Lambda^{-C}$ in
absolute value. Indeed the product of singular values has a polynomial
lower bound, and there are only polynomially many minors.
Condition on all coefficients outside this square choice. The
remaining normalized rows have density bounded by $C\Lambda^C$ with
respect to their Lebesgue coordinates. The omitted row is an affine
function of them. At fixed $v,p$ the resulting Hessian hyperplane
has a normal matrix arbitrarily close to $G$ after a choice of
normalization. To see this, express the defects of the chosen columns
as a linear functional of the retained rows using the inverse minor.
Its coefficients are at most $C_J\Lambda^{C-J}$. The equation in
covariant rows is $\tr(GB)-V_0 v=$ normalized defect, and the omitted
entry has coefficient $\pm1$. The other columns and fixed function
only translate this relation. Thus a single sufficiently large $J$
works, and the coordinate and surface measures on the Hessian section
are uniformly comparable.

\step{Step 2. Two excluded events.}
At a point the probability of $|v|+|p|<r$ is at most
$C\Lambda^C r^{n+1}$, by integration in the polynomially bounded
box of retained coordinates. A net in $S_j$ of mesh
$c\Lambda^{-C_1}r$ suffices to detect the event with doubled
tolerance for $C_1$ large, by hypothesis (1). There are at most
$C\Lambda^C r^{-n}$ net points, by packing in finitely many charts.
Taking $r=\Lambda^{-B_1}$ with $B_1$ large gives probability at most
$C\Lambda^{-2}$ that the event occurs anywhere in $S_j$.

Next put $q=dQ/h^2=2BGp$, by metric compatibility. At $|p|\ge r/2$
exclude the simultaneous inequalities
\begin{equation}\label{eq:event}
 |v|<\eps,\qquad |G(p,p)|<\eps,\qquad |\pi_p q|<\eps .
\end{equation}
At a point, even with $|p|\ge r/4$, their probability is bounded by
$C\Lambda^C\eps^{n+1}$. Indeed the value row contributes $2\eps$.
The $p$-volume costs $C\Lambda^C\eps$, by splitting according to a
coordinate of magnitude at least $r/(4\sqrt n)$ and its sign, then
integrating in that coordinate. At fixed $v,p$, the map $B\mapsto BGp$
on the direction space of the Hessian hyperplane is onto $\R^n$.
An annihilator $y$ would give
$\operatorname{sym}(y\otimes Gp)$ proportional to its normal.
The latter has rank $n\ge3$, whereas the former has rank at most two.
The proportionality factor must be zero, which implies $y=0$.
By compactness for $|p|=1$ and normals in a small closed neighborhood
of $G$, the right inverse costs $C/|p|$. After projection we still
have $n-1$ independent rows. Integration on the bounded portion of
the Hessian hyperplane therefore contributes $C\Lambda^C\eps^{n-1}$.

The derivatives of $\pi_p q$ cost a power of $\Lambda$ where
$|p|\ge r/4$. A net of mesh $c\Lambda^{-C_2}\eps$ with $C_2$ large
detects \eqref{eq:event} at the relaxed lower bound and doubled
tolerance. Choose $\eps=\Lambda^{-B_2}$ with $B_2$ sufficiently large
after $B_1$. The probability of such a failure on the set is at most
$C\Lambda^{-2}$. These are two unconditional estimates. Summing both
over $j$ leaves positive probability of avoiding both events.

\step{Step 3. The Lorentz form.}
The normalized quantities in \eqref{eq:choice} are the absolute values
of $v,G(p,p),G(p,q),G(q,q)$. Suppose they are all less than
$\Lambda^{-B_3}$ with $B_3$ large. Then $|p|\ge r/2$.
By a spatial rotation write $p=(p_0,p_1,0,\ldots,0)$ with
$p_1\ge cr$. We have
\[
 \left|q_1-\frac{p_0}{p_1}q_0\right|\le\frac{|G(p,q)|}{p_1},
 \qquad
 \left|1-\frac{p_0^2}{p_1^2}\right|=\frac{|G(p,p)|}{p_1^2}.
\]
In $G(q,q)=-q_0^2+q_1^2+\sum_{i\ge2}q_i^2$ these bounds imply
$\sum_{i\ge2}q_i^2\le C\Lambda^{C-B_3}$. Also
$|q_0-p_0 q_1/p_1|\le C\Lambda^{C-B_3}$.
Thus $|\pi_p q|<\eps$ for sufficiently large $B_3$, a contradiction
to exclusion of \eqref{eq:event}. All choices involve only the
polynomial exponents, increasing the starting parameter to absorb
fixed constants. This proves \eqref{eq:choice}.
\end{proof}

It remains to produce the groups of columns in \lem{lem:choose}.
Near the sides we omit one pure spatial second derivative in an
orthonormal frame. In the interior construction for stationary
supports we omit $\partial_t^2$. Both entries have coefficient of
absolute value one in the equation.

\section{Approximate waves along the sides}\label{sec:packets}
We call each approximate field along a side a \emph{side column}.
We construct groups of these columns for \lem{lem:choose}.
Each column is localized by the increase
of a defining function along a tangent geodesic. This permits a
real phase, with a second, reflected phase near a Dirichlet wall.
We prove the defect estimate in \eqref{eq:colbound} here and the
jet assertion in \secname{sec:rank}.

\subsection{Scales and the local assertion}
Use the geometry of \prop{prop:realize}, with a small additional
time interval for the constructions. Let $N$ be a large real number
and put
\begin{equation}\label{eq:scales}
 p=12,\qquad L=\kappa N,\qquad
 H_i(z)=
 \begin{cases}\exp(-L D_i(z)^{-p})& D_i(z)>0,\\
 0& D_i(z)\le0,\end{cases}
 \qquad H=\sum_i H_i .
\end{equation}
We take $0<\kappa<1$ small after prescribing a finite number of
error powers. The coefficient $V_0$ is smooth and real and satisfies
\begin{equation}\label{eq:vpoly}
                    |\nabla^l V_0|\le C_l N^{C(l+1)},\quad l\ge0 ,
\end{equation}
with exponents independent of $\kappa$. In the stationary construction
$V_0=N^2$. Let $\bar r$ be the distance to the physical wall capped
at a fixed small positive collar radius, or one on a closed manifold.

At a center $z_0=(t_0,x_0)$ in $U$, including possible wall points,
choose an active branch $D_i$ and write
\begin{equation}\label{eq:mu}
 d_0=d_*(z_0),\qquad \delta=\min(d_0,\delta_0),\qquad
                  \mu=e^{\kappa^2 N} N/\delta ,
\end{equation}
where $\delta_0<1$ is a sufficiently small fixed cap.
The distinction between $L=\kappa N$ and the term $\kappa^2 N$
in $\log\mu$ will be used in \eqref{eq:budget}. For any fixed
finite list of powers of $\mu$, we first take $\kappa$ small and
then $N$ large. The all-order extension at fixed $N,\kappa$ is a
separate step in \secname{sec:assembly}.

For part (1) of \prop{prop:realize} use centers with $d_0\le\delta_0$.
For part (2) fix $0<a_4<a$ and use the centers with $m(x_0)\le a_4$.
On the enlarged slab we keep $|t|< b+a/2$. Thus
$m(x_0)>-b-a/2$ for the latter centers. By \eqref{eq:spatialcond}
the same strict tangent and wall bounds are available there even at
heights $d_0\ge\delta_0$. All chart and direction choices in what
follows are uniform by compactness of the corresponding closed bands
and \eqref{eq:sides}.

\begin{lemma}\label{lem:packet}
At each such center there is a group of at most $C\mu^C$ smooth
real Dirichlet fields, supported in a ball of radius $C\delta^2$
and in $d_0/2<D_i<2d_0$. They satisfy
\begin{equation}\label{eq:colbound}
 \begin{aligned}
 |\nabla^l f|&\le C_l H_i\mu^{C_l},\\
 |\nabla^l(P-V_0) f|&\le C_{l,J} H_i(\bar r/\mu)^J .
 \end{aligned}
\end{equation}
In a ball of radius $\mu^{-C_0}$ at the center, at each point with
$\bar r>0$, their two-jets divided by $H_i$ map onto the retained
rows after deletion of one specified pure spatial second derivative
in an orthonormal frame. A right inverse on these rows costs at most
$C(\mu/\bar r)^{C_0}$. Near the wall we may omit the second normal
derivative.

The first bound holds for each fixed $l$. The second holds uniformly
for any prescribed finite list of $l,J$ by choosing $\kappa$ small
enough and then $N$ large. For fixed such $N,\kappa$ it holds for
all $l,J$, with constants allowed to depend on $N,\kappa$.
The exponents in the first bound, group size, radius and inverse
can be fixed before specifying the finite list.
\end{lemma}

The distinction between finite uniform estimates and all orders at
fixed $N$ is needed for the $C^k$ estimate and smooth extension,
respectively.

\subsection{Direct and reflected phases}
Write $D'=D_i$. At the center choose a tangent $(\epsilon,v)$ from
the end of \secname{sec:fronts}, and allow its spatial direction to
vary in a spherical ball of radius $\mu^{-B}$ with $B=p+10$.
For a direction in this ball use a real phase
\begin{equation}\label{eq:rayphase}
 \varphi=-\epsilon t+\phi(x),\qquad |d_x\phi|=1 .
\end{equation}
One may take signed distance to a small hypersurface obtained by
exponentiating the perpendicular hyperplane at $x_0$, with the chosen
normal. The normal geodesic coordinates give smooth dependence on
positions and directions and bounded derivatives on uniform charts
in the extension. The raised covector $(d\varphi)^\sharp$ generates
a geodesic flow with time speed $\epsilon$. Write $(a',y)$ for signed
travel and the spatial label at $t=t_0$, with label $0$ at $x_0$.
These are smooth coordinates with uniformly bounded derivatives and
inverse derivatives on small fixed patches.

For $|a'|,|y|\le C\delta^2$ the height $D'$ stays between
$d_0/2$ and $2d_0$. The tangent Hessian bound and Taylor's formula
on the geodesics imply
\begin{equation}\label{eq:tangentrise}
 D'(a',y)-D'(0,y)\ge c(a')^2-C(|y|+\mu^{-B})|a'|.
\end{equation}
Use the transverse profile
\begin{equation}\label{eq:profiledata}
 b_0(y)=H_i(0,y)\exp(-C_1 L d_0^{-p-1}|y|^2).
\end{equation}
Here $H_i(0,y)$ is evaluated at travel zero, in the extended chart
if needed. By the mean value theorem for $-D'^{-p}$, completing the
square in \eqref{eq:tangentrise} and taking $C_1$ large gives
\begin{equation}\label{eq:directdecay}
 b_0(y)\le C H_i(a',y)
       \exp\big(-cL d_0^{-p-1}((a')^2+|y|^2)\big).
\end{equation}
In this estimate $L d_0^{-p-1}\mu^{-2B}=o(1)$. Each derivative of
order $l$ of $b_0$ is bounded by $C_l\mu^{C(l+1)} b_0$.
Use data $b_0$ multiplied by a transverse cutoff supported in
$|y|\le c_y\delta^2$, equal to one in half that ball. Differentiated
data satisfy the same bounds relative to the original $b_0$.

For $\bar r(z_0)\ge c_0\delta^2$ use a direct tube entirely at
distance at least $c_0\delta^2/2$ from the wall. Take both lengths
of signed travel and the transverse radius to be sufficiently small
fixed multiples of $\delta^2$. The small $c_0>0$ is fixed by the
following construction.

When $\bar r(z_0)<c_0\delta^2$ the direct direction points transversely
inward. The lines with transverse labels in the support meet the wall
at smooth travel parameters $a_b(y)$ with $|a_b(y)|\le\delta^2/8$
if $c_0,c_y$ are small enough. This follows by the implicit function
theorem and the uniform normal component. Their space-time feet on
the wall form another section with label $y$ and bounded smooth
coordinate changes, since both sections are transverse to the flow.
For the direct branch use travel $a'=a_b(y)+w$, $w\ge0$, from that
section, prescribing the cut-off data $b_0(y)$ at the wall.
Formula \eqref{eq:profiledata} makes sense even if the point of
travel zero for a label lies outside $D$.

For the reflected phase $\varphi'$ prescribe the same boundary value,
the same tangential differential and the opposite normal differential.
To see existence, take the spatial unit covector with these data at
each foot, move by geodesics in the negative of its raised direction
for travel $w'\ge0$, and assign the initial spatial phase minus $w'$.
Transversality gives a smooth coordinate chart. First variation along
each geodesic gives the assigned differential, transported parallel
along it. Indeed the derivative against variations of the foot is
constant along this unit speed family, since the variation of the
squared speed is zero. Restoring $-\epsilon t$ gives a null phase
with the same uniform bounds as \eqref{eq:rayphase}.

At the foot write $k=(\epsilon,v)$ for the direct velocity.
For increasing $w'$ the reflected velocity is
$k'=-k+2\langle v,-\nu\rangle(0,-\nu)$. Hence
\[
 dD'(k')=-dD'(k)+2\langle v,-\nu\rangle\pin D'\ge c>0
\]
by near tangency of $k$, transverse incidence and $\pin D'>0$.
This derivative stays positive through travel $2\delta^2$ for small $\delta_0$.
Using \eqref{eq:directdecay} at the foot and then the mean value
theorem along the reflected ray gives
\begin{equation}\label{eq:refldecay}
 b_0(y)\le C H_i(z)\exp\big(
          -c L d_0^{-p-1}(a_b(y)^2+|y|^2+w')\big).
\end{equation}
Use a smooth travel cutoff on each wall branch, equal to one through
$\delta^2/2$ and zero from $\delta^2$ onwards. In an interior tube
use the corresponding shorter cutoffs on both ends. On their derivative
supports the two estimates give a gain of at least
\begin{equation}\label{eq:endgain}
              \exp(-c L\delta^{3-p}).
\end{equation}
For $d_0\ge\delta_0$ this uses only a fixed positive multiple of $L$
in the exponent, by boundedness of $d_0$ and fixed cap, with $c$
decreased accordingly.

\subsection{Transport and truncation}
With $\lambda=\mu^A$ for a fixed large $A$, vary a dilation
$s\in[1,2]$. On a branch with phase $\varphi$ form
\begin{equation}\label{eq:wkb}
 e^{is\lambda\varphi}\sum_{j=0}^{J}(is\lambda)^{-j}a_j,\qquad
 \mathcal T a=2G(d\varphi,da)+(P\varphi)a,\quad
 \mathcal T a_0=0,\quad
 \mathcal T a_{j+1}=-(P-V_0)a_j .
\end{equation}
These are scalar transport equations on the labeled geodesics, with
reverse travel for the reflected phase. The eikonal equation cancels
the quadratic frequency term. At the initial section use the
transverse data for $a_0$ and zero data for $j\ge1$. At a wall use
opposite signs of the leading data for the two branches. Their
phases agree on the wall, so the sum vanishes there exactly.
The leading amplitude is the initial function times a real factor
$1+O(\delta^2)$ from integrating the scalar zeroth order term.
Each transport preserves the transverse support. Multiply by the
travel cutoffs only after solving \eqref{eq:wkb}.

Before travel cutoff the amplitudes on either branch satisfy
\begin{equation}\label{eq:ampbound}
              |\nabla^l a_j|\le C_{jl}\mu^{C_2(l+4j+1)}b_0(y)
\end{equation}
with $C_2$ independent of $A,j,l$. In fact the initial derivative
bounds were proved after \eqref{eq:directdecay}. Each recursion
takes at most two derivatives or multiplies by $V_0$, then integrates
against a smooth factor on a bounded travel interval. In ray
coordinates $b_0(y)$ is constant on that interval. Differentiating
the integral and its upper limit uses no more than the indicated
additional derivatives of the integrand, and \eqref{eq:vpoly}
is absorbed by the increment $4C_2$ on taking $C_2$ large.
Smooth coordinate changes in these fixed charts cost constants
depending on the order.

We detail the truncation to allow arbitrary smooth geometry. Choose
$A>20C_2$, with a further lower bound in \secname{sec:rank}. For
each fixed $j\ge1$, include that term only when $\mu\ge M_j$ with
$M_j$ increasing to infinity. By \eqref{eq:ampbound} we may require
the term without its exponential, through $j$ derivatives, to be
bounded by
$2^{-j}\mu^{-j(A-8C_2)} b_0(y)$ there. For any fixed higher derivative
order the remaining finitely many small indices are bounded directly
by \eqref{eq:ampbound}. If $J$ is the largest included index, the
uncut residual is just
\[
        e^{is\lambda\varphi}(is\lambda)^{-J}(P-V_0)a_J .
\]
For all sufficiently large $J$ increase $M_J$ so that this residual
and all its derivatives through $\lfloor J/4\rfloor$ are bounded
by $\mu^{-J}b_0(y)$. Indeed each derivative on the exponential costs
at most $\mu^A$ and \eqref{eq:ampbound} gives a strictly negative
linear exponent after subtracting $AJ$. The bounds are uniform in
the direction and dilation. The index is fixed for a whole column,
so no derivative falls on a truncation index.

It follows that, after travel cutoff, all fixed derivatives of order
$l$ of a column cost at most $C_l\mu^{C_3(l+1)}H_i$. For its residual
the corresponding bound is
\begin{equation}\label{eq:resraw}
 C_l H_i\,\mu^{C_3(l+1)}
       \big(E_\infty(\mu)+e^{-c\kappa N\delta^{3-p}}\big),
 \qquad E_\infty(\mu)\le C_j\mu^{-j}\quad(j\ge0).
\end{equation}
For example take $E_\infty=\mu^{-J}$ with the current largest index,
enlarging fixed-order constants on the bounded ranges with $J<4l$.
The second term follows from \eqref{eq:endgain} where a derivative
hits a travel cutoff. Finally in derivatives scaled by $\lambda^{-1}$
per order, the difference between the sum and the leading term,
through any fixed order $l$, costs
\begin{equation}\label{eq:leadingerror}
                       C_l H_i\mu^{C'_l}/\lambda ,
\end{equation}
with $C'_l$ independent of $A$. This follows by separating $j<l+1$
in \eqref{eq:ampbound}, summing the higher indices as above, and
using bounded scaled derivatives of the exponential. In these estimates
real and imaginary parts give separate real fields.

\subsection{Making the defect flat at the wall}
A small absolute error is insufficient very near the wall because the
jet inverse will lose powers of the wall distance. We describe the
normal correction also for later use on a cutoff of an interior
solution. In inward normal coordinates $(x',r)$, with time included
in $x'$, write
\[
          P-V_0=\partial_r^2+c(x',r)\partial_r+L_T(x',r,\partial_{x'})
\]
with tangential order at most two. Let $F$ be the residual of the
trial column, and $E_0$ the parenthesis in \eqref{eq:resraw}.
Prescribe $\partial_r^j f_{\rm add}|_{r=0}=\mathfrak b_j$ with
$\mathfrak b_0=\mathfrak b_1=0$ and solve recursively for
$\mathfrak b_{j+2}$ by imposing
\[
             \partial_r^j\big(F+(P-V_0)f_{\rm add}\big)|_{r=0}=0 .
\]
The leading coefficient is one. Tangential derivatives of order $l$
of these data are bounded by
\begin{equation}\label{eq:normaldata}
      C_{jl} H_i(x',0)\,\mu^{C_4(j+l+1)}E_0 .
\end{equation}
Indeed each two additional normal orders require at most two
tangential derivatives, or multiplication by a derivative of a
coefficient in \eqref{eq:vpoly} with the remaining number of normal
derivatives decreased accordingly. Induction with $C_4$ sufficiently
large, using \eqref{eq:resraw} at the wall, gives \eqref{eq:normaldata}.
All data are supported on the wall portion of the tube.

Let $\chi_0$ be a fixed smooth cutoff equal to one near zero and
supported in $(-1,1)$. Use the extension
\begin{equation}\label{eq:borel}
 f_{\rm add}=\sum_{j\ge2}\chi_0(r/\epsilon_j)\frac{r^j \mathfrak b_j(x')}{j!},
 \qquad \epsilon_j=c_j\mu^{-C_5}.
\end{equation}
Choose $C_5$ large compared with $C_4,p$, then $c_j$ small.
Through total order $\lfloor j/2\rfloor$ there remain at least
$j/2$ powers of $\epsilon_j$ from the monomial and cutoff. Hence
the terms through these orders are bounded by
$2^{-j}\mu^{-j}H_i(x',0)E_0$. In each fixed higher order only finitely
many lower degrees require the direct polynomial estimate. Thus
\eqref{eq:borel} is smooth, has the prescribed jets, and costs at
each fixed order at most $C_l\mu^{C_l}H_i(x',0)E_0$.
The collars fit in the stated support bounds, and $H_i$ increases
along these short inward normals by the strict wall sign.

For the corrected residual all wall jets vanish. Integrating its
$J$th additional normal derivative gives the extra factor $r^J$
in a short wall tube, with only a change of the fixed polynomial
power. Along the integration segment the same weight comparison
holds by monotonicity wherever the tube contributes. For direct
interior tubes use $\bar r\ge c\delta^2$ and pay an additional
polynomial. The same extension argument applies with finitely many
charts, using a partition in the wall variables on the prescribed
jets before extending their sum.

For any fixed $J'>0$ the cutoff gain in \eqref{eq:resraw} is bounded
by $\mu^{-J'}$ after taking $\kappa$ sufficiently small and then $N$
large. Indeed
\begin{equation}\label{eq:budget}
             \log\mu=\kappa^2 N+\log(N/\delta),\qquad
          \delta^{3-p}=\delta^{-9}\ge c(1+|\log\delta|).
\end{equation}
For fixed $N,\kappa$ all powers are available as $\delta\downarrow0$.
Together with the normal integration this proves \eqref{eq:colbound}.
The normal correction \eqref{eq:borel} itself can be made smaller than any
prescribed finite power of $\mu^{-1}$ relative to $H_i$ in any fixed
finite list of derivatives, with this same order of choices.

\section{Full row rank of the two-jet matrix near reflection}\label{sec:rank}
We prove the right inverse estimate of \lem{lem:packet} on the
retained rows. For each direction and dilation we
retain the real and imaginary parts of the field constructed in
\secname{sec:packets}. We will choose finitely many parameters by a
mesh. The main issue is uniformity as the evaluation point approaches
the wall, including destructive interference of the two phases.

Divide the derivatives of a column at $z$ by $H_i(z)$ after
differentiation and scale a derivative of order $j$ by $\lambda^{-j}$.
Connection terms and changes to orthonormal frames give triangular
coordinate changes with bounded coefficients in these scaled rows.
In a wall chart retain all rows except the second normal derivative,
and in an interior chart omit one pure spatial second derivative. Throughout
take $\dist(z,z_0)\le\mu^{-C_0}$ for a sufficiently large $C_0$.
The leading direct amplitude divided by $H_i(z)$ is bounded above
and below in magnitude by positive constants. Indeed at the center
the label is zero, the cutoffs are one and the transport factor is
$1+O(\delta^2)$. In the small ball use the polynomial estimates on
the derivatives and on $d\log H_i$. The reflected amplitude, where
present, is bounded above after the same division, by
\eqref{eq:refldecay}.

\subsection{Two finite-dimensional bounds}
The scaled leading response to a linear functional on the retained
rows is a polynomial on the light cone. The following estimates allow
both a small angular patch and a reflected exponential.

\begin{lemma}\label{lem:polys}
Let $J$ be a polynomial of degree at most two on space-time covectors,
with one pure spatial square omitted. Use the Euclidean coefficient
norm in an orthonormal frame. For a spherical ball $\mathcal V$ of
radius $\rho\in(0,1/2)$ and $\epsilon=\pm1$,
\begin{equation}\label{eq:polyangle}
 \sup_{v\in\mathcal V,\ 1\le s\le2}|J(is(-\epsilon,v))|
                        \ge c\rho^4\|J\|_{\rm coeff}.
\end{equation}
For univariate complex polynomials $P_1,P_2$ of degree at most two
and any real $\alpha\ne0$,
\begin{equation}\label{eq:polydilate}
 \|P_1(s)+e^{i\alpha s}P_2(s)\|_{L^2(1,2)}
 \ge c\min(1,|\alpha|)^C(\|P_1\|_{\rm coeff}+\|P_2\|_{\rm coeff}).
\end{equation}
\end{lemma}

\begin{proof}
For \eqref{eq:polyangle}, vanishing on the patch and all dilations
implies vanishing of each homogeneous part separately. By continuation
on the connected sphere it vanishes for all directions. The linear
part and constant are zero. Testing opposite points and then basis
vectors and their pairwise normalized sums shows that the quadratic
part is a multiple of the Lorentz form. The omitted square excludes
that multiple. In stereographic coordinates centered on the patch,
multiplication by $(1+|y|^2)^2$ gives a polynomial of degree at most
four in $y$ and two in $s$. The coefficient map is injective with a
uniform lower bound by compactness of rotations and of the omitted
unit spatial directions. Dilation of a ball of radius $c\rho$ to
unit size and equivalence of polynomial norms give \eqref{eq:polyangle}.

For \eqref{eq:polydilate} the six functions are independent when
$\alpha\ne0$. Applying $(\partial_s-i\alpha)^3$ leaves its action on
$P_1$, invertible on quadratic polynomials. The Gram determinant is
real analytic in $\alpha$, so its zero at zero has finite order.
At infinity the cross terms tend to zero by integration by parts.
Boundedness of the matrix and compactness away from zero give the
stated estimate.
\end{proof}

\subsection{Separation by dilation}
In a wall tube put $R=\lambda r$, with $r$ the actual inward distance.
First consider $R\ge\mu^{-B_0}$ for a fixed $B_0$ to be chosen below,
or any direct interior tube. A unit functional on the retained scaled
rows has, after removing the direct unit phase, leading response
\begin{equation}\label{eq:rankresponse}
 A_1(v)J(is\pi(v))+
     e^{is\lambda(\varphi'-\varphi)}A_2(v)J(is\pi'(v)).
\end{equation}
Here $\pi,\pi'$ are the actual phase differentials at $z$, and
$A_1,A_2$ include the normalized leading amplitudes and cutoffs.
The second term is absent in a direct tube. The direct covectors
cover an angular patch of radius $c\mu^{-B}$, since the direction map
is the identity at the center in the initial frame and its derivative
remains invertible nearby. The phase difference vanishes at the wall
and its normal derivative there is bounded away from zero. Thus
$|\lambda(\varphi'-\varphi)|\ge cR$ in the common small chart.
The reflected phase is defined in that chart even where its amplitude
vanishes.

By \eqref{eq:polyangle} some direction gives a first polynomial of
coefficient norm at least $c\mu^{-4B}$. By \eqref{eq:polydilate} the
supremum of \eqref{eq:rankresponse} over the parameters is at least
$c\mu^{-C_6}$ with $C_6$ depending on $B_0$ but independent of $A$.
Errors from differentiating an amplitude or a phase differential,
or using a higher transport term, cost $C\mu^{C_7}/\lambda$
by \eqref{eq:leadingerror}, with $C_7$ independent of $A$.
The normal correction can be made smaller than the required fixed
inverse power by \eqref{eq:budget}. This comparison does not use
a lower bound on the reflected amplitude.

\subsection{Distances smaller than the wavelength}
We treat $0<R<\mu^{-B_0}$ by changing the rows before making any
approximation. In coordinates scaled by $\lambda$ about the normal
foot of $z$, let $U$ denote a column multiplied before scaling by
\[
 \mathcal J(x',r)=\exp\left(\tfrac12\int_0^r c(x',s)\,ds\right),
 \qquad c=\Delta_g r .
\]
Here $c$ is the coefficient in $P-V_0=\partial_r^2+c\partial_r+L_T$
from \secname{sec:packets}. The coefficient of $\partial_r$ in
$\mathcal J(P-V_0)\mathcal J^{-1}$ is
$c-2\mathcal J_r/\mathcal J=0$.
Write $y$ for the scaled tangential
coordinates, including time. At $R=0$, $U=0$ and to every normal
Taylor order
\begin{equation}\label{eq:normal}
                   U_{RR}=L(R)U ,
\end{equation}
where $L(R)$ is a second-order operator in $y$. This is exact for the
corrected columns because their residuals are flat at the wall.
In tangential coordinates orthonormal at the foot the frozen principal
operator has symbol
$P_T(\xi)=\xi_t^2-|\xi_{\rm spatial}|^2$ on real exponentials, extended
as a polynomial to complex arguments. On a bounded scaled chart the
coefficients of $L$ differ from those of this constant operator by
$O(\mu^{C}/\lambda)$ in each needed fixed derivative. This follows
from smoothness, scaling of lower orders and \eqref{eq:vpoly}, with
the potential carrying $\lambda^{-2}$. Here and below the exponents
in errors divided by $\lambda$ are independent of $A$.

Put $L_j=\partial_R^jL(0)$, as tangential operators, and
$g_1=U_R(0,\cdot)$. Differentiating \eqref{eq:normal} gives
\begin{equation}\label{eq:wallseries}
 U=R g_1+\tfrac16R^3L_0g_1+\tfrac1{12}R^4L_1g_1+
 R^5\big(\tfrac1{120}L_0^2g_1+\tfrac1{40}L_2g_1\big)+O(R^6).
\end{equation}
Use the following rows, where $a,j$ are tangential indices and
the pair in the pure tangential second derivatives is unordered,
\begin{equation}\label{eq:wallrows}
 \begin{gathered}
 U_R,\quad U_{Ra},\quad U_{aj}/R,\quad (U_a-RU_{Ra})/R^3,\\
 \frac{U-RU_R+(R^2/3)L_0 U+(R^3/4)L_1 U}{R^5}.
 \end{gathered}
\end{equation}
These are linear combinations of the retained rows at the evaluation
point with coefficients bounded by $C(1+R^{-5})$. In particular
$L_0,L_1$ use the tangential coordinates at that point and normal
coefficient data at its foot. By \eqref{eq:wallseries} the limits
of the rows, in order, are
\[
 g_1,\quad (g_1)_a,\quad (g_1)_{aj},\quad
           -\tfrac13(L_0g_1)_a,\quad
                    \tfrac1{45} L_0^2g_1-\tfrac1{10}L_2g_1 .
\]
The $L_1$ term in \eqref{eq:wallrows} cancels the entire fourth-order
contribution.

To control the comparison uniformly as $R\to0$, replace each divided
numerator $B(R)/R^j$ by
\begin{equation}\label{eq:integralrows}
              \int_0^1 \frac{(1-\theta)^{j-1}}{(j-1)!}
                                  B^{(j)}(\theta R)\,d\theta .
\end{equation}
Indeed $B^{(i)}(0)=0$ for $0\le i<j$ by \eqref{eq:wallseries}.
In the last row we use, in particular, the exact identities
\[
       U^{(4)}(0)=2L_1g_1,\qquad U^{(5)}(0)=(L_0^2+3L_2)g_1
\]
for normal derivatives, obtained by differentiating
\eqref{eq:normal} twice and three times at the wall.
An error of size $\epsilon$ in the last numerator before these
cancellations would give only $O(\epsilon R^{-5})$ in the row.
We therefore remove the normal correction inside the integrals
in \eqref{eq:integralrows}, at an arbitrarily prescribed fixed
power cost $\mu^{-J}$ after division by $H_i(z)$. Indeed the
segment to the foot has length at most $\lambda^{-1}$, on which
the envelope is comparable by its logarithmic derivative bound.
The integrals use finitely many scaled derivatives, with no negative
power of $R$.

On the scaled segment compare the two branches with their constant
amplitudes and linear phases at the foot. The travel and transverse
cutoffs are one there, because the label at the center is zero and
both $\mu^{-C_0}$ and $\lambda^{-1}$ are small compared with
$\delta^2$. Each scaled phase $\lambda\varphi$ differs from its
linearization, through the fixed derivatives of \eqref{eq:integralrows},
by $O(1/\lambda)$. Leading amplitudes divided by $H_i(z)$ differ
from their foot values by $O(\mu^C/\lambda)$ in the corresponding
scaled norms. The higher transport errors have this same bound
by \eqref{eq:leadingerror}. Replacing $L_0,L_1$ and the conjugating
factor by their frozen leading expressions also costs $O(\mu^C/\lambda)$.
Thus we may use the frozen wave, up to a common factor bounded above
and below in modulus,
\[
           e^{\xi\cdot y}\big(e^{b'R}-e^{-b'R}\big),
\]
where $(\xi,b')=is\,d\varphi$ in tangential and normal components
at the foot. Here $|b'|\ge c$ by transversality. This wave solves the
frozen equation, so its integral rows are its actual rows. They differ
by $O(R)$ from the following list up to fixed nonzero row factors,
\begin{equation}\label{eq:frozen}
       2b'\big(1,\ \xi_a,\ \xi_a\xi_j,\ \xi_a P_T(\xi),\
                                                       P_T(\xi)^2\big).
\end{equation}
The groups of polynomials are independent by degree and injectivity
of multiplication by $P_T$. The vectors $\xi/i$ range over a ball
of radius $c\mu^{-B}$ in the full real tangential covector space.
In fact $s$ determines the time component, and projection of a unit
spatial direction onto the wall has nonsingular differential at
transverse incidence. The incident direction map at the nearby foot
is a small smooth perturbation of the one at the center.
Polynomial norm equivalence after translation and dilation of the
ball gives a lower bound $c\mu^{-C_8}$ on the supremum for every unit
combination of the rows in \eqref{eq:frozen}. Choose $B_0>C_8+2$.
Then choose $A$ large enough for the scaled comparison errors in
both distance regimes. Finally impose the finite smallness requirements
on \eqref{eq:borel}. The resulting rows \eqref{eq:wallrows} have the
same lower bound up to a constant.

\subsection{A finite choice of parameters}
In the first distance regime the derivatives in direction and
dilation of \eqref{eq:rankresponse} cost only a fixed power of $\mu$.
This follows from the phase charts, the factor $\lambda=\mu^A$,
and the leading data bounds with \eqref{eq:directdecay} and
\eqref{eq:refldecay}, valid also when the reflected label varies.
In the second regime it suffices to mesh \eqref{eq:frozen} after
removing its common phase and amplitude, using the uniform errors
just proved. An inverse polynomial mesh in the parameter ball and
$[1,2]$ therefore preserves at least half the leading bounds
simultaneously for all unit functionals and all evaluation points
in the specified ball. Include real and imaginary parts separately.
For each unit real functional some column has absolute response at
least the required bound divided by $\sqrt2$.

This lower bound for the adjoint map gives a linear right inverse
by singular values. The number of rows in \eqref{eq:wallrows} is
unchanged. If the new row matrix is $MB$, where $B$ is the original
one, a right inverse $S$ for $MB$ gives $SM$ for $B$, since the
square $M$ must be invertible. The cost is at most the extra factor
$C(1+R^{-5})$. Restoring the original derivative units and charts
costs at most powers of $\mu/\bar r$. The finite parameter mesh and
the radius exponent $C_0$ may now be fixed, enlarging $C_0$ for all
preceding comparisons. Only the fixed-order errors needed for rank
have been used. The later choice of additional error powers in
\eqref{eq:colbound} leaves these exponents unchanged. This completes
\lem{lem:packet}.

\section{Localized massive waves in the interior of the support}\label{sec:core}
The side columns have small relative defect by \eqref{eq:colbound}
because the height increases along a selected ray. Where the height
is large there need be no such direction. For stationary supports
we construct interior columns that solve the equation with potential
$N^2$ exactly before the cutoff in \secname{sec:assembly}. A spatial
heat factor localizes them even on a nonanalytic manifold.

\subsection{A Gaussian off-diagonal estimate}
Let $A=-\Delta_g$ as in \secname{sec:intro} and use intrinsic spatial
distance. For $N\ge2$ define
\begin{equation}\label{eq:heat}
  C_N(t)=e^{-A/N}\cos(t\sqrt{N^2+A}),\qquad
  S_N(t)=e^{-A/N}\frac{\sin(t\sqrt{N^2+A})}{\sqrt{N^2+A}} .
\end{equation}
They yield exact solutions of $(P-N^2)u=0$, smooth and with all powers
of $A$ having zero boundary trace, by spectral expansion and elliptic
regularity.

\begin{lemma}\label{lem:heat}
On a fixed bounded time interval, if $\|f\|_2\le1$ and $\supp f\subset E_0$,
then for all fixed space-time derivative orders $l$,
\begin{equation}\label{eq:gauss}
 |\nabla^l(C_N(t)f)(x)|+|\nabla^l(S_N(t)f)(x)|
 \le C_l N^{C(l+1)} e^{-cN\dist(x,E_0)^2}
\end{equation}
with $c>0$ independent of $l$.
\end{lemma}

\begin{proof}
First include $j$ time derivatives and a factor $A^m$ in either
multiplier. Denote by $F(\xi)$ the resulting scalar function at
$A=\xi^2$. It is even and entire. For $\xi=s+i\eta$, $|\eta|\le N/2$,
the square root with positive real part satisfies
\[
 |\Im\sqrt{N^2+\xi^2}|\le 2|s\eta|/N
\]
since its real part is at least $\sqrt{N^2-\eta^2}$. Integrating the
cosine in time for the sine quotient if necessary gives
\[
 |F(s+i\eta)|\le C_{jm}(N+|s|)^{2m+j+1}
                          \exp(-s^2/(2N)+C_T\eta^2/N).
\]
For the Fourier transform with kernel $e^{-ia\xi}$ shift the contour
by $\eta=-c'N\operatorname{sgn}(a)\min(1,|a|)$ for small $c'>0$.
The vertical edges tend to zero by the Gaussian bound. Integration
on the shifted line yields
\begin{equation}\label{eq:fouriertail}
 |\widehat F(a)|\le C_{jm}N^{C(j+2m+1)}
                      e^{-c_T N\min(a^2,|a|)} .
\end{equation}
By the spectral theorem,
$F(\sqrt A)=(2\pi)^{-1}\int \widehat F(a)\cos(a\sqrt A)\,da$.
The cosine has norm at most one and speed of propagation at most one.
For the latter assertion integrate the free local energy identity over
a shrinking distance ball. The moving face contributes nonpositive
flux since $2|u_t\partial_n u|\le |u_t|^2+|\nabla u|^2$, and the
Dirichlet face contributes zero. Equivalently use smooth monotone
cutoffs of distance plus elapsed time, with $|\nabla\dist|\le1$
almost everywhere, and pass to the limit. Approximation by smooth
data supported in successively smaller enlargements gives the
assertion for $L^2$ data. Thus on a region separated from $E_0$ by
$R$, only $|a|\ge R$ contributes. The integral tail of
\eqref{eq:fouriertail} gives the same polynomial bound in $L^2$
times $e^{-c N R^2}$, since $R$ is bounded by the diameter of $D$.

To pass to pointwise derivatives use balls or boundary half-balls
of radius $1/N$. Let $m$ be the least integer with $2m>l+d/2$.
Take a smooth spatial function $v$ with
$A^i v|_{\partial D}=0$ for $0\le i<m$ when a wall is present.
On a smaller chart we have
\begin{equation}\label{eq:ell}
 |\nabla_x^l v(x)|\le C_l N^{l+d/2}
       \sum_{i=0}^{m}N^{-2i}\|A^i v\|_{L^2(B(x,C_l/N)\cap D)} .
\end{equation}
Indeed rescale by $N$, apply the interior or zero-Dirichlet elliptic
estimate on nested charts successively to $A^i v$, and use Sobolev
embedding. The local estimate used here bounds $H^{j+2}$ on an
inner patch by the $H^j$ norm of the rescaled operator on the
outer one and the $L^2$ norm of the function. In a flattened chart
the constants are uniform by uniform ellipticity and bounded
coefficient derivatives. One obtains the first derivative bound by
testing against a cut-off copy of the function. Applying tangential
difference quotients to the divergence equation and testing with
their cut-off copies gives all derivatives with at most one normal
index at the next order, moving one tangential difference onto the
test if needed. Commutators have a derivative on a smooth coefficient
and involve only previously bounded derivatives. The equation solved
for the second normal derivative gives the remaining derivatives
successively in order of normal degree. In the interior all directions
are available. This proves the local estimate by induction, with the
homogeneous traces needed at each iteration. We use the $L^2$ bound
with the time derivatives already included. Replacing $R$ by
$(R-C_l/N)_+$ costs at most
a halving of $c$ and fixed factors. This proves \eqref{eq:gauss}.
\end{proof}

\subsection{Compatible data spanning the retained two-jet rows}
We next show that the heat factor in \eqref{eq:heat} leaves enough
freedom for \lem{lem:choose}, with a polynomial loss at the wall.
Let $\Phi_0$ be a fixed smooth spatial function and put
$Q_0=e^{\kappa N\Phi_0}$. Set $\mu_0=N e^{\kappa^2 N}$.

\begin{lemma}\label{lem:core}
For each sufficiently small fixed $\kappa>0$ and all large $N$
there are at most $C_\kappa N^{C}$ real Dirichlet waves $f_{\rm col}$
solving $(P-N^2)f_{\rm col}=0$ on the fixed slab such that
\begin{equation}\label{eq:corebounds}
 |\nabla^l f_{\rm col}|\le C_{l,\kappa}\mu_0^{C(l+1)}Q_0 .
\end{equation}
At every point with $\bar r>0$ their two-jets divided by $Q_0$
map onto all rows except the omitted pure time second derivative,
with a right inverse of norm at most $C_\kappa(\mu_0/\bar r)^C$.
The exponents are independent of $\kappa$.
\end{lemma}

\begin{proof}
We construct local data before applying the spectral multipliers.
In a wall collar it is essential to use the compatibility equations
before estimating perturbations of those data.

\step{Step 1. Local data.}
Use spatial patches of diameter at most $\kappa$.
Away from the wall take coordinate polynomials through degree two,
cut off to the patch and unaltered on a smaller chart. At the wall
use coordinates $(y,r)$ with $y$ now spatial tangential variables.
Use the spatial version of the factor preceding \eqref{eq:normal},
\[
 \mathcal J(y,r)=\exp\left(\tfrac12\int_0^r(\Delta_g r)(y,s)\,ds\right),
 \qquad \mathcal J\Delta_g\mathcal J^{-1}=\partial_r^2+L(r),
\]
with $L(r)$ a spatial tangential operator.
For conjugated data $f$, vanishing of the traces of all powers
starting with order zero gives
\begin{equation}\label{eq:compat}
      f=0,\qquad f_{rr}=0,\qquad
                 \partial_r^4 f=-2L'(0)\partial_r f\quad(r=0).
\end{equation}
The last equality follows by expanding $(\partial_r^2+L(r))^2 f$
at zero. At every subsequent step the highest even derivative has
coefficient one and all others have smaller normal order. Thus we
may prescribe odd derivatives freely and determine the even ones
recursively.

For each pair $(j,m)=(1,2),(3,1),(5,0)$ prescribe
$\partial_r^j f|_{r=0}$ successively as each tangential monomial
of degree at most $m$, cut off to the chart and unchanged on the
smaller patch. In each prescription set all other odd derivatives
to zero. The resulting jets
are smooth and supported in the chosen wall patch. They are realized
by a series as in \eqref{eq:borel}, now choosing the widths simply
so that each term of sufficiently large degree $j$ has norm below
$2^{-j}$ through $\lfloor j/2\rfloor$ derivatives. After inverse
conjugation the data are smooth, supported in the patches, and in
the domains of all powers of $A$.

\step{Step 2. Recovering the rows at small distance.}
At a time of prescription, displacement must supply value and spatial
derivatives through order two, and velocity value and spatial derivatives
through order one. For displacement write $g_j(y)=\partial_r^j f(y,0)/j!$,
so $g_4=-L'(0)g_1/12$. From rows at $r>0$ we recover, up to $O(r)$
errors,
\begin{equation}\label{eq:recover}
       g_1,\ \partial_y g_1,\ \partial_y^2 g_1,\quad
                      g_3,\ \partial_y g_3,\quad g_5 .
\end{equation}
Here and below the bounds are uniform on bounded sets of compatible
functions in $C^{10}$.

In detail, $f_{yy}/r$ gives $(g_1)_{yy}$ up to $O(r^2)$.
The two rows $f_y/r,f_{yr}$ for the powers $j=1,3$ have coefficient
columns $(1,j)^\top r^{j-1}$. Inversion gives $(g_1)_y,(g_3)_y$
with errors $O(r^3),O(r)$, respectively, since the next term is of
order $r^3$ in these rows. The three rows $f/r,f_r,r f_{rr}$ have
coefficient columns
\[
                        (1,j,j(j-1))^\top r^{j-1}.
\]
For $j=1,3,5$ the constant matrix before scaling the columns is
invertible. Ignoring $j=4$ initially gives $g_1$ up to $O(r^3)$.
We can thus estimate $g_4$ from $g_1$ and its recovered derivatives
up to $O(r^2)$. Subtract its contribution in the three rows. The
error there is $O(r^5)$, including the Taylor remainder starting at
$j=6$. Inversion gives $g_5$ up to $O(r)$ and the lower coefficients
with at least this accuracy. For velocity use $f/r,f_r$ with
$j=1,3$ and $f_y/r$ to recover $g_1,g_3,(g_1)_y$. All operations
are linear in the rows with size $O_\kappa(r^{-C})$.

The prescribed polynomial data span \eqref{eq:recover} and the
velocity list separately, uniformly on the smaller closed patches.
The recovered rows therefore have full rank for small $r>0$.
Use finitely many boundary patches first and then cover the remaining
compact spatial region by the interior patches. Norm constants and
collar sizes may depend on $\kappa$ but the powers of $r^{-1}$ do not.

\step{Step 3. Exact evolution and weighting.}
Take times $t_i$ in a mesh of spacing at most $N^{-D_0}$ with
$O(N^{D_0})$ points. For each datum $f$ use both
\[
                   C_N(t-t_i)f,\qquad S_N(t-t_i)f .
\]
At $t=t_i$ their displacement and velocity lists are separate and
equal to heat-smoothed data in the corresponding slots. For fixed
$\kappa$ these converge in $C^{10}$ to the chosen data, by convergence
in the domains of all powers of $A$ and the elliptic estimates of
\lem{lem:heat}. For $|t-t_i|\le N^{-D_0}$ the additional change of
both lists in $C^{10}$ tends to zero by \eqref{eq:gauss}, choosing
$D_0$ large independently of $\kappa$. All time slices remain
compatible. Hence Step 2 applies uniformly to the perturbed data,
first on a small fixed collar and then on its compact complement.
This gives the asserted rank before weighting at every positive
wall distance. The argument does not multiply an absolute approximation
error by an arbitrarily large inverse power of $r$.

Finally choose a point $y_i$ of the spatial patch for each column
and multiply that column by $e^{\kappa N\Phi_0(y_i)}$.
If $R$ is the distance to its support at prescription before heat
smoothing, the weight ratio relative to $Q_0(x)$ in
\eqref{eq:gauss} costs at most
\[
 \exp\big(N(\kappa\|\nabla\Phi_0\|_\infty(R+\kappa)-cR^2)\big)
                         \le e^{C_1\kappa^2 N}.
\]
For inversion use the patch containing $x$, so
$\dist(x,y_i)\le\kappa$ and the inverse ratio also costs at most
$e^{C_2\kappa^2 N}$. The constants $C_1,C_2$ are independent of
$\kappa$. These are fixed powers of $\mu_0$, giving
\eqref{eq:corebounds} and the inverse estimate.
\end{proof}

\section{Assembly and the observation converses}\label{sec:assembly}
We now prove \prop{prop:realize}. We cut off the interior fields
where the side columns of \lem{lem:packet} are available. The
combined defect must satisfy \eqref{eq:globalcols}. To obtain the
lower bound \eqref{eq:globalgen} we use a polynomially bounded right
inverse on the retained normalized jet rows, from \lem{lem:packet}
or \lem{lem:core}. In the region dominated by the positive interior
field in part (1), we instead bound $|g_0|/h$ directly for the trial
field $g_0$ and weight $h$ defined below.

\subsection{Separating the levels}
On the time interval of construction, with clearance beyond the
desired interval, use the following two choices of the function
$\vartheta$.
\[
 \vartheta=d_* \quad\text{in part (1)},\qquad
 \vartheta=m(x) \quad\text{in part (2)} .
\]
In both cases $d_*\ge\vartheta$. Fix
$0<a_1<a_2<a_3<a_4$, taking $a_4<\delta_0/2$ in part (1) and
$a_4<a$ in part (2). Take a smooth cutoff $0\le\chi\le1$ zero
through $\vartheta=a_1$ and one from $\vartheta=a_2$ onwards, with
its transition in a closed subband of $a_1<\vartheta<a_2$.
Choose a smooth $\Phi_0$ with
\[
 -M_0\le\Phi_0\le0,\quad
 \Phi_0=-M_0\ \text{through }\vartheta=a_2,\qquad
 \Phi_0=0\ \text{from }\vartheta=a_3,\qquad M_0>a_1^{-p}+2 .
\]
The constant regions may be slightly enlarged. Use spatial functions
in part (2). The functions can be obtained by smooth uniform
approximation of the continuous height, followed by scalar cutoffs
with clearance. For $\Phi_0$ we first make the approximation constant
along sufficiently short normals near the wall by smooth retraction
onto the wall there, changing it uniformly by as little as desired.

Keep \eqref{eq:scales} and set $Q_0=e^{\kappa N\Phi_0}$ and
$h=H+\chi Q_0$ on $U$. Then $h>0$. Uniformly on the chosen slab,
\begin{equation}\label{eq:weights}
 \frac{Q_0}{H}\le e^{-2\kappa N}\quad(a_1\le\vartheta\le a_2),
 \qquad
 \frac{H}{Q_0}\le C e^{-c\kappa N}\quad(\vartheta\ge a_3).
\end{equation}
Indeed $H\ge e^{-L a_1^{-p}}$ in the first region and $d_*$ is
bounded above in the second. The first gap suffices on a neighborhood
of the actual cutoff transition.

\subsection{Interior fields for the two assertions}
For part (1) there is no prescribed background. We give an elementary
positive interior field, which also avoids a separate rank argument
where it dominates. Let $\phi$ be smooth and positive inside $D$,
comparable with $\bar r$, and vanishing at the wall with
$\Delta_g\phi=0$ there. For example in a small collar take
\[
 \phi(y,r)=r-\tfrac12(\Delta_g r)(y,0)r^2
\]
and interpolate to a positive constant away from the wall. On a
closed manifold take $\phi=1$. Then $q=\phi Q_0$ solves
$(P-V_0)q=0$ with
\begin{equation}\label{eq:movebg}
 V_0=\frac{\Delta_g\phi}{\phi}+L P\Phi_0+L^2G(d\Phi_0,d\Phi_0)
                       +2L\frac{\langle d_x\phi,d_x\Phi_0\rangle_g}{\phi}.
\end{equation}
Both quotients extend smoothly by simple vanishing of $\phi$
and vanishing of the numerators on the wall. In particular
\eqref{eq:vpoly} holds. For part (2) use the exact columns of
\lem{lem:core}, now with $V_0=N^2$.

In either case multiply each interior field by $\chi$. Its only
defect is the commutator on the transition. By \eqref{eq:weights}
and \eqref{eq:corebounds}, its derivatives of order $l$ cost at most
\[
          C_{l,\kappa}H\mu_0^{C(l+1)}e^{-2\kappa N},
          \qquad \mu_0=N e^{\kappa^2N}.
\]
Here and in what follows constants denoted $C_{l,\kappa}$ may depend
on the fixed $\kappa$ but the polynomial exponents do not.
Apply the normal correction \eqref{eq:borel} to this defect, with
data supported in the transition and collars staying in a slightly
larger closed subband of $a_1<\vartheta<a_2$. In place of monotonicity
of an individual $H_i$, use $H\ge e^{-La_1^{-p}}$ there and
$Q_0=e^{-LM_0}$, including on the short normal segments.
Equivalently use $Q_0$ as the constant weight for the Taylor
extension and compare with $H$ afterwards. Thus the residual divided
by $H$ has any prescribed finite powers of $\bar r/\mu_0$ in any
prescribed finite orders, by \eqref{eq:budget}. It is flat at the
wall for every fixed $N$. No change occurs where $\vartheta\ge a_2$.

\subsection{Covering and selecting columns}
For $z\in U$ write
\[
         \delta(z)=\min(d_*(z),\delta_0),\qquad
           \mu(z)=\mu_0/\delta(z),\qquad \Lambda(z)=\mu(z)/\bar r(z)
\]
with $\Lambda$ used in the physical interior only.
Use the side groups of \lem{lem:packet} at centers in
$\{\vartheta\le a_4\}\cap U$. Divide the positive heights below
$\delta_0$ into bands $s/2\le d_*\le s$, $s=2^{-j}\delta_0$,
$j\ge0$, and include one band $d_*\ge\delta_0$.
In a band take a net in the set of centers, of mesh
$(\mu_0/s)^{-C_1}$, with $s=\delta_0$ on the capped band.
The number of centers is at most a fixed power of $\mu_0/s$ by
packing. Take $C_1$ larger than the radius exponent in
\lem{lem:packet} with room for the comparability of neighboring
scales. Each center uses an attaining branch.

A point in the support of a column has capped height comparable to
that at the center, by Lipschitz continuity of $d_*$ and the support
radius $C\delta^2$, taking $\delta_0$ small. Thus only a bounded
number of neighboring bands contribute at a point, with polynomially
many columns. At each covered point some nearest group has
$H_i\ge cH$. Indeed $H_i$ is maximal at its center and on this mesh
the changes of $L D_i^{-p}$ and $L d_*^{-p}$ are bounded by
$C L s^{-p-1}(\mu_0/s)^{-C_1}$, small after increasing $C_1$.
This also applies where different time signs of a spatial graph tie.
We use the side columns with their own travel cutoffs, without
another cutoff at the edge of the cover.

Let $g_0$ be the sum of the side columns with independent real
coefficients in $[-1,1]$ and the corrected interior fields. For
part (1) keep the single interior coefficient equal to one.
For part (2) choose independent coefficients also for all interior
columns. Uniformly in these choices,
\begin{equation}\label{eq:globalcols}
 \begin{aligned}
 |\nabla^l g_0|+|\nabla^l h|&\le C_{l,\kappa} h\mu^{C_l},\\
 |\nabla^l(P-V_0)g_0|&\le C_{l,J,\kappa} h\Lambda^{-J}.
 \end{aligned}
\end{equation}
The second inequality has the finite uniform and fixed-$N$ meanings
of \lem{lem:packet}. Indeed the number of contributing columns costs
only a fixed additional power of $\mu$. On the core transition use
\eqref{eq:weights}, where $\mu$ is comparable to $\mu_0$.
For derivatives of $H$ use the elementary bound for $0<D_i\le d_*$,
\[
 D_i^{-m}e^{-L D_i^{-p}}\le C_m d_*^{-m}e^{-L d_*^{-p}}
\]
for large $L$, since $d_*$ is bounded. Thus branches approaching
their own zero while another is positive cause no loss. For
derivatives of $\chi$ use the first inequality of \eqref{eq:weights}.

\begin{proof}[Proof of \prop{prop:realize}]
We verify the jet requirement for each assertion and then complete
both constructions by the same correction.

\step{(1) The positive interior field.}
Let $g_p$ be the sum of the side columns. On $\vartheta\ge a_2$
we have $g_0=q+g_p$ and
$|\nabla^l g_p|\le C_l H\mu_0^{C_l}$, since the capped height is
bounded below there. Where $H/Q_0<\mu_0^{-B_2}$ with $B_2$ large
enough, $|g_0|\ge c\bar r Q_0$. To check this up to the wall, take
a collar of width $\mu_0^{-B_3}$ on which $H/Q_0$ varies by at most
a fixed factor on normal segments from such a point to the wall.
This holds for fixed $B_3$ large since the logarithmic derivative
costs a power of $\mu_0$ for $\vartheta\ge a_2/2$. Integrate the normal
derivative of $g_p/Q_0$ from its zero boundary value there. Outside
this thin collar the value bound alone suffices after taking
$B_2>B_3+C$ for the derivative and value losses. Since
$q/Q_0=\phi\ge c\bar r$, the assertion follows. This region already
has the required lower bound for the first expression in
\eqref{eq:choice}, for every choice of coefficients.

On the remaining region $H/h\ge c\mu^{-C}$, by \eqref{eq:weights}
on the cutoff transition and the definition of the region elsewhere.
It lies in $\vartheta\le a_4$ for large $N$, since
$C e^{-c\kappa N}<\mu_0^{-B_2}$ for sufficiently small $\kappa$.
Use the nearest side group of \lem{lem:packet}, whose normalization
by $h$ therefore costs only a fixed power.

\step{(2) The massive interior waves.}
Where $\vartheta<a_2$, $H/h\ge1/2$ by \eqref{eq:weights} and the
support of $\chi$. Where $\vartheta\ge a_2$ and $H\ge Q_0$ the same
bound holds and $\vartheta<a_3$. Use the nearest side group in both
cases. At all remaining points $\chi=1$ locally, $Q_0/h\ge1/2$,
and \lem{lem:core} supplies a group with the required inverse.
The columns in that group have zero defect there. This use of
space-only $\vartheta=m$ is why \eqref{eq:spatialcond} was required
throughout an interval of levels.

\step{Common correction.}
Subdivide the relevant height bands also into dyadic bands of
$\bar r$ with representative $r'$, including the capped value.
On each resulting set $\Lambda$ is comparable to $\mu_0/(sr')$,
and the sum of inverse squares of these parameters is at most
$C\mu_0^{-2}$. Derivative bounds in \eqref{eq:globalcols} give
those of \lem{lem:choose} on inverse polynomial neighborhoods in
the larger slab. In fact $d_*$ and $\bar r$ are Lipschitz, so a
sufficiently small such neighborhood remains at comparable scales.
Nets for the two probability estimates can be taken in the subset
under consideration even when it is not open. The defect of the
selected columns in \eqref{eq:colbound} is small enough for the
Hessian condition of \lem{lem:choose} on prescribing a fixed finite
power. We obtain a realization with
\begin{equation}\label{eq:globalgen}
                \sum_{j=1}^4 |G_j|/h^j\ge\Lambda^{-C_4}
\end{equation}
everywhere in the physical interior of $U$, increasing $C_4$ to
absorb fixed constants and the positive-field region of part (1).

\step{Uniform estimates at fixed order.}
The exponents for rank and group size in \lem{lem:packet},
then for the nets, sums and
the two exclusions in \lem{lem:choose}, depend only on polynomial
bounds and fixed geometry. The same is true of $C_4$.
Apply \lem{lem:small} with $J_0=2$ and the desired $k$ (take $k=0$
in part (1)), also preserving half of \eqref{eq:globalgen}.
It prescribes finitely many residual orders and powers. Include
the additional powers for the column counts and those needed for
rank. Select $\kappa$ small enough for these requirements by
\eqref{eq:budget} and for the comparison in part (1), and then take
$N$ large, including for the constants depending on $\kappa$.
No new uniform powers are required after this choice.

Equations \eqref{eq:repair}--\eqref{eq:gauge} now give the desired
pair on $U$ away from the wall. In part (2),
$\Lambda^{-2}\le e^{-2\kappa^2 N}$, so reducing $c_k$ absorbs any
fixed norm constants.

\step{Smooth extension at fixed parameters.}
Now hold $\kappa$ and $N$ fixed. In \eqref{eq:globalcols} we can
use any derivative order $l$ and power $J$ as $\Lambda\to\infty$,
with constants allowed to depend on $l,J,\kappa,N$.
The proof of \lem{lem:small} therefore gives
flatness of $u-g_0$ and $V-V_0$ at both the wall and $\{d_*=0\}$.
The trial field itself has zero wall value. At the exposed sides
$\chi=0$ nearby and $H\le C e^{-Ld_*^{-p}}$, so the trial field
is also flat there. These extensions by zero are smooth even at
intersections of sides. Indeed $d_*$ is Lipschitz and bounded by
a constant times the distance from each point of $U$ to $\{d_*=0\}$.
Thus every derivative approaching a side is smaller than any power
of that distance.
Successive difference quotients give the derivatives of the extensions.
The same reasoning uses $\bar r$ at the wall for the changes.
The equation extends by continuity, with $V=V_0$ outside $U$.
Finally the preserved lower bound rules out an open subset of $U$
on which $u$ vanishes identically. At either temporal endpoint of
the restricted slab any active zero is approached by positive points
at that same time, since $d_xD_i\ne0$ in the interior and $\pin D_i>0$
at the wall. Positive points in turn are limits of positive points
at interior times and spatial positions. Thus $\supp u=\overline U$
also after restriction.
\end{proof}

\begin{proof}[Completion of the proofs of Theorems~\ref{thm:stationary}
and~\ref{thm:moving}]
If \eqref{eq:static} has no solution, take a witness by
\prop{prop:altern}. For any compact $Z\subset W$ choose an open
neighborhood $O$ of $K$ with $\overline O\cap Z=\varnothing$.
Part (2) of \prop{prop:front} and part (2) of \prop{prop:realize}
give \eqref{eq:upperfailure}, with room at both time ends.
Taking $Z=\overline{W_0}$ rules out (3) in \thm{thm:stationary}.

For \thm{thm:moving}, a witness is disjoint from both compact
observation sets by \eqref{eq:movingK} and \eqref{eq:avoids}.
Apply part (1) of the same two propositions in a neighborhood with
closure disjoint from them. Both the field and all its derivatives
vanish near the two sets. The specified middle point belongs to the
open support region, so the state is nonzero by uniqueness.
This excludes all the asserted estimates on every pair of subwindows.
\end{proof}

\section{Stability near spatially constant potentials}\label{sec:transfer}
If the free wave is observable, \eqref{eq:stability} gives a radius
of stability about each bounded matrix time profile on the same
observation set and time interval. We first compare the profile
with zero potential. The integral
transformation uses the classical Goursat construction for
Sturm--Liouville transmutations. The scalar model in
\cite[Section~4, (4.3)--(4.4)]{KT} has
$H_{uv}=q(u+v)H$, $H(u,0)=\tfrac12\int_0^u q(s)\,ds$ and $H(0,v)=0$.
We derive both kernels with their respective multiplication
orders and the estimates for measurable matrix coefficients.

Let $\omega$ be a fixed measurable spatial observation set and let
$\mathfrak C(V;\omega,T)$ be the least norm constant in
\eqref{eq:obs} for that coefficient and region, with value $\infty$
if no finite constant works. For the following analytic comparison
$D$ may have any smooth Dirichlet boundary. We retain compactness,
connectedness and $d\ge2$.

\begin{theorem}\label{thm:profile}
For any measurable matrix $C(t)$ with $\|C\|_\infty\le N^2$, $N\ge1$,
the two costs $\mathfrak C(C;\omega,T)$ and $\mathfrak C(0;\omega,T)$
are finite together. When finite, each is bounded by $C_b e^{C_b N}$
times the other. If the free cost is finite there is $C_*>0$ such that
\begin{equation}\label{eq:stability}
  \sup_{\|C(t)\|_\infty\le N^2,\ \|R(t,x)\|_\infty\le e^{-C_*N}}
           \mathfrak C(C+R;\omega,T)\le e^{C_*N}.
\end{equation}
The constants are independent of the number of components and $R$
is any measurable matrix multiplication.
\end{theorem}

\begin{proof}
We first preserve the middle data exactly and then return to the
left endpoint.

\step{Step 1. The two transformations.}
For $0\le t\le b$, $-t\le s\le t$, put $r=(t+s)/2$, $q=(t-s)/2$.
Use the integral equation
\begin{equation}\label{eq:goursat}
 K(r,q)=\frac12\int_0^r C(v)\,dv+
                   \int_0^r\!\int_0^q K(p,l)C(p-l)\,dl\,dp .
\end{equation}
On the triangle $r,q\ge0$, $r+q\le b$, successive integration in
each variable gains a factorial. Consequently the Picard series
converges uniquely and
\[
 \|K\|_\infty\le\tfrac12 bN^2\sum_{j\ge0}
             \frac{(b^2N^2)^j}{(j!)^2}\le\tfrac12 bN^2e^{2bN}.
\]
Equation \eqref{eq:goursat} also gives a Lipschitz bound
$C_b e^{C_b N}$. For $k(t,s)=K(r,q)$ we have
\[
 k_{tt}-k_{ss}=k(t,s)C(s),\quad
 k(t,t)=\tfrac12\int_0^t C(v)\,dv,\quad k(t,-t)=0 .
\]
If $u_{tt}+Au+C(t)u=0$, define
\begin{equation}\label{eq:trans}
                 v(t)=u(t)+\int_{-t}^t k(t,s)u(s)\,ds .
\end{equation}
On the negative half apply the same rule to $u(-t),C(-t)$ and
reflect back. We obtain $v_{tt}+Av=0$ with $v[0]=u[0]$.
Indeed for smooth coefficients and finite modes, applying
$\partial_t^2+A$ to the integral and integrating twice in $s$
gives the boundary terms
\[
  2\frac{d}{dt}k(t,t)u(t)+2\frac{d}{dt}k(t,-t)u(-t)
\]
and the interior integrand $(k_{tt}-k_{ss}-k C(s))u(s)$.
The boundary terms sum to $C(t)u(t)$ and the integral term vanishes.
The integral and its derivative are zero at $t=0$.

Conversely, to map a free wave to the profile equation, change the
first term in \eqref{eq:goursat} to its negative and the integrand to
$-C(p+l)K(p,l)$. This gives $k_{tt}-k_{ss}=-C(t)k(t,s)$ and the
same bounds. The multiplication order in the two formulas permits
noncommuting coefficients.

For measurable $C$ approximate in $L^1$ with the same uniform bound.
The inhomogeneous error in the equation for the difference of kernels
is bounded by $C_b(1+\|K\|_\infty)\|C-C_j\|_1$, by integration
in either $p-l$ or $p+l$. The same Picard bound gives uniform
convergence. Continuous dependence of the finite mode solutions
and then spectral approximation in $X$ prove the transformations
for all weak solutions.

\step{Step 2. Observation and perturbation.}
The transformations commute with restriction in space and have
$L^2(J)$ operator norm at most $C_b e^{C_b N}$ by the kernel bound.
Since they preserve the middle data, the costs measured there
are comparable in both directions. Use \eqref{eq:growth} to move the
data back to $-b$. The free vector cost is the scalar cost by summing
the squared component estimates.

For a unit initial state the difference between the $C+R$ and the
$C$ solutions has zero initial data and source $-Ru_{C+R}$ in the
profile equation. For $\|R\|_\infty\le1$, \eqref{eq:growth} twice
gives an observation difference at most
$C_b e^{C_b N}\|R\|_\infty$. The observation for $C$ is bounded
below by $c e^{-C N}$ when the free cost is finite. Taking $C_*$
large compared with both exponents and constants proves
\eqref{eq:stability}.
\end{proof}

For scalar potentials set
\[
 \mathcal I=\{V\in L^\infty(J\times D;\R):
                          \mathfrak C(V;\omega,T)=\infty\}.
\]
Let $\mathcal Z$ consist of the smooth real scalar potentials on
$J\times D$ for which \eqref{eq:wave} has a nonzero smooth real
solution vanishing almost everywhere on $J\times\omega$. Define
\[
 r_\infty(N)=\inf_{V\in\mathcal I}\|V-N^2\|_\infty,\qquad
 r_k^{\,\mathrm{sm}}(N)=\inf_{V\in\mathcal Z}\|V-N^2\|_{C^k}.
\]
Empty infima are infinite. The $C^k$ norm includes the supremum of
the function itself. We keep the \emph{same} observation throughout.
Stability gives a lower bound for the distance. The upper bound
requires a geometric construction.

\begin{corollary}\label{cor:distance}
Let $W_0,W$ be relatively open with $\overline{W_0}\subset W$.
Suppose \eqref{eq:static} fails for $K=D\setminus W$ at $b=T/2$
and $\omega=W_0$ observes the free wave at $T$. Fix an integer
$k\ge0$. For any smooth wall or none there is $C>0$ such that
for all sufficiently large real $N$,
\[
 e^{-CN}\le r_\infty(N)\le r_k^{\,\mathrm{sm}}(N).
\]
If in addition $\partial D$ is empty or weakly convex, there is
$c_k>0$ such that for all sufficiently large real $N$,
\[
 r_k^{\,\mathrm{sm}}(N)\le e^{-c_k N}.
\]
\end{corollary}
\begin{proof}
By \eqref{eq:stability} with $C(t)=N^2$, the closed $L^\infty$
ball of radius $e^{-C_*N}$ about $N^2$ misses $\mathcal I$.
A nonzero invisible smooth wave has nonzero initial state by
uniqueness. Hence $\mathcal Z\subset\mathcal I$, which gives the
second inequality by comparison of norms. These two steps use only
free observation on the fixed set $\omega$ at time $T$.

For the last bound, the wall assumption permits us to apply
\thm{thm:stationary} to
$W$. Choose $Z=\overline{W_0}$ in \eqref{eq:upperfailure}.
Restriction to $J$ gives a member of $\mathcal Z$ for each
sufficiently large real $N$, proving the upper bound.
\end{proof}

\section{The original observation region and the convex-body time}\label{sec:convex}
Under the hypotheses of \thm{thm:stationary}, a witness in
$J\times K$ obstructs uniform observation on each compact subregion
of $W$ when we require estimates for every finite potential bound.
The solution constructed near the witness can still meet $W$.
We now give criteria for observation on $W$ itself. For the exterior
of a convex body they decide the endpoint exactly.

\subsection{A compactness argument for each potential bound}
Fix a stationary volume observation $\omega$ and a finite number of
components. We use $X$ for the initial data. The next lemma holds
on a compact $D$ with arbitrary smooth Dirichlet boundary or none.
It reduces a uniform estimate to uniqueness in the energy space.

\begin{lemma}\label{lem:compact}
Assume $\mathfrak C(0;\omega,T)<\infty$. On a ball
$\|V\|_\infty\le M$ the observation constants are uniformly bounded
if and only if no potential in the ball admits a nonzero invisible
energy solution.
\end{lemma}

\begin{proof}
We first obtain an exact invisible weak solution from failure of
uniformity. Write $\mathcal D F$ for the displacement of the free
response with zero initial data. The map
$\mathcal D:L^2(J\times D)\to C(J;L^2(D))$ is compact. The tail
above frequency $R$ costs at most $\sqrt T/R$ by the free sine
formula, and low modes are equicontinuous by the velocity estimate.
For a sequence of unit initial states with observations tending
to zero, \eqref{eq:growth} bounds $F_j=-V_j u_j$ in $L^2$.
Pass to a subsequence with $\mathcal D F_j$ convergent. The free
observations of the initial states are Cauchy, so the initial states
are Cauchy by free observability. Hence $u_j\to u$ in $C(J;L^2)$.
On a further subsequence $V_j$ tends weak star to a potential $V$ in
the ball, by separability of $L^1$. Then $V_j u_j\rightharpoonup Vu$
in $L^2$ by testing against $L^2$ functions. The Duhamel formula
gives an invisible weak wave with unit initial state.

We show that this wave has energy data. Removing a sufficiently
short terminal interval preserves free displacement observability,
since the lost squared observation is at most $C\eps$ times the
squared initial norm by the free group bound. Put $F=-Vu$ and
$v=u-\mathcal D F$. On the observation cylinder $v=-\mathcal D F$,
whose first time derivative is in $L^2$. The forward difference
quotients of $v$ are free waves with uniformly bounded observations
on the shortened fixed interval. Thus their initial states are
bounded in $X$. On each finite spectral block the limit of the
initial states is $(v_t,-Av)$ at the initial time. Summing the
bounds gives $v_t\in L^2$, $Av\in H^{-1}$ there, whence
$v\in H^1_0$ since $v\in L^2$. The response is already an energy
wave. This proves the required regularity. Conversely a nonzero
invisible energy wave contradicts any finite uniform estimate.
\end{proof}

Let $W\subset D$ be relatively open, $K=D\setminus W$ and
$D^\circ=D\setminus\partial D$. Put
\[
 B_b(K)=\{x\in K:(0,x)\text{ belongs to some witness in }J\times K\}.
\]
This is compact by the closed-set limit argument of
\cor{cor:beta}. The proof of \prop{prop:altern} works unchanged with
$\cK_0$ in the middle sign and measure replaced by any compact
subset of that slice, requiring $F$ to meet this subset. In particular
$x\in B_b(K)$ exactly when \eqref{eq:meas} is possible with
$m=\delta_{(0,x)}$. Equivalently, $\vol B_b(K)=0$ means that
for almost every $x\in K$ one can solve \eqref{eq:static} with
the middle sign required only at $x$. The function may depend on
$x$. All other inequalities retain their full index sets.

To construct an invisible wave on $W$ we need room to enlarge a
witness. A compact subset of the relative interior of $K$ is
separated from $\overline W$, but it can meet the physical wall.
For the construction define
\[
 \mathcal H(K)=
 \begin{cases}
 \{H\subset\operatorname{int}_D K:H\text{ compact}\},
     &\partial D=\varnothing\text{ or }\II\ge0\text{ on }\partial D,\\
 \{H\subset (\operatorname{int}_D K)\cap D^\circ:H\text{ compact}\},
     &\text{otherwise}.
 \end{cases}
\]

\begin{proposition}\label{prop:raw}
At $T=2b$ the following assertions hold.
\begin{enumerate}
\item For any smooth wall or none, if the free estimate on $W$
holds and $\vol B_b(K)=0$, observation on $W$ is uniform on each
finite potential ball for each fixed finite number of components.
\item Suppose $J\times H$ contains a witness for some
$H\in\mathcal H(K)$. Thus wall contact by $H$ is allowed only
for a weakly convex wall. For every integer $k\ge0$ there are
a compact $L_0\subset\operatorname{int}_D K$, $c,\sigma>0$ and
$N_0<\infty$ such that for every real $N\ge N_0$ there are a smooth
real scalar potential $V$ and a nonzero smooth real solution $u$
of \eqref{eq:wave} on $J_\sigma$ with
\[
    \|V-N^2\|_{C^k(J_\sigma\times D)}\le e^{-cN},
    \qquad \supp u\subset J_\sigma\times L_0 .
\]
In particular $u=0$ near $J_\sigma\times\overline W$.
\end{enumerate}
\end{proposition}
\begin{proof}
\textbf{(1)}
For a nonzero invisible energy wave let $F$ be the closure in
$J\times D$ of its support at open times. Then $F\subset J\times K$.
Suppose a test $S$ as in \defn{def:cert} violates \eqref{eq:test}
at $z_0=(t_0,x_0)$ with $|t_0|<b$. Near $z_0$ we have $u=0$ on
$\{S>S(z_0)\}$ by the relative maximum on $F$. At a wall contact
the test satisfies $\pnu S(z_0)<0$. The proof of \lem{lem:reach}
now gives $u=0$ in a neighborhood of $z_0$ by letting $s\to\infty$
in \eqref{eq:iterate} with $a_1=o=0$, a contradiction.
Thus $F$ satisfies \eqref{eq:test}, and uniqueness of evolution
implies that it meets the middle. Outside $B_b(K)$ the wave vanishes
in space-time neighborhoods of the middle points. Both middle data
are therefore supported on $B_b(K)$. They are $L^2$ functions and
hence zero, a contradiction. Apply \lem{lem:compact}.

\step{(2)}
Choose a relatively open $O\supset H$ with
$L_0=\overline O\subset\operatorname{int}_D K$.
For an empty or weakly convex wall, apply \prop{prop:front}(2)
to the witness with hidden set $H$ and neighborhood $O$.
Take $0<\sigma<a/4$ in \prop{prop:realize}(2).
By \eqref{eq:spatialfront}, the support projects into
$\{m\ge-b-a\}\subset O$, and the positive region meets the middle.

For any other wall, $H$ is compact in $D^\circ$ by definition.
Choose $O$ so that $L_0\subset D^\circ$. In a collar disjoint
from $L_0$, interpolate the metric by a smooth cutoff to a product
$dr^2+g_{\partial D}$ near $r=0$, where $r$ is inward distance.
Gluing two copies along the wall gives a smooth closed manifold
with the original metric near $L_0$ in the first copy. The witness
test on $J\times H$ is unchanged, since it uses only local
derivatives there. Apply the preceding construction on this closed
manifold with the same $O$. Restrict the wave to the first copy.
It vanishes near the modified collar, so it solves the equation for
the original metric and satisfies the Dirichlet condition.
The restricted potential retains the exponential estimate, since
the two fixed $C^k$ norms are equivalent and we may decrease $c$.
\end{proof}

For the fixed number of components let $T_{\rm all}(W)$ be the
infimum of the times $T>0$ at which \eqref{eq:obs} holds on $W$
itself for every finite bound $M\ge0$. The constant $C_M$ may
depend on $M$ and the component count. Use $\inf\varnothing=\infty$.
With $\beta(H)$ defined by \eqref{eq:static} for hidden set $H$, put
\[
 \beta_-(K)=\sup_{H\in\mathcal H(K)}\beta(H).
 \qquad\text{Then}\qquad
 2\beta_-(K)\le T_{\rm all}(W)\le 2\beta(K).
\]
Indeed, for $0<b<\beta_-(K)$ choose $H\in\mathcal H(K)$ with
$\beta(H)>b$. By \cor{cor:beta} and \prop{prop:altern} there is
a witness there. A single pair from \prop{prop:raw}(2) defeats
the estimate for $M=\|V\|_\infty$. In a system take $V$ times
the identity and put the wave in one component. For $b>\beta(K)$
the certificate
gives observation even with a margin by \secname{sec:prop}.
The alternative in \secname{sec:alt}, its closed-set limit argument
and this sufficient estimate use no convexity of the wall.
The two bounds leave attainment at equality to be decided separately.

The same localization explains the interior case of the distance
estimate. Suppose $K\subset D^\circ$, $\overline{W_0}\subset W$
and \eqref{eq:static} fails for $K$. With $W_0$ relatively open,
$K\in\mathcal H(D\setminus W_0)$ even for a nonconvex wall.
A witness in $J\times K$ exists by \prop{prop:altern}. Applying
\prop{prop:raw}(2) to $W_0$ with $H=K$ gives the smooth upper
bound of \cor{cor:distance} on $W_0$ whenever the free estimate
there holds.

\subsection{The length seen by the free wave}
We compute the free time for the geometry of \thm{thm:convex}
without using hypotheses on tangency to the ambient boundary.

\begin{lemma}\label{lem:freebody}
For a compact convex body $K\Subset\Omega$ the free displacement
estimate on $\Omega\setminus K$ holds if and only if $T>\diam K$.
\end{lemma}

\begin{proof}
Translate the time interval to $[0,T]$. We prove the ray obstruction,
then compactness and uniqueness for longer times.

\step{Step 1. Short segments.}
For $T<\diam K$ contract a diameter slightly about an interior point.
A straight segment of length $T$ in direction $e$ now fits in
$K^\circ$ with clearance. Choose a nonzero smooth bump $a$ so that
$a(x-te)$ stays compactly inside $K^\circ$ through this time.
The fields
\[
                a(x-te)e^{in(x\cdot e-t)}
\]
have free defects of size $O(n^{-1})$ in $L^1_t H^{-1}_x$.
The quadratic and linear powers of $n$ cancel, and for the remaining
smooth amplitude integrate once by parts in direction $e$. The
zero-data free correction has displacement $O(n^{-1})$ in $C_tL^2_x$
whereas the initial displacement norm is fixed. This contradicts
observability, also for real waves by taking real and imaginary
parts. At equality use openness under deletion of a short terminal
interval, proved in \lem{lem:compact} directly from the free group.

\step{Step 2. Compactness for $T>\diam K$.}
Consider a bounded sequence of free initial states with observations
tending to zero. Subtract a weak limit along a subsequence. We now
have weakly null data and observations still tending to zero, since
the limit is invisible. Choose $\chi\in C^\infty_c(\Omega)$ equal to
one on a neighborhood of $K$ with $\diam(\supp\chi)<T$.
Extend $\chi u_j$ by zero to $\R^d$. Its free source tends to zero
in $L^1_tH^{-1}(\R^d)$, since
\[
          [\Delta,\chi]u_j
         =2\operatorname{div}(u_j\nabla\chi)-(\Delta\chi)u_j
\]
involves only the observed displacement. The localized data remain
weakly null in $L^2\times H^{-1}(\R^d)$ by duality with multiplication
by $\chi$. The free Fourier formula on $\R^d$ therefore represents the
localized displacement up to $o(1)$ in $C_tL^2_x$.

Choose a closed time interval of positive length strictly between
$\diam(\supp\chi)$ and $T$. There the whole-space cosine and
sine-over-frequency kernels are smooth on a neighborhood of the
product of the two spatial supports. Indeed at high radial frequency
$\rho$ the phases are $\rho((x-y)\cdot\theta\pm t)$ with the factor
in parentheses bounded away from zero. After cutting out low
frequencies, repeated radial integration by parts on dyadic annuli
gives summability with every fixed number of spatial and temporal
derivatives. The low frequency kernels are smooth directly.
Localizing these kernels on both sides by smooth cutoffs with
slightly larger supports thus gives compact maps even from the
negative index into local space-time $L^2$, by uniform bounds on
kernel derivatives and compact embedding. Consequently $\chi u_j$
tends strongly to zero there. The observation controls $(1-\chi)u_j$.
Full displacement on this interval controls the data by the free
Gram estimate in \eqref{eq:full}. Thus the weakly null remainder
converges strongly to zero.

\step{Step 3. Uniqueness.}
In particular at every length strictly above $\diam K$ the kernel
of free observation is finite dimensional, since its unit ball is
precompact. Take the nested kernels of initial states on intervals
$[0,S]$ with $\diam K<S<T$. There is a nonempty open subinterval of
lengths on which they equal a fixed finite-dimensional subspace $L_0$,
by monotonicity of dimension starting at any such shorter length.
For two lengths in that subinterval a sufficiently small positive
free time shift maps the common space into itself, by restriction
from the longer interval. This restriction of the group is injective,
hence onto. It follows by iteration and inversion that $L_0$ is
invariant under the group. If nonzero, its complexification contains
a generator eigenvector, since a continuous finite-dimensional group
is a matrix exponential. The displacement $f\ne0$ of this eigenvector
is supported in $K$ and solves $-\Delta f=-\lambda^2 f$ for the
generator eigenvalue $\lambda$. Extension by zero solves the same
equation on $\R^d$ because the support is compact in $\Omega$.
The Fourier transform of this $L^2$ function is supported on the
zero set of $|\xi|^2+\lambda^2$, of measure zero. This is impossible.
The kernel at $T$ is therefore zero. Step 2 applied to a hypothetical
sequence of unit states with vanishing observation proves the estimate.
\end{proof}

\subsection{The circumradius and the endpoint}
The measure in \eqref{eq:meas} gives an upper bound on all possible
middle points for a Euclidean body away from the wall. A finite
collection of light segments realizes the limiting geometry.

\begin{proof}[Proof of \thm{thm:convex}]
Take $D=\overline\Omega$ and $W=D\setminus K$. Its volume norm
is that on $\Omega\setminus K$. The free assertion is
\lem{lem:freebody}. Let $p$ be a center of a smallest enclosing
ball of $K$, of radius $R>0$. Such a center exists by coercivity.
For $x_0\in B_b(K)$, use \eqref{eq:meas} with middle
mass at $(0,x_0)$ and $h=|x-p|^2$. There is no wall measure and
\eqref{eq:marginal} gives
\begin{equation}\label{eq:moment}
                b^2+|x_0-p|^2=\int |x-p|^2\,de\le R^2 .
\end{equation}
Thus for $b>R$ no witness exists, and for $b=R$ the middle set
is contained in a singleton. For $b>R$ one can also take the direct
certificate $|x-p|^2-\alpha t^2+\eps$ with
$R^2/b^2<\alpha<1$ and small $\eps>0$. By \secname{sec:prop}
this suffices for observation with a margin on any such $\Omega$.
At $b=R$ with $2R>L$, \lem{lem:compact} gives both middle data
of a putative invisible limit in $L^2$. Neither can be nonzero
on a singleton. Thus \prop{prop:raw}(1) gives observation on the
entire exterior. If $2R=L$ even the free estimate fails.

For the reverse bound, zero belongs to the convex hull of the contact
directions $(x-p)/R$ for $x\in K$ with $|x-p|=R$. Otherwise strict
separation of this compact set from zero in one direction permits
a small displacement of $p$ in that direction, decreasing all contact
distances and, by compactness, the maximum distance. To justify the
compactness used here, affine dependence reduces any convex
combination to at most $d+1$ points. The hull is therefore compact.
Choose unit vectors $v_i$ among the contacts and positive weights
$\lambda_i$ with $\sum_i\lambda_i=1$, $\sum_i\lambda_i v_i=0$.
Then $p\in K$. For $b\le R$ consider
\begin{equation}\label{eq:star}
 F=\bigcup_i\{(t,p+|t|v_i):-b\le t\le b\}\subset J\times K .
\end{equation}
For $0<|t|<b$ the local maximum test follows by restriction
to a straight light segment. At the vertex both one-sided derivatives
$\pm S_t+d_xS(v_i)$ are nonpositive for every $i$.
Taking the weighted sums shows $S_t=0$, then $d_xS(v_i)=0$ for
every $i$. The one-sided second derivatives are therefore nonpositive,
which proves \eqref{eq:test}. Hence $F$ is a witness, including at
$b=R$.

When $b<R$, contract the star about an interior point of $K$ by a
ratio $\theta<1$ with $\theta R>b$. With the new center, the same
directions and unit speeds give \eqref{eq:star} compactly inside
$K^\circ$. Its spatial projection belongs to $\mathcal H(K)$, so
\prop{prop:raw}(2) gives the exact invisible waves with the
exponential bound on the full exterior.

At $b=R$ fix any relatively open $W_0$ with
$\overline{W_0}\subset W$. For $K'=D\setminus W_0$ we have
\[
        K\subset(\operatorname{int}_D K')\cap D^\circ
            =(D\setminus\overline{W_0})\cap\Omega .
\]
Hence $K\in\mathcal H(K')$. Apply \prop{prop:raw}(2) to $W_0$
with $H=K$ and the uncontracted witness \eqref{eq:star}.
The wave may depend on $W_0$. In both constructions the required
neighborhood of $H$ has closure inside $\Omega$. Equivalently one
can construct the wave in a large Euclidean ball containing
$\overline\Omega$ and restrict it to $\Omega$, since it vanishes
near $\partial\Omega$. This proves the asserted time sets.
\end{proof}

For instance take an equilateral triangle of side $L$ inside a smooth
planar domain. Its circumradius is $L/\sqrt3$. The longest chord
has length $L$, whereas the three radii in Figure~\ref{fig:star} are
balanced and support \eqref{eq:star} up to time $2L/\sqrt3$.
For $L<T<2L/\sqrt3$ the original exterior has free observability
and admits the exact invisible waves of \eqref{eq:upperfailure}.
On this exterior, free observation gives
$e^{-CN}\le r_\infty(N)\le r_k^{\,\mathrm{sm}}(N)$ by
\thm{thm:profile} and $\mathcal Z\subset\mathcal I$, as in the proof
of \cor{cor:distance}. The contracted construction itself
gives $r_k^{\,\mathrm{sm}}(N)\le e^{-c_k N}$ for large $N$,
independently of the convexity of $\partial\Omega$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[line cap=round,line join=round]
 \definecolor{tri}{RGB}{27,104,179}
 \definecolor{star}{RGB}{199,78,13}
 \coordinate (P) at (0,0);
 \coordinate (A) at (90:2.35);
 \coordinate (B) at (210:2.35);
 \coordinate (C) at (330:2.35);
 \draw[tri,densely dashed,thick] (P) circle (2.35);
 \filldraw[draw=tri,fill=tri!8,line width=0.9pt]
        (A)--(B)--(C)--cycle;
 \draw[star,line width=1.2pt] (B)--(P)--(C) (P)--(A);
 \node[right] at (0,1.13) {$R$};
 \node[below] at (0,-1.175) {$L$};
 \node[above left] at (P) {$p$};
 \foreach \x in {A,B,C,P} \fill[star] (\x) circle (1.7pt);
\end{tikzpicture}
\caption{The spatial projection of the balanced light segments for a triangle.}
\label{fig:star}
\end{figure}

At $T=2R>L$ there is a further distinction between a fixed bound
and all finite bounds. For each fixed $M$ the estimate on the full
exterior persists after deleting a short final time interval.
Extend any potential on the shorter interval by zero and bound the
lost observation using \eqref{eq:growth}. Hence the infima for the
individual balls are strictly below $2R$, and increase to $2R$
as $M\to\infty$ by the counterexamples at every smaller time and
monotonicity in time. In particular the endpoint on the full exterior
does not follow by finding a single finite worst potential bound.

\section{Connected observation on the disk}\label{sec:disk}
In \thm{thm:convex} both characteristic times are at most twice the
diameter of the hidden body. A very different scale occurs when
the hidden set reaches the physical boundary. On the closed unit disk
$D\subset\R^2$ the largest central disk in the convex hull of the observation
gives a sharp worst time for connected windows.

We compare $T_{\rm all}(W)$, the infimum for $W$ itself defined
in \secname{sec:convex}, with the threshold $2\beta(D\setminus W)$
for observation with a margin. For $0<a<1$ put
\[
 \mathcal W_a=\{W\subset D:\ W\text{ relatively open and connected},
       \ W\cap\partial D\ne\varnothing,\ B_a(0)\subset\operatorname{conv} W\}.
\]
Here $B_a(0)$ is the open Euclidean disk and $\operatorname{conv}$
takes the ordinary convex hull.

\begin{theorem}\label{thm:disk}
For connected relatively open $W$ in the closed unit disk,
$\beta(D\setminus W)<\infty$ if and only if $W$ meets the boundary
and $0\in\operatorname{int}\operatorname{conv}W$. As $a\downarrow0$,
\begin{equation}\label{eq:disktime}
 \begin{aligned}
 \sup_{W\in\mathcal W_a}T_{\rm all}(W)&=\pi/a+O(1),\\
 \sup_{W\in\mathcal W_a}2\beta(D\setminus W)&=\pi/a+O(1).
 \end{aligned}
\end{equation}
The remainders are absolute. In fact $T_{\rm all}(W)\ge \pi/a-C$
for all sufficiently small $a$ when $W$ is the union of $B_a(0)$
and a tube of any radius in $(0,a]$ about a radial segment from
radius $a/2$ to the boundary, intersected with $D$.
\end{theorem}

In particular the windows consisting of a disk and a tube as in
\cite[Theorem~2.4, (2.4)--(2.5)]{LLZZ} have worst time $\pi/(2\rho)+O(1)$ at
$a=2\rho$. The relative window is obtained by intersecting the
open disk and tube union with $D$. It is connected, since the arc
starts in the central disk and the intersection of each ball with
$D$ is convex. Enlarging the observation preserves the upper bound.
Neither the tube width nor the length of the arc enters that bound.

There is also a free-wave comparison. Every generalized unit ray
meets each $W\in\mathcal W_a$ in every open interval of length
greater than $2\pi+4$. Indeed gliding rays go around the circle.
For a diameter, a missed chord would put the connected open window
in one of the two open half-disks, contrary to the hull condition.
Any other billiard orbit has successive impact points advancing in
one orientation by a fixed angle $0<\Delta<\pi$, since reflection
preserves tangential velocity. For a missed chord the window must
be in the component on the center side. Thus its boundary points
miss the entire closed short arc of the chord. But
$\lceil2\pi/\Delta\rceil$ successive short arcs cover the circle.
Allowing two units to start the first full chord, the total time
is at most
\[
 2+(2\pi/\Delta+1)\,2\sin(\Delta/2)\le2\pi+4 .
\]
Here we use the usual generalized rays on the disk, consisting of
these reflected chords and their gliding limits. At tangency the
free line has quadratic contact with the circle, so there is no
infinite-order contact. Thus for the relative cylinder
$\R\times W$ the geometric time in
\cite[Definition~1.6, Remark~1.7(4)]{LRLTT} is at most $2\pi+4$.
By \cite[Proposition~1.2, (6), Theorem~1.8$'$]{LRLTT} we obtain
free Dirichlet displacement observation in $X$ for $T>2\pi+4$.
The Dirichlet energy and inhomogeneous norms are equivalent here
by Poincar\'e's inequality. This external estimate is used only for
the free comparison. In particular \eqref{eq:disktime} exhibits an unbounded ratio of the
two time scales, even among connected windows with finite times.

\subsection{Necessity and a rotating obstruction}
Suppose first that $\beta(D\setminus W)<\infty$. Take the spatial
$h$ of \cor{cor:beta}. If the whole wall were unobserved, the second
derivative of $h$ along the circle with its arclength parameter
would be $\Hess h[\tau,\tau]-\pnu h>0$ for the unit tangent $\tau$.
This contradicts periodicity. If zero is outside the interior of
the convex hull, separation puts $W$ in a closed half-plane through
zero. Relative openness excludes points of the bounding diameter,
even at the two ends. Along that entire diameter $h$ would be
strictly convex with a positive derivative at the starting point
and a negative derivative at the other end. This too is impossible.

For the lower bound use coordinates $x=(y,z)$ and the radial segment
from $(0,-a/2)$ to $(0,-1)$. Set
\[
 \begin{gathered}
 A=a+a^2,\qquad q=a+3a^2,\qquad \lambda=a+5a^2,\\
 n(t)=(\sin(\lambda t),\cos(\lambda t)),\qquad
 m(t)=(\cos(\lambda t),-\sin(\lambda t)).
 \end{gathered}
\]
Write $Z=x\cdot n(t)$, $Y=x\cdot m(t)$. If $2b<\pi/\lambda$ the set
\[
         F=\{(t,x)\in J\times D:\ D_0=Z-A-qY^2\ge0\}
\]
is disjoint even from the closure of the observation cylinder.
Indeed $Z\ge A>a$ and the projection of the radial segment on $n(t)$
is nonpositive. We check that $F$ is a witness. It meets the middle.
At a wall point with $D_0=0$ we have $Z=O(a)$ and
$\pin D_0=qY^2-A>0$, since $Y^2=1-Z^2$. Hence at every wall
point of $F$ the inward direction enters $F$ and no test with
$\pnu S<0$ is possible.

At an interior point of $D_0=0$ take a unit direction $v$ tangent
in the sense
\[
          \lambda Y(1+2qZ)+v_Z-2qYv_Y=0 .
\]
There is a root on the semicircle $v_Y>0$ by opposite signs at
its ends, and $v_Z=O(a)$, $v_Y=1+O(a^2)$. Along the straight light
line in that direction,
\begin{align*}
 D_0''&=-\lambda^2 Z+2\lambda v_Y
       -2q\big((v_Y-\lambda Z)^2+Y(-\lambda^2Y-2\lambda v_Z)\big)\\
      &=2(\lambda-q)+O(a^3)>0 .
\end{align*}
Thus the line lies in $F$ on both sides of the contact for sufficiently
short travel. This gives \eqref{eq:test}. At interior points with
$D_0>0$ any direction works. The spatial projection is compact
in the relative interior of $D\setminus W$. Since the disk is
convex, this projection belongs to $\mathcal H(D\setminus W)$
even where it meets the circle. By \prop{prop:raw}(2) we obtain
exact invisible waves on the original window. This proves
the required lower bound since $\pi/\lambda=\pi/a-O(1)$.

\subsection{Depth of a witness inside the convex hull}
The upper bound requires information near a path in $W$ without
any uniform lower bound on its thickness. We use the winding number
of the path closed by a chord. Put $C_W=\overline{\operatorname{conv} W}$.
The following estimate allows a change of spatial scale in just
one direction.

\begin{lemma}\label{lem:hull}
Let $W$ be nonempty, relatively open and connected in $D$, and let
$F$ be a witness in
$J\times(D\setminus W)$. For every invertible affine map $B$ of
the plane, $(t,x)\in F$, $|x|<1$, and $l=b-|t|\ge2$,
\begin{equation}\label{eq:hull}
 \dist(Bx,\R^2\setminus B C_W)
 \le C\diam(BW)e^{-l}(1-|x|),
\end{equation}
with an absolute $C$.
\end{lemma}

\begin{proof}
We prove a bound for one chord and then pass from finitely many
chords to a supporting half-plane.

\step{Step 1. Closing a path.}
Join $U,V\in W$ by a polygonal path in $W$ and close it by $[V,U]$.
Such paths exist by local convexity of the disk in small balls
contained relatively in $W$ and connectedness. Let $G_0$ be the
open set off the cycle where its winding number is nonzero.
Its boundary is on the cycle. It lies in the convex hull of the
path by separation and the existence of a single angle branch
in a half-plane. In particular $G_0$ is in the open disk.

Let $\ell$ be affine, nonpositive on $[V,U]$, bounded above on
the path by $H>0$ and thus by $H$ throughout $\overline G_0$.
For $|t_*|\le b-1$ maximize
\[
    \ell(x)-4H(1-|x|^2)-2H(t-t_*)^2
\]
on the part of $F$ with $x\in\overline G_0$ and $|t-t_*|\le1$.
Any positive maximum is away from the spatial and temporal faces.
It is impossible since the Hessian on every light direction equals
$4H$. At a critical point use Step 1 of the proof of \prop{prop:altern},
which only uses the local strict inequalities. Consequently
$\ell(x)\le4H(1-|x|^2)$ on that spatial part for $|t|\le b-1$.

For $0<\alpha<1$ put
\[
 \phi(r)=e^r(1-r),\qquad w(t)=8H\cosh(\alpha t)/\cosh(\alpha(b-1)).
\]
The function $\phi(|x|)$ is $C^2$ at zero. With $r=|x|>0$ and
$u=x\cdot v/r$ we have
\[
  \Hess_x\phi[v,v]+2|d_x\phi(v)|+\phi=-r e^r(1-|u|)^2\le0 .
\]
Since $|w'|\le w$, $w''=\alpha^2 w$, the light Hessians of
$\ell-w\phi$ are strictly positive in the open disk. This function
is nonpositive on the spatial boundary in $F$ and at the times
$\pm(b-1)$ by the previous bound. The same maximum argument and
$\alpha\uparrow1$ give $\ell(x)\le C H e^{-l}(1-|x|)$ in $G_0$.
For $x\in G_0$ with $Bx$ off the transformed chord, take $\ell$ to
be the pullback of the affine separator with unit normal pointing
from the nearest chord point to $Bx$, zero at that chord point.
With $H=\diam(BW)$ this gives
\begin{equation}\label{eq:chord}
      \dist(Bx,[BU,BV])\le C\diam(BW)e^{-l}(1-|x|)=:\varepsilon .
\end{equation}
If $Bx\in[BU,BV]$, \eqref{eq:chord} holds with zero left side.

\step{Step 2. Bearings from one point.}
For finitely many $U_i\in W$ take paths from one base in $W$ to
each $U_i$. Lift the angles of $BU_i-Bx$ to real numbers $\theta_i$
along the transformed paths with the same initial angle. If
$|\theta_i-\theta_j|>\pi$, then \eqref{eq:chord} holds for that
pair. Indeed a chord avoiding $Bx$ subtends an angle of absolute
value less than $\pi$, so closing the two paths by the chord gives
nonzero winding, unchanged up to sign by the affine map.

Discard the points at distance $r_i=|BU_i-Bx|\le20\varepsilon$.
Put $\delta_i=\arcsin(\varepsilon/r_i)<0.051$ for those left.
A lift difference of absolute value greater than $\pi$ must be
within $\delta_i+\delta_j$ of an odd multiple of $\pi$. By
\eqref{eq:chord}, moving $Bx$ to a point of the chord at distance
at most $\varepsilon$ changes the two bearings by at most their
respective $\delta$'s and makes them opposite.

We can choose representatives $\vartheta_i$ with
$|\vartheta_i-\vartheta_j|\le\pi+\delta_i+\delta_j$ for every pair.
This already holds for spread less than $2\pi$. Otherwise shift the
minimum to zero. The maximum is within $0.102$ of $(2m+1)\pi$ for
an integer $m\ge1$. No lift can be farther than $\pi$ from both
extremes, since the two differences would sum to within $0.204$
of an even multiple of $\pi$. A lift within $\pi$ of either extreme
is within $0.204$ of it by comparison with the other extreme. Thus
all differences between the two groups are close to the same odd
multiple $(2m+1)\pi$, with individual errors at most
$\delta_i+\delta_j$. Subtract $2m\pi$ from the upper group.

The intervals $[\vartheta_i-\pi-\delta_i,\vartheta_i+\delta_i]$
intersect pairwise, hence jointly. The middle direction $n$ of
a semicircle starting at a common point satisfies
$n\cdot(BU_i-Bx)\ge-\varepsilon$ for the retained points and
$\ge-20\varepsilon$ for every point in the list. If all points
were discarded any direction suffices. By compactness of the
unit circle, one direction satisfies the latter bound throughout
$BW$, hence throughout $B C_W$. This proves \eqref{eq:hull}.
\end{proof}

\subsection{A moving origin for the angular coordinate}
The estimate \eqref{eq:hull} removes most of the central disk after
a logarithmic time. To keep a bounded error in \eqref{eq:disktime}
we use the transverse width of $W$ twice. It controls the loss of
time in \eqref{eq:hull}, and it shortens the interval of available
angles on one side of a radius.

Fix $W\in\mathcal W_a$, $a$ sufficiently small, and suppose a
witness $F$ exists at half-time $b$. Rotate so that $P_0=(0,-1)\in W$
and put $h=\sup_W|y|\ge a$. After a possible reflection choose
$(u,v)\in W$ with $u\ge h/2$. For this angular argument fix the constants
\[
       \mu=2^{-18},\qquad \kappa=\mu/1000,\qquad \delta=\mu^2/1000 .
\]
Set $d=b-C_0-\log(h/a)-4$ for a large absolute $C_0$.
Here $d$ denotes a time. The symbols $H,D_0$ below denote a time
weight and the displacement of the origin towards $P_0$. If $d<1/a$, then $2b\le\pi/a+C$ already.
We may thus take $d\ge1/a>10\pi$.
For $|t|\le d$ put $s=d-|t|$ and
\begin{equation}\label{eq:shift}
 H=\frac{\cosh(\kappa t)}{\cosh(\kappa d)},\qquad
 D_0=\delta\frac{a}{h}\frac{\cosh(t/2)}{\cosh(d/2)},\qquad
 R=|x-D_0 P_0| .
\end{equation}
We have $H\ge e^{-\kappa s}/2$ and
$\delta(a/h)e^{-s/2}/2\le D_0\le2\delta(a/h)e^{-s/2}$.

Use \lem{lem:hull} with $B(y,z)=(y/h,z)$, so $\diam(BW)\le3$.
On $|t|\le d+4$, if $(t,x)\in F$ with $|x|<1$, the rectangle
\begin{equation}\label{eq:rectangle}
 |y'-y|\le h\varepsilon,\qquad |z'-z|\le\varepsilon,\qquad
 \varepsilon=\delta^2(a/h)e^{-s}(1-|x|),\qquad s=d-|t|,
\end{equation}
cannot be contained in $C_W$. Indeed otherwise the transformed
hull contains the disk of radius $\varepsilon$ about $Bx$,
contradicting \eqref{eq:hull} for $C_0$ large.

For $(t,x)\in F$ we claim
\begin{equation}\label{eq:polarclear}
 \begin{aligned}
 R&\ge a(1-H/10) &&\text{for } |t|\le d,\\
 |y|&\ge(a/3)(1+z) &&\text{for } |t|\le d\ \text{and }z\le-D_0 .
 \end{aligned}
\end{equation}
If the first bound fails the point is interior. For any point of
\eqref{eq:rectangle} put $D'=D_0-(z'-z)$. Since
$\varepsilon\le2\delta D_0$, one has $0<D'<1$ and, by
\eqref{eq:shift}, $D'+h\varepsilon/a<H/10$. The distance from
$(y',z')$ to $D'P_0$ is at most $R+h\varepsilon<(1-D')a$.
Thus every such point belongs to $C_W$ by convexity, a contradiction.
If the second bound fails, $z>-1$ and $|x|<1$ by the alleged
bound on $|y|$. Throughout the rectangle we have $-1<z'<0$ and
$|y'|<(a/2)(1+z')$ since $h\varepsilon\le\delta^2 a(1+z)$.
This would place the rectangle in the triangle with vertices
$P_0,(\pm a/2,0)$, also in $C_W$. For $z\le-1/2$ the second
bound holds even on $|t|\le d+4$ by the same argument, using
$e^4\delta^2$ in place of $\delta^2$.

We need a stronger bound for $y>0$. For $-1/2\le z\le-D_0$
we have $y\ge a/6$ and in fact $y\ge h(-z)/16$. To prove the latter inequality by contradiction, consider
the three interior signs of the triangle $(-a/2,0),(u,v),P_0$,
\[
 y+(a/2)(1+z),\qquad u(1+z)-(1+v)y,\qquad
                        v(y+a/2)-(u+a/2)z .
\]
The first exceeds $a/6$, the second is at least $3h/16$ since
$y<h/32$, and the third is greater than $7y-a/2\ge4y$.
Each changes by at most $4h\varepsilon$ on \eqref{eq:rectangle}.
This again places a forbidden rectangle in $C_W$. At $z=-1/2$
the bound $y\ge h/32$ holds even for $|t|\le d+4$ by the same
estimates.

For $|t_*|\le d$ maximize on $F$ with $|t-t_*|\le4$, $z\le-1/2$,
$y\ge0$ the function
\[
        -y+\frac h{256}
          \big(1+(1+z)+(1+z)^2-(t-t_*)^2/4\big).
\]
The time faces and $z=-1/2$ give negative values, and $y=0$ is
excluded. At the circle the outward derivative is negative. Along
a tangent light direction with spatial part $\xi$ we have
$|\xi_y|\le4/256$, so the light Hessian
$(h/256)(2\xi_z^2-1/2)$ is positive. Thus there is no positive
maximum and $y\ge h/256$ at $t_*$. Since $R\le |y|+|z|$ for
$z\le-D_0$, the combined bounds yield
\begin{equation}\label{eq:angularclear}
 \begin{aligned}
 y&\ge(a+hR)/1024 &&(z\le-D_0,\ y>0),\\
 -y&\ge a/6 &&(-1/2\le z\le-D_0,\ y<0).
 \end{aligned}
\end{equation}
At fixed time we measure the angle from the upward vertical at
$D_0P_0=(0,-D_0)$, positively towards $y>0$,
\[
 (y,z+D_0)=R(\sin\Theta,\cos\Theta),\qquad -\pi<\Theta<\pi .
\]
By \eqref{eq:polarclear} and $P_0\in W$, the downward cut
$\{y=0,\ z\le-D_0\}$ misses $F$ on $|t|\le d$. Hence $\Theta$
is smooth near this compact part of $F$. Figure~\ref{fig:angles}
shows why the $y>0$ bound in \eqref{eq:angularclear} gives an
angular saving proportional to $h$ all the way to the circle.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[line cap=round,line join=round,>=stealth]
 \definecolor{bearing}{RGB}{27,104,179}
 \definecolor{cut}{RGB}{191,70,11}
 \coordinate (O) at (0,0);
 \coordinate (Q) at (0,-0.46);
 \coordinate (P) at (0,-2.40);
 \coordinate (X) at ([shift={(-35:1.60)}]Q);
 \draw[black!60] (O) circle (2.40);
 \draw[->,black!70] (-2.54,0)--(2.68,0) node[right] {$y$};
 \draw[->,black!70] (Q)--(0,2.62) node[above] {$z$};
 \draw[cut,densely dashed,line width=1pt] (Q)--(P);
 \draw[bearing,line width=1pt] (Q)--(X) node[pos=.75,above right] {$R$};
 \draw[bearing,->,thick] ([shift={(90:.68)}]Q)
                   arc[start angle=90,end angle=-35,radius=.68];
 \draw[cut,thick] ([shift={(-35:1.12)}]Q)
                   arc[start angle=-35,end angle=-90,radius=1.12];
 \node[bearing] at (1.02,.30) {$\Theta$};
 \node[cut] at (.66,-1.77) {$\pi-\Theta$};
 \fill (O) circle (1.35pt) node[above left] {$0$};
 \fill (Q) circle (1.65pt) node[left] {$D_0P_0$};
 \fill (P) circle (1.65pt) node[below] {$P_0$};
 \fill[bearing] (X) circle (1.65pt) node[right] {$x$};
 \node[cut,left] at (0,-1.43) {cut};
 \node[anchor=west,align=left] at (3.25,1.55)
  {On $F$ at fixed $|t|\le d$, with $z\le-D_0$};
 \node[anchor=west,align=left] at (3.25,.54)
  {$y>0$ up to the circle\\
   $\displaystyle\pi-\Theta\ge\frac{y}{R}\ge\frac{a/R+h}{1024}$};
 \node[anchor=west,align=left] at (3.25,-.96)
  {$y<0$ with $z\ge-1/2$\\
   $\displaystyle\pi+\Theta\ge\frac{-y}{R}\ge\frac{a}{6R}$};
\end{tikzpicture}
\caption{Angles about $D_0P_0$ with the displacement exaggerated.
The dashed cut misses $F$ at this time.}
\label{fig:angles}
\end{figure}

\subsection{A bound on the remaining angles}
We finish the upper bound by two moving quadratic tests. At the
first contact of a test with $F$ only the component of the center
shift in the direction of the rotating linear functional enters the
calculation.
This permits a shift much larger than $a$ close to the time faces.

\begin{proof}[Completion of the proof of \thm{thm:disk}]
We decrease the available angle on both sides and then exclude
confinement in a half-disk for a fixed time.

\step{Step 1. The angle inequalities.}
For $0\le\lambda\le1$ define
\begin{align*}
 A_\lambda&=(1-\lambda)\mu a+
       \lambda a(1-8a^2)(1-(1-\mu)H),\\
 q_\lambda&=(1-\lambda)\mu a/2+
       \lambda a(1-10a^2)(1-(1-3\mu/4)H),\\
 J_1&=a(1-12a^2)(1-(1-\mu/2)H),\\
 p_\lambda&=A_\lambda+q_\lambda|x|^2,\qquad
 f(t)=\int_t^d J_1(u)\tanh(u/4)\,du,\qquad
 \chi_\lambda=\pi-\sigma+a-\lambda f(t).
\end{align*}
We take $\sigma=h/2048$ for $+\Theta$ and $\sigma=0$ for
$-\Theta$, in accordance with \eqref{eq:angularclear}. The function $f$ is even with $0\le f\le as$.
At both endpoints of the parameter interval, and hence throughout,
\begin{equation}\label{eq:diskgaps}
       A_\lambda-q_\lambda\ge(\mu/8)aH,\qquad
              q_\lambda-\lambda J_1\ge(\mu/8)aH .
\end{equation}
Indeed at $\lambda=1$ consecutive factors involving $H$ differ
by $\mu H/4$ and the constant factors are decreasing.

On $F$ with $|t|\le d$ we have $0<p_\lambda<R$. For $\lambda=1$
use $|x|^2\le2R^2+2D_0^2$. The expression
$R-A_1-2aR^2-2aD_0^2$ increases for $R\le1+D_0$ and is at least
$a(6a^2+H/2)$ at $R=a(1-H/10)$ by $D_0^2\le8\delta^2H$.
For $\lambda=0$ use $p_0\le2\mu a$ and then interpolate.
We claim that on this part of $F$,
\begin{equation}\label{eq:chibound}
              \pm\Theta+\arcsin(p_\lambda/R)<\chi_\lambda.
\end{equation}
At $\lambda=0$, and also at $t=\pm d$ for all $\lambda$,
$\arcsin(p_\lambda/R)\le4\mu a/R$ and $\chi_\lambda=\pi-\sigma+a$.
For $\Theta\ge\pi/2$ use
$\pi-\Theta\ge y/R\ge(a/R+h)/1024$ from \eqref{eq:angularclear}.
For $-\Theta\ge\pi/2$ and $z\ge-1/2$ use
$\pi+\Theta\ge -y/R\ge a/(6R)$. If $-\Theta\ge\pi/2$ and
$z<-1/2$, use $R>1/3$ and $12\mu a<a$. These give
\eqref{eq:chibound} in the specified cases, since an angle
less than $\pi/2$ already satisfies the bound there.

\step{Step 2. First contact.}
If \eqref{eq:chibound} fails, increase $\lambda$ to the first equality.
Reflect $y$ for the minus sign. Abbreviate $\chi=\chi_\lambda$,
$q=q_\lambda$, $A=A_\lambda$, $p=p_\lambda$, and write
\[
 n=(\sin\chi,\cos\chi),\quad m=(\cos\chi,-\sin\chi),\quad
 Y=x\cdot m,\quad Z=x\cdot n,\qquad E=-D_0\sin\chi .
\]
At contact $G_1=Y+E+A+q|x|^2$ has a local maximum zero on $F$.
Indeed $G_1=R\sin(\Theta-\chi)+p$ in these coordinates, with
$\Theta-\chi\in(-\pi/2,0)$ at equality, where the sine is increasing.
The time is interior and the spatial gradient has length at least
$1-2a$. On the wall $\pnu G_1=-A+q-E$.

The displacement term satisfies
\begin{equation}\label{eq:Eshift}
                      |E|+|E''|\le200\delta aH .
\end{equation}
In fact $|\sin\chi|\le h/2048+a+as\le h(2+s)$, while
$|\chi'|,|\chi''|\le a$, $|D_0'|\le D_0/2$, $D_0''=D_0/4$.
The product rule bounds the left side by
$D_0(5h(2+s)/4+3a)$, which gives \eqref{eq:Eshift} by
\eqref{eq:shift}. Therefore the wall derivative is strictly negative
by \eqref{eq:diskgaps}. On every straight light line with spatial
velocity $\xi$ the Hessian at contact is
\[
 -\chi'' Z-2\chi'\xi\cdot n+(\chi')^2(p+E)
                   +E''+A''+q''|x|^2+4q'x\cdot\xi+2q .
\]
Here $p+E>0$, and differentiation gives
\[
 |A''|+|q''|+4|q'|\le(2\kappa^2+4\kappa)a H,\qquad
 |\chi''|\le\kappa aH+(\lambda J_1-|\chi'|)/2 .
\]
The latter uses $(1-\tanh^2 u)/4\le(1-|\tanh u|)/2$.
The Hessian is positive by
$2(q-\lambda J_1)\ge(\mu/4)aH$ and
$2\kappa^2+5\kappa+200\delta<\mu/4$. This contradicts
\eqref{eq:test} and proves \eqref{eq:chibound}.

\step{Step 3. Exclusion of a half-disk.}
On $|t|\le B=10\pi$ a witness meeting the middle cannot be contained
in $\{z>0\}$, in any rotated coordinates. Otherwise put
$k=1/20$, $g(t)=\cos^2(kt)$ and $\alpha=1/40$. Let $q_*>0$ be
the minimum on $F\cap\{|t|< B\}$ of $z/(g(t)(1+\alpha |x|^2))$.
It is attained away from the ends since $z$ has a positive minimum
and $g$ vanishes at the ends. At a maximizing point of
$S=q_*g(t)(1+\alpha |x|^2)-z$, its spatial gradient is nonzero
since $q_*g\le1$, and $\pnu S=q_*g(\alpha-1)<0$ at a wall contact.
The light Hessian divided by $q_*$ is bounded below by
\begin{align*}
 2\alpha g-8\alpha k\sqrt g+2k^2(1-2g)-2\alpha k^2
 &\ge(\alpha-4k^2)g+(2-18\alpha)k^2>0 .
\end{align*}
We used $8\alpha k\sqrt g\le\alpha g+16\alpha k^2$.
This contradicts \eqref{eq:test}.

Take $\lambda=1$ in \eqref{eq:chibound}. For $|t|\le B$,
\[
 f(t)\ge a(1-12a^2)(d-B-4-1/\kappa)
\]
since $\int_0^d H\le1/\kappa$ and
$\int_0^\infty(1-\tanh(u/4))\,du<4$. On this slab $d\ge1/a$
gives $D_0\le2\delta e^{-(1/a-B)/2}$ and $R\ge0.9a$, so returning
to angles about zero costs less than $a$ in circular distance.
All these angles are therefore in the projection of one interval
of length at most
\[
     2\pi-h/2048+4a-2a(1-12a^2)(d-B-4-1/\kappa).
\]
Its length must be at least $\pi$ by the half-disk exclusion. Hence
\[
 b\le\frac{\pi}{2a}+C+\log(h/a)-\frac{h}{4096a}
                                      \le\frac{\pi}{2a}+C' .
\]
This bounds $2\beta(D\setminus W)$ and thus $T_{\rm all}(W)$.
If the central hull condition holds for any radius, it holds for
a sufficiently small one. This proves sufficiency for finite time
as well as \eqref{eq:disktime}.
\end{proof}

\section{Sharp cost for a missed Euclidean ball}\label{sec:cost}
In geometries where the observation estimate holds, a further question
is the dependence on the potential bound. The logarithmic growth
$M^{2/3}$ in \thm{thm:stationary} is optimal in Euclidean space as
soon as an interior ball is missed. The lower bound already holds for
one real component, including in dimension two, and on either of two
one-sided ranges of the coefficient.

\begin{theorem}\label{thm:cost}
Let $\Omega\subset\R^d$, $d\ge2$, be a smooth bounded domain with
Dirichlet condition, and let $\omega\subset\Omega$ be open.
Suppose $\Omega\setminus\overline\omega$
contains a ball. Fix $T>0$, $0<\theta<1$, and $\sigma\in\{1,-1\}$.
For all sufficiently large $M$,
\begin{equation}\label{eq:costlower}
       \sup_{\theta M\le\sigma V(t,x)\le M}
                  \log\mathfrak C(V;\omega,T)\ge c M^{2/3}
\end{equation}
for a constant $c>0$ independent of $M$. It suffices to take real
restrictions of entire scalar potentials, periodic in time with any
one fixed period. The same lower bound holds for the norm cost in
\eqref{eq:energyobs} if the volume window misses a fixed spatial
ball for the whole time, with any normal observation, including
the whole boundary.
\end{theorem}

The assertion is a lower bound whether or not observation holds for
all potentials. Combined with the upper bounds on the actual
subwindows in Theorems~\ref{thm:stationary} and~\ref{thm:moving},
it gives matching orders when those subwindows miss a ball.
For example, take any fixed connected disk window as in
\thm{thm:disk} missing a ball and $T>2\beta(D\setminus W)$.
The upper estimate passes from the smaller window to $W$ by
monotonicity. Thus for each sign the supremum in
\eqref{eq:costlower} on $W\cap\operatorname{int}D$ has order
$M^{2/3}$. This includes the disk and tube of
\cite[Theorem~2.4]{LLZZ} whenever the complement contains a ball.

Duyckaerts, Zhang and Zuazua \cite[Theorem~1.2 and Remark~1.2]{DZZ}
proved the corresponding sharp lower exponent for at least two
components in even space dimension with time-independent potentials.
They use squared norms in (1.14) and ask about the scalar case after
Remark~1.2.

In dimensions $d\ge3$, Frank and Ivanisvili
\cite[Theorem~1, (1)--(2)]{FI} construct smooth real functions
$g\not\equiv0$ and $U$ on $\R^d$ with $\Delta g=Ug$, $U$ bounded
and $|g(x)|\le Ce^{-c|x|^{4/3}}$. This also gives the wave lower
exponent by scaling. Center coordinates in the missed ball and
take a smooth cutoff $\chi$ supported there and equal to one near
zero. Put $s=\eps\sqrt M$ with $\eps>0$ fixed so small that
$\eps^2\|U\|_\infty<(1-\theta)/2$. For
$\lambda=\sqrt{(1+\theta)M/2}$ use
\[
 V(x)=s^2U(sx)+\sigma\lambda^2,\qquad
 w(t,x)=\chi(x)g(sx)
 \begin{cases}
  \cos(\lambda(t+b)) & \sigma=1,\\
  \cosh(\lambda(t+b)) & \sigma=-1 .
 \end{cases}
\]
Then $\theta M\le\sigma V\le M$. Both time factors equal one at
$-b$, so $\|w(-b)\|_{L^2(\Omega)}\ge c s^{-d/2}$ by integrating
$|g|^2$ on a fixed bounded set of positive mass in the scaled
coordinates. Only derivatives of $\chi$ contribute to $(P-V)w$.
On the transition annulus, $g(sx)$ and its spatial gradient have
$L^2$ norm $O(e^{-c_\eps M^{2/3}})$ after decreasing $c_\eps$.
For the gradient, test the rescaled equation against $g(sx)$ times
the square of a slightly wider annular cutoff. The time factor
and the passage to the exact wave with the same data cost at most
$e^{C_T\sqrt M}$ by \eqref{eq:growth} and \eqref{eq:trace}.

Our proof of \thm{thm:cost} starts in the plane and uses time-dependent
multiplication to change angular and temporal frequencies.

\subsection{A transition between two real modes}
Translate the observation interval from $[-b,b]$ to $[0,T]$.
Use polar coordinates in a fixed planar annulus of positive inner
radius. On a layer put
\[
 s=\eps K(r-r_*),\quad 0\le s\le1,\qquad
 y=(\alpha,\beta)=(m_1\varphi+\tau_1 t,\ m_2\varphi+\tau_2 t),
\]
where $\varphi$ is polar angle, $m_i$ are integers and $\tau_i$ are
multiples of the fixed temporal frequency. Here $K>0$ is a frequency
scale and $G$ denotes the matrix of the two phase pairings.
Let $a=e^\ell>0$. For the rest of this section and
Appendix~\ref{app:layer}, $b(s)=-\ell'(r)/K$ denotes the scaled
radial decay rate. We write
\begin{equation}\label{eq:angular}
 G_{ij}=\frac{m_i m_j/r^2-\tau_i\tau_j}{K^2}.
\end{equation}
Treat $y$ first on the auxiliary torus $(\R/2\pi\Z)^2$. Direct
differentiation, using $P=\Delta-\partial_t^2$, gives
\begin{equation}\label{eq:radial}
\begin{aligned}
 \mathcal P h:=\frac{P(ah)}{K^2 a}
 &=\eps^2 h_{ss}+\eps(-2b+1/(Kr))h_s\\
 &\quad+(b^2-\eps b_s-b/(Kr))h+
                      \sum_{i,j=1}^2 G_{ij}\partial_{y_i y_j}h .
\end{aligned}
\end{equation}
Fix a smooth decreasing cutoff $A(s)$ from one to zero, constant
on end neighborhoods and with $A'<0$ wherever $0<A<1$.
Put $B=1-A$ and $h_0=A\cos\alpha+B\cos\beta$.

\begin{lemma}\label{lem:layer}
Assume $b,G$ are uniformly smooth, $(Kr)^{-1}=O(\eps)$, and one of
the following two sets of hypotheses holds as $\eps\downarrow0$.
\begin{enumerate}
\item $G=\mu\left(\begin{smallmatrix}1&c\\c&1\end{smallmatrix}\right)
+O(\eps)$, with $c>1$ fixed irrational and $\mu$ constant on a
layer in a fixed compact subset of $\R\setminus\{0\}$.
\item $b=1+O(\eps)$, $G_{11}=-\eps+O(\eps^2)$,
$G_{22}=\eps+O(\eps^2)$, $G_{12}=c_*+O(\eps)$ with $c_*\ne0$ fixed.
\end{enumerate}
Bounds on coefficients and remainders hold in each fixed $C^l_s$
norm, also on small extensions of the layer. For small $\eps$ there
are a smooth real field $u$ and potential $V$, periodic in the phase
variables, with $Pu=Vu$, $u/a=h_0+O_{C^1(s,y)}(\eps)$ and
\begin{equation}\label{eq:layercost}
 \frac V{K^2}=
 \begin{cases} b^2-\mu+O(\eps)&\text{in (1)},\\
                1+O(\eps)&\text{in (2)} .
 \end{cases}
\end{equation}
On fixed smaller end neighborhoods the field is exactly $a\cos\alpha$
and $a\cos\beta$, respectively, with potential
$K^2(b^2-\eps b_s-b/(Kr)-G_{ii})$ for the corresponding mode.
\end{lemma}

We use the first transition repeatedly to increase the radial
decay rate. For $V>0$ we also need the second transition, from
a mode with $G_{11}<0$ to one with $G_{22}>0$. The matrix $G$
remains indefinite throughout this transition.
Appendix~\ref{app:layer} proves the lemma, including the real
correction at zeros of the two-mode sum.

\subsection{An annulus of increasing decay rates}
In the plane choose a closed disk of radius $R_0$ inside the
missed ball. We construct a real trial $w$ there, with initial
time $t=0$. Fix $r_0,L>0$ with $r_0+3L<R_0$.
Given $0<\eta<1/10$, the target potential has
\begin{equation}\label{eq:signband}
             |V-\sigma P_0|\le\eta P_0,\qquad P_0=\Lambda n^3
\end{equation}
where $\Lambda$ is a large fixed constant and then $n$ is a large
integer. We first prescribe ideal frequency pairs
$v_i=(m_i/r_i,\tau_i)$ at interface radii $r_i$. At each interface
round $m_i$ to the nearest integer and $\tau_i$ to a multiple of
$2\pi$ divided by the prescribed period. The shifts of the pairs
are bounded independently of $n$, since the annulus stays away from
zero. All radii are chosen before rounding. Neighboring layers use
the very same rounded mode at their common interface.

Prescribe $-\ell'$ at each interface and interpolate it on each layer
between the two values with a fixed smooth step in $s$, constant near
both ends. Use $\ell(r_0)=0$ and a common primitive. Thus the pure
fields and their potentials from \lem{lem:layer} agree in neighborhoods
of all internal interfaces, even when the layer scales change.

Set $\gamma=\eta/20$. For $\sigma=-1$ let $k_{\rm in}^2=\gamma P_0$.
For $\sigma=1$ use $k_{\rm in}^2=(1+\delta)P_0$ for a small fixed
$\delta\in(0,\gamma)$ to be chosen below. Put
\begin{equation}\label{eq:rates}
 j_0=\lceil k_{\rm in}/n\rceil,\quad j_1=j_0+\lfloor Ln\rfloor,
 \quad k_j=nj,\quad
 \mu_j=1-\sigma P_0/k_j^2,\quad d_j=(k_j^2-\sigma P_0)^{1/2}.
\end{equation}
The main layers have width $1/n$, going from rate $k_j$ to $k_{j+1}$,
with $K=k_j$ and $\eps=1/j$.
Start at $r_0$ for the negative sign and at $r_0+o(1)$ after a short
preparation for the positive sign. Choose the interface pairs
\[
                  v_j=d_j(\cosh a_*,\,\pm\sinh a_*)
\]
with alternating temporal signs. For the negative sign only take
$v_{j_0}=(d_{j_0},0)$ instead. Choose $a_*>0$ with $\cosh a_*$
and $\cosh(2a_*)$ irrational. For the positive sign we take
$\sinh a_*=1/\sqrt\delta$ and the first time sign negative.

The numbers $\mu_j$ lie in a fixed compact positive interval depending
only on $\gamma,\delta$. On each layer the normalized diagonal entries
of \eqref{eq:angular} are $\mu_j+O(1/j)$, the off-diagonal entry
is $\mu_j\cosh(2a_*)+O(1/j)$ except for the negative first layer
where the factor is $\cosh a_*$. Indeed
$k_{j+1}/k_j=1+1/j$, $d_{j+1}/d_j=1+O(1/j)$, and the radial variation
$1/n$ is at most $C_L/j$ for all these $j$ once $n$ is large relative
to $\Lambda$. Rounding costs $O(1/k_j)$ in the normalized pairings.
These bounds hold in every fixed $s$ derivative by the affine change
of radius. Also $b=1+O(1/j)$ in the same norms.
Consequently part (1) of \lem{lem:layer} gives
\[
              |V-\sigma P_0|\le C k_j^2/j=Cn^2 j .
\]
Here $C$ is independent of $\Lambda$ for $n$ sufficiently large
relative to $\Lambda$. For fixed $\Lambda$ we have $j_0=O_\Lambda(\sqrt n)$.
After fixing $\gamma,\delta$ and the phases, choose $\Lambda$ so that
$C(L+1)\le\eta\Lambda/4$. Then $Cn^2j\le\eta P_0/4$ for
$j_0\le j<j_1$ and all sufficiently large $n$.
The total decrease of $\ell$ is at least
\begin{equation}\label{eq:attenuation}
             \sum_{j=j_0}^{j_1-1} k_j/n=\sum_{j=j_0}^{j_1-1}j
                                      \ge c_L n^2 .
\end{equation}

\subsection{Matching the interior of the disk}
We give the two initializations for \eqref{eq:rates}. They must
start with appreciable mass and join the increasing rates without
leaving the interval in \eqref{eq:signband}.

\step{Case 1. Negative potentials.}
Let $m$ be the initial angular integer nearest
$r_0\sqrt{k_{j_0}^2+P_0}$ and let $k=k_{j_0}$. Inside $r_0$ use the
first Robin eigenfunction in angular sector $m$,
\[
 -f''-r^{-1}f'+m^2 r^{-2} f=\lambda f,\qquad
                         f'(r_0)+k f(r_0)=0 .
\]
The eigenfunction regular at zero is obtained by minimizing the
Dirichlet integral plus $k$ times the squared boundary norm in the
closed angular sector at unit $L^2$ norm. Compact embedding gives
existence, and the angular decomposition and elliptic regularity give
a smooth field $f(r)\cos(m\varphi)$. We may normalize $f(r_0)=1$,
since zero value there would give both Cauchy data zero.
The angular energy gives the lower bound and a radial bump compactly
inside a layer of width $P_0^{-1/3}$ just below $r_0$ gives the upper
bound
\[
          m^2/r_0^2\le\lambda\le m^2/r_0^2+C P_0^{2/3}.
\]
Indeed both the inverse width squared and the variation of $m^2/r^2$
have order at most $P_0^{2/3}$. Hence
$\lambda/P_0=1+\gamma+o(1)$. Take $V=-\lambda$ in the disk.
The field agrees to first order with the initial pure angular wave
at $r_0$. A bounded jump of potential produces no distributional
surface source.

\step{Case 2. Positive potentials.}
Put $K=\sqrt{P_0}$ for the preparation. At $r_0$ start with rate
$\sqrt\gamma K$ and purely temporal pair $(0,\sqrt{1-\gamma}\,K)$.
In the disk keep the rounded temporal cosine and take
$\ell'=-\sqrt\gamma K\chi(r)$ with $0\le\chi\le1$, zero near the
origin and one near $r_0$. Its exact potential
$(\ell')^2+\ell''+\ell'/r+\tau^2$ differs from $P_0$ by at most
$\gamma P_0+O(K)$.

The last preparation interface before the transition to a mode
with positive diagonal pairing will have rate $\sqrt{1-\delta}\,K$ and
$v_-=K(1,\sqrt{1+\delta})$. The first interface in
\eqref{eq:rates} has
\[
 k_{j_0}/K=\sqrt{1+\delta}+o(1),\qquad
               v_{j_0}/K=(\sqrt{1+\delta},-1)+o(1).
\]
Join these two by a layer of width $1/(\delta K)$, $\eps=\delta$.
The diagonal pairings of \eqref{eq:angular} are $-\delta,+\delta$
up to $O(\delta^2)$, and the cross pairing is $2+O(\delta)$.
The rate satisfies $b=1+O(\delta)$. In these statements choose $n$
large at each fixed $\delta,\Lambda$ so that the errors from rounding,
radius change and $k_{j_0}/K-\sqrt{1+\delta}$, including their
effect on the pairs, are at most $\delta^2$ in the needed norms.
This is possible since $n/K\to0$ and the normalized interface pairs
stay bounded. Thus the constants of part (2) of \lem{lem:layer} with
$c_*=2$ can be used uniformly as $\delta$ decreases. Take $\delta$
small enough that $|V-P_0|\le C\delta P_0\le\eta P_0/4$ on this
layer by \eqref{eq:layercost}. We can also require both
$\sqrt{1+1/\delta}$ and $1+2/\delta$ to be irrational, since
each condition excludes only countably many values.

To reach $v_-$, interpolate the normalized rates $b_i$ from
$\sqrt\gamma$ to $\sqrt{1-\delta}$ in finitely many steps of size
at most $\eps_0$, using width $1/(\eps_0 K)$ per layer. After the
initial temporal mode take
\[
           v_i=K\sqrt{1-b_i^2}\,(\pm\sinh a_*,\,\cosh a_*)
\]
with alternating spatial signs ending positive. The last pair is
exactly $v_-$ before rounding. Here part (1) of \lem{lem:layer}
applies with $\eps=\eps_0$, $\mu=b_i^2-1$ at the left endpoint
and the cross factor $\cosh a_*$ for the first layer, $\cosh(2a_*)$
thereafter. The normalized errors from rate changes are
$O_\delta(\eps_0)$, and width and rounding errors are smaller for
large $n$. Since $|\mu|\ge\delta$, choose $\eps_0$ small after
$\delta$ to give $|V-P_0|\le\eta P_0/4$ on these layers. The number
of preparation layers is now fixed and their total length tends to
zero. These choices precede the final choice of $\Lambda$ in the
main layers.

\subsection{Passage to exact solutions}
On the final annulus we return to the constant potential and cut
the trial field off to zero. We estimate the residual from both
operations before applying \eqref{eq:growth}.

\begin{proof}[Proof of \thm{thm:cost}, using \lem{lem:layer}]
Continue the final mode across an annulus of fixed width inside
$R_0$. Write $k=k_{j_1}$, $\Gamma=m\varphi+\tau t$ for its phase
and $a'=-ka$ for its continued envelope. Take a smooth radial cutoff
$\chi$ equal to one near the inner edge and zero near the outer edge,
with bounded derivatives independent of $n$. On the annulus set
$w=\chi a\cos\Gamma$ and from its inner edge onwards set $V=\sigma P_0$.
The field and its first derivatives match at the join, so there is
no surface term. Direct differentiation gives
\[
 (P-V)w=a\cos\Gamma\left[
 \chi''+(r^{-1}-2k)\chi'
 +\chi\big(k^2-k/r-m^2/r^2+\tau^2-\sigma P_0\big)\right].
\]
The last coefficient has derivative $k/r^2+2m^2/r^3>0$ and
thus contributes even on the interval where $\chi=1$.
Since $k,|m|,|\tau|=O(n^2)$ and $r\ge r_0$, the bracket is
$O(n^4)$. By \eqref{eq:attenuation}, $a\le e^{-c_L n^2}$
throughout the annulus. The residual vanishes elsewhere, so
after decreasing the exponent we have
\begin{equation}\label{eq:trial}
  \|(P-V)w\|_{L^\infty_t L^2_x}\le e^{-c n^2},\qquad
                       \|w(0)\|_2\ge c P_0^{-1/4}.
\end{equation}
For the lower bound use a shell just beyond $r_0$ of width a small
fixed multiple of $P_0^{-1/2}$ in the initial pure region. The
envelope is bounded below there. The angular cosine has a fixed
positive squared integral, and the initial temporal cosine equals
one at time zero. The bounded potential constructed so far is
periodic in time, with room in \eqref{eq:signband}.

In dimension $d>2$, use $x=(x',x_d)$, $\rho=|x'|$, after a translation.
Place the planar disk in $(\rho,x_d)$ away from $\rho=0$, with its
rotation compact in the missed ball, choosing $R_0$ sufficiently
small at the outset. Put $\alpha=(d-2)/2$. Replace $w$ by
$\rho^{-\alpha}w(t,\rho,x_d)$ and add $\alpha(1-\alpha)/\rho^2$
to the potential near its support, cutting off this addition before
the axis. Indeed
\[
  (\partial_\rho^2+2\alpha\rho^{-1}\partial_\rho)(\rho^{-\alpha}w)
   =\rho^{-\alpha}\big(\partial_\rho^2 w+\alpha(1-\alpha)\rho^{-2}w\big).
\]
The extra term is bounded independently of $n$, and the volume
density cancels the squared power of $\rho$. Therefore
\eqref{eq:signband} and \eqref{eq:trial} hold also in higher
dimensions.

Take the exact wave with the same potential and data as $w$ at zero.
The difference has zero data and source of size bounded in
\eqref{eq:trial}. By \eqref{eq:growth} its energy norm is at most
\[
           C e^{C\sqrt{1+P_0}}e^{-c n^2}\le e^{-c' n^2}.
\]
By \eqref{eq:trace} with the potential term in the source, its normal
trace satisfies the same estimate with a possibly smaller $c'$.
The trial vanishes near the observation and near the entire physical
boundary. This gives the required ratio of norms for both experiments.

To fit every large $M$, choose $0<\eta<1/10$ at the outset
so that $\theta(1+\eta)<1-\eta$ and take
$n=\lfloor(M/((1+\eta)\Lambda))^{1/3}\rfloor$.
Then $(1-\eta)P_0\ge\theta M$ eventually, $(1+\eta)P_0\le M$,
and $n^2\asymp M^{2/3}$. For each fixed $n$ extend $V$ by
$\sigma P_0$ outside the spatial domain and periodically in time.
Let $V_j$ be its convolution with the positive space-time Gaussian
of integral one and variance $j^{-2}$ in each coordinate.
The bounds and period persist, and $V_j$ extends to an entire
function by local uniform domination of the complex Gaussian
integral. For the fixed exact wave $u$ we have
$(V_j-V)u\to0$ in $L^2$ by almost everywhere convergence and
boundedness of the multipliers. By \eqref{eq:growth} and
\eqref{eq:trace} the solutions for $V_j$ with the same data
converge to $u$ in energy and in normal trace. Choosing a small
enough width at each $n$ preserves the exponential observation bound
after reducing its exponent. No uniform derivative scale for the
entire potentials is asserted.
\end{proof}

\section{Scope of the classification}\label{sec:scope}
The strict inequalities decide whether a single smaller window works
on every bounded family of potentials. They also decide whether
some smaller window detects every smooth real scalar solution, without
a cost estimate in that question. Two features of this equivalence
matter when changing the observation problem.

First, observation on the original open set is insensitive to a
change on a set of volume zero. The closed complement in
\eqref{eq:static} retains such sets. A witness may have empty
interior, and even a small enlargement of its spatial projection
may extend beyond the hidden set.

Consider $T=2R$ in \thm{thm:convex}. If $2R>L$, the free estimate
holds on the full exterior by \lem{lem:freebody}. By \eqref{eq:moment},
$B_R(K)$ is contained in a singleton. Both middle data of an
invisible energy wave are $L^2$ functions supported on this null
set, so they vanish. By \prop{prop:raw}(1) the full exterior thus
observes uniformly on each finite potential ball.
For each fixed relatively open $W_0$ with $\overline{W_0}\subset D\setminus K$
there is room to enlarge \eqref{eq:star} away from $\overline{W_0}$.
By \prop{prop:raw}(2) the estimate on $W_0$ fails for some finite
bound, which may depend on $W_0$. If $2R=L$, even free observation
on the full exterior fails at equality by \lem{lem:freebody}.

A general criterion on the original window when $B_b(K)$ has
positive volume and there is no witness on a compact
$H\in\mathcal H(K)$ remains open here.
For general nonconvex walls the argument in \secname{sec:fronts}
does not cover wall contact, as the failure of \eqref{eq:proj}
on the annulus illustrates.
On the disk, \cor{cor:beta} and \thm{thm:stationary} give the strict
threshold $T>2\beta(D\setminus W)$ for observation with a margin.
The worst times in \eqref{eq:disktime} do not give a general explicit
evaluation of $2\beta(D\setminus W)$ or $T_{\rm all}(W)$ for an
individual disk and tube. Attainment of a positive finite
$T_{\rm all}(W)$ is a separate question. At a measured wall,
\eqref{eq:avoids} is the step that would require a replacement if
the hypotheses on $\cG$ were dropped.

Second, the bound $M$ in \eqref{eq:obs} varies after the window has
been fixed. Under the free observation and geometric hypotheses
of \cor{cor:distance}, the examples near $N^2$ together with
\eqref{eq:stability} give the exponential order of the distance
to failure. Its leading exponential rate remains open. The lower bound in \thm{thm:cost}
concerns a different regime in which the observation may hold
for every potential in every ball. Even there a large one-sided
potential can produce exponentially small observations in norm
relative to unit initial data. The periodic potentials used for
this cost bound give no assertion of exact periodic invisibility.

\section*{Use of artificial intelligence}
OpenAI Codex (GPT-6.3 Astra) was used extensively to assist in developing and checking mathematical arguments, searching the literature, preparing and revising the manuscript, and preparing and running reproducible computational materials. The mathematical conclusions are based on the arguments presented in the paper. The author takes responsibility for the manuscript.

\appendix
\section{The second derivative test on two closed sets}\label{app:sums}
We justify the special case \eqref{eq:cil} of
\cite[Theorem~3.2]{CIL} used in \prop{prop:game}. We give a
derivation for zero functions on closed sets by estimating the
gradient on a set of upper contacts. Thus we can work directly with
the displacement definition of a jet, including at the physical wall.

Translate the contact to $0=(0,0)$ and restrict the two sets
$E_1,E_2$ to small closed balls. Put $p=(p_1,p_2)=d\Phi(0)$,
$H=D^2\Phi(0)$ in these coordinates. Fix $\tau>0$. For $0<\delta<1$
take the balls small enough that with $A=H+\delta\id$,
\[
      -p\cdot z\le \tfrac12 z^\top A z
           \qquad(z=(z_1,z_2)\in E_1\times E_2).
\]
Choose $\epsilon>0$ so small that
$\epsilon(\|H\|+1)<1/2$ and $2\epsilon\le\tau$. Define
\[
 u_i(y_i)=\max_{z_i\in E_i}
       \left\{-p_i\cdot z_i-\frac{|y_i-z_i|^2}{2\epsilon}\right\},
 \qquad U(y)=u_1(y_1)+u_2(y_2).
\]
Completing the square in the unrestricted maximum of
$z^\top A z/2-|y-z|^2/(2\epsilon)$ gives
\[
        U(y)\le \tfrac12 y^\top B y,\qquad
             B=A(\id-\epsilon A)^{-1}\le A+\tau A^2 .
\]
At $y=0$ equality with the quadratic holds and the maximizing
$z$ is uniquely zero, since $\id-\epsilon A$ is positive definite.
Thus all maximizing points tend to zero with $y$. Also
$U(y)+|y|^2/(2\epsilon)$ is convex as a supremum of affine functions.

\step{Upper contacts.}
Put $W=U-y^\top B y/2-\delta|y|^2$. On the unit ball,
$W+C|y|^2/2$ is convex for a fixed $C$ and $W$ has a strict maximum
at zero. For any $0<r<1/8$, maxima of $W(y)-q\cdot y$ on the closed
unit ball lie in $|y|<r$ when $|q|\le q_r$ for some $q_r>0$.
Their union $\Gamma$ over this closed slope ball is compact.
At such a point $x$ a supporting affine function from below for
$W+C|y|^2/2$ and the upper affine bound imply differentiability
with $DW(x)=q$. In particular for $|y|\le1$,
\begin{equation}\label{eq:contact}
 -\tfrac12 C|y-x|^2
       \le W(y)-W(x)-DW(x)\cdot(y-x)\le0 .
\end{equation}
The gradient is Lipschitz on $\Gamma$. Indeed for $x,x'\in\Gamma$
use the lower bound based at $x$ and the upper bound based at $x'$
at $y=x'+|x-x'|e$ for each unit $e$, together with the upper
bound based at $x$ evaluated at $x'$. We get
$(DW(x)-DW(x'))\cdot e\le 2C|x-x'|$. Since its image contains a
ball, $\Gamma$ has positive Lebesgue measure.

Extend the gradient from $\Gamma$ by the Lipschitz extension of each
component (the infimum of its cones of slope $2C$).
By Rademacher's theorem and the density theorem there is a density
point $x\in\Gamma$ where the extension is differentiable, with
derivative $D_0$. We claim
\[
 W(x+h)=W(x)+DW(x)\cdot h+\tfrac12 h^\top D_0 h+o(|h|^2).
\]
For a fixed integer $m$, approximate $x+jh/m$, $0<j<m$, by points
of $\Gamma$ within $o(|h|)$ as $h\to0$. A missing ball of radius
comparable to $|h|$ would contradict density at $x$. Keep the
two endpoints $x,x+h$ unchanged. Sum \eqref{eq:contact} on the
successive displacements. The sum of the errors is bounded by
$C|h|^2/(2m)+o_m(|h|^2)$. The constant gradient term telescopes.
Using differentiability of the extension in the remaining sum gives
$\frac{m-1}{2m}h^\top D_0 h+o_m(|h|^2)$. Taking $h\to0$ and then
$m\to\infty$ proves the claim. The quadratic term is nonpositive
by the upper bound in \eqref{eq:contact}.

\step{Transfer to the original sets.}
It follows that $U$ has a second order Taylor expansion at $x$.
Its matrix is block diagonal by separability, say
$\operatorname{diag}(X_1,X_2)$. By convexity and the upper contact,
\[
 -\epsilon^{-1}\id\le\operatorname{diag}(X_1,X_2)
                              \le B+2\delta\id .
\]
Let $z_i$ attain the maximum for $u_i(x_i)$. Differentiation at
contact gives $Du_i(x_i)=(z_i-x_i)/\epsilon$. For any small $h_i$
with $z_i+h_i\in E_i$, using that competitor at $x_i+h_i$ leaves
the distance penalty unchanged. Hence
\[
 0\le (p_i+Du_i(x_i))\cdot h_i+\tfrac12 h_i^\top X_i h_i+o(|h_i|^2).
\]
For fixed $\delta$, take $r\downarrow0$ so that $x,z$ tend to zero,
the latter lying strictly inside the truncation balls. Then take
$\delta\downarrow0$. Compactness of the matrices at fixed $\epsilon$
and a diagonal subsequence give exactly the two closed upper jets
and the inequality in \eqref{eq:cil}.

\section{Construction of the two comparison functions}\label{app:profiles}
We prove \lem{lem:profiles}. The purpose of the two different time
profiles is to obtain strict comparison in arbitrarily small spatial
neighborhoods for either sign of sectional curvature. Only short
geodesics in a fixed extension of $D$ are used.

\subsection{Relative velocity and a scalar inequality}
Let $n_x,n_y$ be the initial and final unit tangents of the short
minimizing segment from $x$ to $y$, of length $R>0$. Denote parallel
transport by $\mathcal T$ and transverse projection at either end
by a subscript $\perp$. For endpoint velocities $V,W$ we have
\begin{equation}\label{eq:dist2}
 \Hess R[(V,W),(V,W)]\le
 \frac{|W_\perp-\mathcal T V_\perp|^2}{R}
     +C_gR(|V_\perp|^2+|W_\perp|^2).
\end{equation}
Indeed vary the segment by exponentiating the linear interpolation
of the velocities in a parallel frame. Its length bounds the distance
from above with equality at the initial parameter, and the endpoints
move on geodesics. For the unit speed segment $\gamma$ with variational
field $Y$ the second derivative of this length is
\[
 \int_0^R\big(|\nabla_{\dot\gamma}Y_\perp|^2-
 \langle\operatorname{Riem}(Y,\dot\gamma)\dot\gamma,Y\rangle\big)\,dr .
\]
In differentiating the speed twice the squared tangential derivative
is subtracted, and commuting the variation derivatives gives the
curvature term and a total derivative of the acceleration, zero here.
The curvature term depends only on $Y_\perp$. Integration gives
\eqref{eq:dist2} with a uniform constant $C_g$.

We construct $\rho$ through a function $\cF(s,a)$ strictly convex
in $a$. Use
\begin{equation}\label{eq:legendre}
 t=\cF_a,\qquad \rho=\cF-a\cF_a,\qquad
 \rho_t=-a,\quad \rho_s=\cF_s,\quad
 D^2\rho[(\lambda,1)^2]=\cF_{ss}
                -\frac{(\lambda-\cF_{as})^2}{\cF_{aa}} .
\end{equation}
Here $Q[\xi^2]$ abbreviates $Q[\xi,\xi]$. At $R=\rho$ with
$d_1(R-\rho)(k_v)=0$ we have $a=\langle v,n_x\rangle$.
Put $\beta=\cF_s$, $u=\sqrt{1-a^2}$ and $z=\sqrt{1-\beta^2}$.
We shall ensure $|\beta|<1$ for $|a|\le1$. Choose a unit $w$ with
$\langle w,n_y\rangle=\beta$ and transverse part of length $z$
aligned with $\mathcal T v_\perp$ (arbitrary if $u=0$).
This is possible for $d\ge2$ and gives $d_2(R-\rho)(k_w)=0$.

The two velocity losses are
$(\lambda-\cF_{as})^2/\cF_{aa}+(z-\lambda u)^2/\rho$.
Minimizing their sum and using \eqref{eq:dist2}, it suffices to prove
\begin{equation}\label{eq:scalarcomp}
\begin{aligned}
 D_*&=\rho+u^2\cF_{aa},\qquad
 \lambda=\frac{\rho\cF_{as}+\cF_{aa}uz}{D_*},\\
 \mathcal D&=\cF_{ss}-\frac{(z-u\cF_{as})^2}{D_*}
                   > C_g\rho(\lambda^2u^2+z^2).
\end{aligned}
\end{equation}
In the second construction we use this formula for $a\ge0$. By
evenness in $a$ one may reverse the sign of $\lambda$ and use the
oppositely aligned transverse component for $a<0$.

Both constructions start from
\begin{equation}\label{eq:ellipse}
 F=\sqrt{u^2 w(s)^2+a^2 H(s)^2},\qquad 0<w<H .
\end{equation}
Here $w$ now denotes a scalar width. Direct differentiation gives
\begin{equation}\label{eq:ellipseid}
 R_0=F-aF_a=w^2/F,\quad F_{aa}=\frac{w^2(H^2-w^2)}{F^3},
 \qquad D_0=R_0+u^2 F_{aa}=R_0 H^2/F^2 .
\end{equation}
We first work with $|a|\le1$. This is the entire range needed for
the second derivative test.

\subsection{Comparison close in time}
We prove part (1) of \lem{lem:profiles} in three steps, controlling
first the transverse directions, then the longitudinal ones, then
the time endpoints.

\step{Step 1. Transverse directions.}
Fix $B>b$ and $K>1$ with $K^2>100(1+C_g)$. Choose $r>0$ small,
\[
 w(s)=r\frac{\cosh(Ks)}{\cosh(Kb)},\quad
 r<H\le2r,\quad L=w'/w ,
\]
with $H$ constant. Work on $|s|\le b_1\le B$, $w(b_1)<H$.
The bounds denoted by $O_*(\cdot)$ are uniform as $H\downarrow r$
and $b_1\downarrow b$, with $B,K,b$ fixed. We have
$cr\le R_0\le Cr$, $0<F_{aa}\le Cr$, and $1\le H^2/F^2\le C$.
In particular $c=1/(2\cosh^2(Kb))$ works for the first lower
bound since $w\ge r/\cosh(Kb)$ and $F\le H\le2r$.
The initial choice $\cF=F+as$ has
\begin{equation}\label{eq:nearbase}
 \begin{aligned}
 F_s&=u^2LR_0,\qquad F_{as}=-aLR_0(1+H^2/F^2),\\
 F_{ss}&=u^2 R_0(K^2+a^2L^2H^2/F^2).
 \end{aligned}
\end{equation}
For $\beta_0=a+u^2LR_0$,
\[
 z_0=\sqrt{1-\beta_0^2}=u\sqrt{1-2aLR_0-u^2 L^2R_0^2}
                         =u(1-a LR_0+O_*(r^2)).
\]
Consequently
\begin{equation}\label{eq:cancelnear}
 \frac{(z_0-u(1+F_{as}))^2}{D_0}
         =u^2R_0\big(a^2 L^2 H^2/F^2+O_*(r)\big).
\end{equation}
The $L^2$ term cancels the second term of $F_{ss}$ in
\eqref{eq:nearbase}. By \eqref{eq:scalarcomp} the initial speed
is $1+O_*(r)$. Choose $r$ so small that the error inside the
parentheses of \eqref{eq:cancelnear} has magnitude at most one,
the speed lies between $3/4$ and $5/4$, and $|LR_0|<1/8$.
We may also impose any fixed upper bound on $Cr$ needed for
localization.

\step{Step 2. The two longitudinal directions.}
Set
\[
 \cF=F+l(s)+a c(s),\quad
 c(s)=s-\eps\sinh(As)/A,\qquad l(s)=\eps(\cosh(As)-1)/A ,
\]
where $A$ is large and then $\eps>0$ small. Write
$d_0=1-c'=\eps\cosh(As)$, $j=l'=\eps\sinh(As)$, $D=d_0-aj$.
Then
\[
 \rho=R_0+l,\qquad \beta=\beta_0+j-a d_0,\quad
 \cF_{as}=1+F_{as}-d_0,\qquad \cF_{ss}=F_{ss}+AD .
\]
For $d_0<1/4$,
\[
 1\mp\beta=(1\mp a)(1-d_0\mp(1\pm a)LR_0)+d_0\mp j>0.
\]
Since $|j-a d_0|\le D$ and $d_0u^2\le2D$, we have
$z^2\le2u^2+2D$ and $|z-z_0+d_0u|^2\le8D$.
The bounds $D_*\ge D_0\ge cr$ and $F_{aa}/R_0\le C$ permit us
to keep the speed in $(1/2,2)$ and $l\le R_0$ by decreasing $\eps$.

Choose $\xi>0$ small with $\xi(a^2 L^2 H^2/F^2+1)\le1$ uniformly.
Estimating the square in \eqref{eq:scalarcomp} by $1+\xi$ times
the old square plus $1+1/\xi$ times the squared change gives
\[
 \mathcal D\ge u^2R_0(K^2-2)
        +\left(A-\frac{8(1+1/\xi)}{cr}\right)D .
\]
The right side of the desired strict inequality in
\eqref{eq:scalarcomp} is at most $12C_gR_0 u^2+4C_g R_0D$.
In particular we may first fix
$A>8(1+1/\xi)/(cr)+8C_g r+1$, using $R_0\le H\le2r$.
Then take $\eps$ small as required.
The gap is uniform since $D\ge\eps e^{-AB}$.

\step{Step 3. The input times.}
For $|a|\le1$,
\[
             t=c(s)+F_a,\qquad
 |F_a|\le (H^2-w^2)/H\le2(H-w).
\]
Both functions $c(s)\pm(H^2-w(s)^2)/H$ are strictly increasing
by $c'>3/4$ and $2|ww'|/H\le Cr$. At $s=b$ we have
$b-c(b)>0$. Choose $H>r$ so close to $r$ that
$2(H-r)<(b-c(b))/4$. Then take $b_1>b$ sufficiently close to
$b$ with $w(b_1)<H$. By symmetry and monotonicity the full range
has $|t|<b$ with strict clearance. By the original smallness of
$r$ and then $\eps$ we can ensure $|t-s|<\eta/4$ and
$\rho<\eta/4$ on this range. At $s=t=0$ the radius is $w(0)>0$.

\subsection{Comparison increasing in the output time}
For part (2) of \lem{lem:profiles}, choose $c_0>0$ with
$b+4c_0<b_+$, let $s\in[-c_0,b+c_0]$ and put
\[
          \cF=F,\qquad w(s)=\delta e^{Ks},\quad H=s+2c_0
\]
initially. We keep $H$ in a fixed interval $[H_-,H_+]\subset(0,b_+)$
containing $[c_0,b+3c_0]$ in its interior. The crucial point is
uniformity when $w/H$ is very small. We work at $0\le a\le1$.

\step{Step 1. Cancellation for unequal axes.}
At any given value of $H$, first use the derivatives $H'=1$, $H''=0$.
Set
\[
 v_0=w/F,\quad q=aH/F,\quad e=w/H,\quad B=KH-1,\qquad
 q^2+u^2v_0^2=1 .
\]
We have $D_*=D_0$, $\rho=R_0$ and $\rho D_*=v_0^4H^2$.
Differentiating \eqref{eq:ellipse} gives
\begin{equation}\label{eq:incr}
\begin{aligned}
 F_s&=(F/H)(1+u^2v_0^2 B),\\
 F_{as}&=q\{1-e^2-[2e^2+(1-e^2)u^2v_0^2]B\},\\
 F_{ss}&=u^2\rho(K^2+q^2 B^2/H^2),\\
 z^2&=u^2\{1-e^2(1+2B+u^2 v_0^2 B^2)\}.
\end{aligned}
\end{equation}
Take $K$ large so $B\ge0$, then $\delta$ sufficiently small. Denote
the positive square root of the last brace by $Z_0$, also at $u=0$.
Write $A_0=F^2/H^2=a^2+u^2e^2=e^2/v_0^2$. Using
$1-q=u^2v_0^2/(1+q)$ and rationalizing $Z_0-1$ gives
\begin{equation}\label{eq:cancelinc}
\begin{aligned}
 \frac{Z_0-F_{as}}{v_0^2}
  &=\frac{u^2}{1+q}+qA_0+q\{2A_0+(1-e^2)u^2\}B\\
  &\quad-\frac{A_0(1+2B+u^2v_0^2 B^2)}{1+Z_0}.
\end{aligned}
\end{equation}
Replacing $1+Z_0$ by $2$ costs $O_K(e^2)$ uniformly. The quadratic
term in $B$ then costs $O_K(e^2)$ as well, by $A_0 v_0^2=e^2$.
The linear coefficient differs from $q$ by $(q-1)A_0$, of magnitude
at most $e^2$. The remaining terms have sum of absolute values at
most $5/2$. Thus $|Z_0-F_{as}|/v_0^2\le qB+3$ for small $\delta$.
By \eqref{eq:incr},
\begin{equation}\label{eq:incbound}
 \mathcal D\ge u^2\rho(K^2-6K/H_- -9/H_-^2).
\end{equation}
Moreover $\lambda=A_0 F_{as}+(1-A_0)Z_0$. The contribution of $B$
in $A_0 F_{as}$ is $O_K(e^2)$, so $|\lambda|\le3/2$. We choose $K$
so that the parenthesis in \eqref{eq:incbound} exceeds $40(1+C_g)$,
then $\delta$ small for all these bounds and $w<\eta/4$.

\step{Step 2. Strict inequalities at $a=1$.}
Replace $H$ by $s+2c_0+\omega/A$, with $\omega=\eps e^{-As}$,
so $H'=1-\omega$ and $H''=A\omega$. Compare with \eqref{eq:incr}
at the same value of $H$. The change in $F_s$ is $-a q\omega$,
that in $F_{as}$ has magnitude at most $Ca\omega$, and
\[
 F_{ss}\ge (F_{ss})_{\rm old}+aqA\omega-Ca^2\omega .
\]
For the last estimate use
\[
 F_{ss}=\frac{u^2 w w''+a^2 H H''}{F}
                 +\frac{u^2a^2(w'H-wH')^2}{F^3}.
\]
Constants may now depend on the fixed $\delta,K$. We have
$0<F_s<1$, $z^2\le u^2+Ca^2\omega$ and
$|z-u Z_0|^2\le Ca^2\omega$ for small $\omega$. We may keep
$|\lambda|\le2$, since $D_*$ is bounded below after fixing $\delta$.
By \eqref{eq:cancelinc} the old loss in \eqref{eq:scalarcomp} is
at most $C u^2\rho$. Bound the new loss by $1+\xi$ times the old
one plus $C_\xi a^2\omega$. Take $\xi$ so the extra multiple of the
old loss is at most $u^2\rho$. Since $q\ge a$, we can choose $A$
large enough to absorb all multiples of $a^2\omega$ on both sides
of \eqref{eq:scalarcomp} strictly, and then take $\eps>0$ sufficiently
small. This proves the strict comparison, including $a=1$. The
symmetry specified after \eqref{eq:scalarcomp} gives $a<0$.

For $|a|\le1$ the input time satisfies $|t|\le H-w^2/H<b_+$, and the
radius has maximum $w(s)$ at $t=0$, positive even when $s=-c_0$.

\subsection{Extension and stability}
It remains to extend \eqref{eq:legendre} to all required input times,
including those admitting no tangent. Continue each formula a short
distance beyond $|a|=1$. On the next short interval interpolate
$\cF_{aa}$ smoothly to a small positive constant $\gamma$ using a
cutoff independent of $s$, then keep it constant. Integrate with
matching value and first derivative. For the second construction use
even extension at the two ends. There $\cF_s>0$ has positive derivative
in $|a|$ at $|a|=1$. Indeed at the positive tip in \eqref{eq:incr}
this derivative is $1-e^2-2e^2 B>1/2$ before the small perturbation.
The $s$ derivative of the interpolated second derivative is bounded
independently of the short transition length. Thus $\cF_s$ stays
positive with positive slope in $|a|$ on the extension, and is affine
thereafter.

In both constructions $t_a=\cF_{aa}>0$, $\rho_a=-a\cF_{aa}$ in
the parametrization \eqref{eq:legendre}. Choose the short intervals
so that $t$ changes by less than a quarter of the strict clearance
at the time endpoints, and less than $\eta/8$ in part (1). On the
constant part the radius falls below $-1$ within a further change
of $t$ of order $\sqrt\gamma$, and then keeps decreasing. Choose
$\gamma$ sufficiently small. The parametrization is globally invertible
in $t$ with $\rho_{tt}=-1/\cF_{aa}<0$ and all required localization
properties.

Finally, on $|a|\le1$ the radius has a positive minimum $\rho_*$.
Smooth the distance below $\rho_*/2$ by convolving the absolute
value on the line with a nonnegative even smooth mollifier supported
in $(-\rho_*/4,\rho_*/4)$. The resulting even function of distance
is smooth at the diagonal, with value at zero less than $\rho_*/2$.
Saturate well above the largest positive radius, within the normal
neighborhood, keeping radial derivative between zero and one.
We took the radii sufficiently small for this purpose. At a zero
with a first tangent, $|\rho_t|\le1$, hence $R=\rho$ is in the
unchanged region. At any zero with $\rho_t=0$ the spatial differential
therefore has length one. This proves nonvanishing at every zero.
To verify stability, pass to a limit of hypothetical exceptional
contacts and their first tangents. At the limiting contact use a
successful $w,\lambda$. The strict spacelike inequality for the second
covector gives nearby exact tangents converging to $w$. The strict
Hessian inequality persists. This compactness argument also gives a
uniform negative upper bound in \eqref{eq:pair} for a suitable choice
at each tangent. Localization and the strict signs at the specified
central pairs persist by compactness. This proves \lem{lem:profiles}.

\section{Exact transfer between real oscillatory modes}\label{app:layer}
This appendix proves \lem{lem:layer}. A radial cutoff of the two
oscillations leaves a component of the error in each of the two
modes. We choose the potential to remove the resonant components,
solve for all remaining frequencies to a high fixed order, and then
correct along short integral curves. The last step avoids division
by the real field at its zeros.

\subsection{Removal of resonant modes}
Keep the notation of \eqref{eq:angular}--\eqref{eq:radial}.
We use trigonometric polynomials invariant under
$y\mapsto-y$. The wave is odd under translation by $(\pi,\pi)$
and the potential is even under that translation. Let
\[
 (V_0,\mathcal L)=
 \begin{cases}
 (b^2-\mu,\ \mu(1+\partial_\alpha^2+\partial_\beta^2+
                                    2c\partial_{\alpha\beta}))&\text{in (1)},\\
 (1,\ 2c_*\partial_{\alpha\beta})&\text{in (2)} .
 \end{cases}
\]
Then $\mathcal P-V_0=\mathcal L+\eps\mathcal B$ exactly, with
$\mathcal B$ a differential operator with uniformly bounded coefficients
and fixed-order derivatives. These may depend on $\eps$.
Take $m=80$ and seek
\[
 h=h_0+\sum_{j=1}^m\eps^j h_j,\qquad
 v=V_0+\sum_{j=1}^m\eps^j v_j.
\]
The successive equations are
\begin{equation}\label{eq:homological}
 \mathcal L h_j+f_j-v_j h_0=0,\qquad
 f_j=\mathcal B h_{j-1}-\sum_{i=1}^{j-1} v_i h_{j-i}.
\end{equation}
Let $\Pi$ be the orthogonal projection onto the kernel of
$\mathcal L$ in the stated wave polynomials, with normalized torus
measure. At each step we choose $v_j$ and $h_j$ so that
\[
                     \Pi(v_jh_0)=\Pi f_j,\qquad \Pi h_j=0 .
\]
The product $v_jh_0$ has the wave symmetry since $v_j$ is even
and $h_0$ is odd under translation by $(\pi,\pi)$.
In both cases first match the component along $h_0$ by a constant
multiplier. The norm of $h_0$ is bounded below uniformly in $A$.

\step{(1)}
Irrationality of $c$ implies that the kernel is spanned by
$\cos\alpha,\cos\beta$, since the eigenvalue on frequency $(p,q)$
is $\mu(1-p^2-q^2-2cpq)$. For the remaining kernel projection
use a multiplier $h_0(d_1\cos\alpha+d_2\cos\beta)$. The matrix for
the two pairings is the Gram matrix of $h_0\cos\alpha,h_0\cos\beta$.
It is positive definite since $h_0$ is nonzero on an open set where
the two cosines are independent, and uniformly so by compactness
of $0\le A\le1$.

\step{(2)}
The kernel consists of all pure odd cosine harmonics. Write its
remaining target as $f_\alpha(\alpha)+f_\beta(\beta)$. For $A>3/5$
use $v_j$'s additional term $U(\alpha)+\cos\alpha\,Z(\beta)$, with
$U$ an even-frequency cosine polynomial and $Z$ an odd-frequency
one. Averaging over the other variable, denoted by angle brackets,
gives the two equations
\[
 A U+B\langle Z\cos\beta\rangle=f_\alpha/\cos\alpha,\qquad
 B\langle U\rangle\cos\beta+A Z/2=f_\beta .
\]
The quotient is a polynomial in $\cos\alpha$ since every odd
Chebyshev polynomial is divisible by its argument. Substituting
the second equation into the first and averaging gives coefficient
$A-B^2/A$ for $\langle U\rangle$, bounded away from zero. This
determines $U,Z$ with smooth bounded dependence on $A$. For $B>3/5$
interchange the variables.

When both $A,B>1/4$, to obtain $\cos(j\alpha)$, $j\ge3$ odd, use
$(2/B)\cos(j\alpha)\cos\beta$ as multiplier. Its product with $h_0$
has exactly the required pure projection. Use the symmetric rule for
$\cos(j\beta)$. For the two fundamentals $\cos(2\alpha)$ and
$\cos(2\beta)$ as multipliers give, respectively, $A/2$ and $B/2$
times the sum of the corresponding first and third harmonics.
Remove the third harmonic by the preceding rule. A smooth partition
in $A$ combines these inverses on the three overlapping intervals.

In each case invert $\mathcal L$ on the complementary frequencies.
Only finitely many occur at each step and the number of steps is fixed.
The divisors are thus bounded away from zero on the required finite
list, uniformly in the allowed parameters. The symmetries are preserved
and all fixed derivatives stay bounded by induction. On either pure
end $f_1$ is a multiple of the single cosine, so the constant
multiplier suffices, $h_j=0$ for $j\ge1$ and $v_j=0$ for $j\ge2$.
Thus
\begin{equation}\label{eq:tiny}
   F=\mathcal P h-vh=O_{C^l}(\eps^{81})\quad\text{for each fixed }l,
       \qquad F=0\ \text{near the ends}.
\end{equation}
Moreover $h-h_0=O_{C^l}(\eps)$, improving to $o(\eps)$ in each
fixed derivative along sequences approaching a pure region,
because the $h_j$ and their derivatives vanish there with uniformly
bounded next derivatives.

\subsection{A finite order bound along the gradient}
We need to control how long the field can remain small on an integral
curve. Put
\begin{equation}\label{eq:flowdef}
 D=(\eps\partial_s,\partial_\alpha,\partial_\beta),\quad
 J=\operatorname{diag}(1,G),\quad w=Dh,\qquad
 X=(Jw-bh e_0)\cdot D ,
\end{equation}
where $e_0$ is the radial coordinate vector. Thus the physical
gradient product satisfies
$G_{\rm phys}(d(ah),d\psi)=aK^2 X\psi$ after the phase substitution,
with $G_{\rm phys}$ the spatial Euclidean product minus the temporal
one.

\begin{lemma}\label{lem:finiteorder}
For both types of layers, with the profiles in \eqref{eq:tiny},
there is a uniform $c_1>0$ such that
\begin{equation}\label{eq:fotype}
                     \max_{0\le j\le3}|X^j h|\ge c_1\eps^2 .
\end{equation}
\end{lemma}

\begin{proof}
Suppose that along a sequence $\eps\downarrow0$ all four quantities
are $o(\eps^2)$. Pass to limits of the points, cutoffs and matrices.
We give the derivative formulas needed at small gradients, then
distinguish a regular limiting zero, a critical limiting zero, and the
pure ends.

\step{Step 1. The differentiated identities.}
Let $H=D^2h$, $T_3=D^3 h$, $v=Jw$. At the sequence,
\begin{equation}\label{eq:flowdiff}
\begin{aligned}
 Xh&=w^\top Jw-bh w_0,\\
 X^2h&=2 H[v,v]+O(\eps^2 |w|^3)+o(\eps^2),\\
 X^3h&=2 T_3[v,v,v]+4(Hv)^\top J(Hv)
                        +O(\eps^2 |w|^3)+o(\eps^2).
\end{aligned}
\end{equation}
Indeed $D J=O(\eps^2)$ and $D^2J=O(\eps^3)$ since the leading
matrices are constant on a layer. In applying the product rule,
terms containing $h,Xh,X^2h$ as factors are $o(\eps^2)$.
The other terms involving derivatives of $J$ have at least three
gradient factors, since $Xw=H(v-bh e_0)$ and
$XJ=(v-bh e_0)\cdot DJ$. For example before any estimates,
\[
 X^2h=2 H[v-bh e_0,v]+w^\top(XJ)w-X(bh w_0).
\]
Differentiating this identity once gives \eqref{eq:flowdiff},
using $Xv=(XJ)w+JXw$.

\step{Step 2. Both modes present and nonzero angular gradient.}
Use limiting values
\[
 C=A\cos\alpha,\quad D'=B\cos\beta,\quad
 p=\partial_y h_0,\quad G_0=\lim G,\quad v'=G_0p .
\]
Suppose $0<A<1$ and $p\ne0$ in the limit.
The equations give $C+D'=0$, $p^\top G_0p=0$ and
$-C(v'_1)^2-D'(v'_2)^2=0$. For both possible $G_0$ no nonzero
null vector of $G_0^{-1}$ has equal squared components, by
substitution of $(1,\pm1)$. Thus $C=D'=0$.
Now $p_1,p_2$ are nonzero, excluding case (2) since the limiting
quadratic there is $2c_*p_1p_2$. In case (1) the limiting Hessian
is zero, while the third iterate in \eqref{eq:flowdiff} is
\[
                   -2(p_1(v'_1)^3+p_2(v'_2)^3)\ne0
\]
since $p\cdot v'=0$, both components of $v'$ are nonzero and
their squares differ. This is a contradiction.

\step{Step 3. A critical limiting zero.}
If $0<A<1$ and $p=0$ in the limit, the cosines are opposite signs,
$A=B=1/2$ and $|C|=1/2$. The strict decrease of the cutoff gives
$|h_s|\ge c>0$ nearby. Thus $w\to0$ but $|w|\ge c\eps$.
Pass to a limit $w_*$ of $w/|w|$ and write
$J_0=\operatorname{diag}(1,G_0)$,
$H_0=\operatorname{diag}(0,-C,-D')$, $v_*=J_0 w_*$.
Dividing \eqref{eq:flowdiff} by $|w|^2$ gives
\[
 w_*^\top J_0 w_*=0,\qquad H_0[v_*,v_*]=0,\qquad
                    (H_0v_*)^\top J_0(H_0v_*)=0 .
\]
The middle identity implies that the two angular components of $v_*$
have equal squares. Their signed multiples in $H_0v_*$ cannot be
null for $G_0$ unless both vanish. The first identity then excludes
a nonzero radial component, contradicting $|w_*|=1$.

\step{Step 4. Pure ends.}
In case (1) a zero of the surviving cosine has nonzero sine and
non-null gradient, so $Xh$ cannot tend to zero.
In case (2) suppose $A\to1$ and use the actual $p=\partial_y h$,
$v'=Gp$ along the sequence. We have
$|p_1|\to1$, $p_2\to0$, $\eps h_s=o(\eps)$, and $h-h_0=o(\eps)$
with all needed derivatives. From $Xh=o(\eps^2)$ we obtain
\[
 p_2=\eps p_1/(2c_*)+o(\eps),\qquad
             v'_1=O(\eps),\qquad v'_2=c_*p_1+o(1).
\]
Indeed the diagonal terms are $(-\eps+O(\eps^2))p_1^2$ and
$(\eps+O(\eps^2))p_2^2$, and the off-diagonal term first gives
$p_2=O(\eps)$ and then the formula. All scaled radial entries of
$H$ are $o(\eps)$, as is its mixed angular entry. The second
iterate now gives $-2 B\cos\beta\,(v'_2)^2=o(\eps)$.
Hence $B\cos\beta=o(\eps)$ and $A\cos\alpha=o(\eps)$, so the
whole Hessian is $o(\eps)$. In the third iterate only
$-2p_2(v'_2)^3+o(\eps)$ remains, inconsistent with the displayed
first-order value of $p_2$. When $B\to1$ interchange the indices.
The small derivative is then $p_1=-\eps p_2/(2c_*)+o(\eps)$,
again giving the contradiction. These cases exhaust all limits.
\end{proof}

\subsection{Integration on short arcs}
We finish the layer construction by a real multiplication of the
trial wave. The derivatives along the vector field in
\eqref{eq:flowdef} allow us to correct the error by integration.

\begin{proof}[Proof of \lem{lem:layer}]
Choose a smooth nonnegative $\chi$ supported in $(-1,1)$,
positive near zero and of integral one. Write $l=\eps^3$,
$\chi_l(t)=l^{-1}\chi(t/l)$ and let $\Phi_t$ be the local flow
of $X$ on the auxiliary cylinder. Time in this formula is a flow
parameter. The coefficients and fixed derivatives are uniformly
bounded, and the small end extensions suffice for these arcs.
With $f=-F/2$, put
\[
 D_0(z)=\int\chi_l(t)h(\Phi_t z)^2\,dt,\qquad
 c(z)=\frac{\int\chi_l(t) f(\Phi_t z)\,dt}{D_0(z)}.
\]
Taylor expansion in $t$ through degree three and equivalence of
coefficient norm with the weighted $L^2(\chi\,dt)$ norm of cubics
give by \lem{lem:finiteorder}
\[
               \sqrt{D_0(z)}\ge c_2\eps^2 l^3-C l^4
                                             \ge c_3\eps^{11}.
\]
The first two derivatives of $D_0$ are bounded, so
$\|1/D_0\|_{C^2}\le C\eps^{-66}$. Define
\begin{align*}
 \Psi_s(z)&=\int_{-l}^s\chi_l(t)
               \big(f(\Phi_t z)-c(z)h(\Phi_t z)^2\big)\,dt,\\
 \psi(z)&=\int_{-l}^l\Psi_s(\Phi_{-s}z)\,ds,\qquad
 C_0(z)=\int_{-l}^l\chi_l(s)c(\Phi_{-s}z)\,ds .
\end{align*}
Both end values of $\Psi_s$ are zero. Differentiating
$\Psi_s(\Phi_{-s}z)$ with respect to $s$ and integrating gives
$X\psi=f-h^2 C_0$. By \eqref{eq:tiny} both $\psi,C_0$ are
$O(\eps^{15})$ in $C^2$ and vanish on smaller pure end neighborhoods.
These identities hold on the torus, so the expressions pull back
to single-valued functions of polar angle and time.

Set $u=e^\psi a h$ and let $v$ again denote the scalar approximation
in \eqref{eq:tiny}. The additional first-derivative term in
$e^{-\psi}P u$ is $2aK^2 X\psi$. Hence $Pu=Vu$ for
\begin{equation}\label{eq:arcfinal}
              V=K^2(v-2h C_0)+P\psi+G_{\rm phys}(d\psi,d\psi).
\end{equation}
The last two terms divided by $K^2$ are $O(\eps^{15})$, by
\eqref{eq:radial} with the radial amplitude replaced by one and the
corresponding quadratic form. This proves \eqref{eq:layercost} and
the stated end formulas. The correction is smooth for each fixed
choice of parameters.
\end{proof}


\end{document}